\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xurl,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\schur}{\operatorname{Schur}}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\trn}{\mathrm{tr}}

\newcommand{\T}{\mathbb T}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\theoremstyle{definition}
\newtheorem{gdefinition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{gremark}[theorem]{Remark}
\theoremstyle{plain}
\providecommand{\N}{\mathbb N}
\makeatletter
\@ifundefined{remark}{}{}
\@ifundefined{definition}{}{}
\makeatother
\providecommand{\avgk}{\operatorname{avg}_k}
\providecommand{\distT}{\operatorname{dist}}
\providecommand{\Rea}{\operatorname{Re}}
\providecommand{\Kgrid}{\mathcal K_L}
\providecommand{\Bsh}{\mathsf B}

\hypersetup{pdftitle={Extended states and localized tails in the three-dimensional Gaussian Anderson model},pdfauthor={Sayed Barez and Christopher D. Long},pdfsubject={Mathematical physics; random operators and spectral theory}}

\title{Extended states and localized tails in the three-dimensional Gaussian Anderson model}
\author{Sayed Barez \and Christopher D. Long}
\date{5 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that the three-dimensional nearest-neighbour Anderson model with independent centred Gaussian site potentials has almost surely purely absolutely continuous spectrum on any prescribed compact interval $J\subset(-6,6)$ at sufficiently weak disorder. More precisely, there is a $\sigma_0(J)>0$ such that, for each fixed $0<\sigma<\sigma_0(J)$, the spectral measure at every site has positive density almost everywhere on $J$, where $\sigma^2$ is the site variance. The interval may include the band centre and the interior van Hove energies. We adapt OpenAI's finite-volume sweep for uniform disorder by revealing independent Gaussian increments. At the band centre the entrywise square $K$ of the rescaled free resolvent has eigenvalue $-1$. The shifted matrix $(I+K)/2$ remains a strict contraction and controls the inverse needed by the sweep. Independently, for every $\varepsilon>0$ we obtain fractional-moment localization on $|E|>6+(g_0+\varepsilon)\sigma^2$ at sufficiently small $\sigma$, where $g_0$ is the diagonal free Green function at the band edge. The absolutely continuous spectrum lies between the outer transport mobility edges, which converge to $\pm6$ as $\sigma$ tends to zero.
\end{abstract}

\section{Introduction}\label{s1:sec:intro}

On the cubic lattice the free particle has energies in $[-6,6]$. Adding an independent Gaussian potential of arbitrarily small variance makes the almost sure spectrum all of $\R$. Which of these energies still carry extended states? We use the spectral meaning of the term. On an interval of extended states, the spectral measure of a particle initially at one site has a density, and every open subinterval carries positive weight. Theorem~\ref{s2:thmA} gives this conclusion on each prescribed compact interval inside the free band and excludes singular spectrum there. The order of quantifiers matters. We first choose the interval, then fix the disorder small enough for that interval.

The free dispersion $a(k)=-2\sum_{j=1}^3\cos k_j$ gives two reasons to treat the interior directly. It has critical energies at $\pm2$. It also obeys $a(k+Q)=-a(k)$ for $Q=(\pi,\pi,\pi)$. At zero energy the latter symmetry survives in the normalized resolvent and forces an eigenvalue $-1$ in its entrywise square $K$. The sweep uses the inverse of $I-K$. For that inverse the troublesome eigenvalues are those near $+1$. The identity
\[
 I-K=2\bigl(I-(I+K)/2\bigr)
\]
lets us keep the exact band-centre mode throughout the iteration. The finite-grid estimate that separates $(I+K)/2$ from norm one is proved in Proposition~\ref{s6:prop:shifted}. The second issue, unbounded disorder, is probabilistic. A site may be selected in response to previous observations, and a failed trial may be retried. Sections~\ref{g3:sec}--\ref{g5:sec} keep track of what has been observed even when a matrix update is reversed.

The exterior calculation starts from a different identity. Write the Gaussian potential as the discrete divergence of a stationary field on bonds. Its mean square load on the six bonds at a site is $2g_0$, where $g_0$ is defined in~\eqref{s2:g0}. Summation by parts and a block estimate turn this identity into the exclusion of extreme energies from a typical finite box. The fractional-moment criterion then gives dynamical localization in the tails. This argument yields a one-sided bound on the location of a transition. Determining the spectral type throughout the interval between the two estimates remains open.

\subsection{Relation to earlier work}
Anderson introduced the lattice model to study the loss of diffusion in a disordered medium~\cite{Anderson1958}. Multiscale analysis and fractional moments established localization at large disorder and at extreme energies~\cite{FrohlichSpencer1983,FMSS1985,AizenmanMolchanov1993,ASFH2001}. Simon asked for a region of purely absolutely continuous spectrum at weak disorder on $\Z^d$, $d\ge3$~\cite{Simon2000}. For independent uniform site potentials OpenAI obtained an interval near the lower free edge using an adaptive finite-volume sweep~\cite[Theorem~1.1]{OAI2026AC}. We use their sweep, their counting of failed trials and their passage from a resolvent estimate to spectral type. Yao Xu formalized their uniform-disorder theorem in Lean~\cite{XuAndersonAC2026}. Appendix~\ref{sA:sec:imported} identifies the inputs we use at each step.

On $\Z^d$, the quantum-diffusion estimates of Erd\H{o}s, Salmhofer and Yau concern a weak-coupling scaling limit~\cite{ErdosSalmhoferYau2007,ErdosSalmhoferYau2008}. Black, Drogin and Hern\'andez study Gaussian disorder at positive resolvent height and on long finite time scales~\cite{BlackDroginHernandez2025}. Here the spectral limit sends the height to zero at a fixed value of the disorder. On trees the geometry permits other methods for proving absolute continuity~\cite{Klein1994,Klein1998,AizenmanSimsWarzel2006,AizenmanWarzel2013,AggarwalLopatto2025,JaksicLastWarzel2026,JaksicLast2026}. For the localized regime of the three-dimensional lattice, Elgart obtained a sharper band-edge window under bounded single-site hypotheses~\cite{Elgart2009}. Wang studied weak-disorder localization and Poisson statistics~\cite{Wang2001}.

\subsection{Verification and provenance}
For the interior result, the Lean development verifies the compact-window initialization, shifted-matrix estimates, Gaussian single-site estimates and the passage from a finite-volume certificate to absolute continuity. The construction of the certificate by a complete Gaussian sweep remains to be formalized. For the localized tails, Lean verifies the infinite-volume conclusions of pure point spectrum, exponential decay of eigenfunctions and dynamical localization (\texttt{G701.theoremBInf}). That proof uses a finite-volume fractional moment of order $1/8$. The manuscript was developed with Anthropic Claude and OpenAI GPT models, and revised with OpenAI Codex.

\section{Model and results}\label{sec:model}

\subsection{Operator and spectral measures}
On the completed product probability space $\R^{\Z^3}$ with standard Gaussian marginals, let $Z_x$ denote the coordinate at $x$. With $(\mathrm{Adj}\,\psi)(x)=\sum_{|y-x|_1=1}\psi(y)$, put
\begin{equation}\label{s2:model}
 H_\sigma=-\mathrm{Adj}+\sigma\diag(Z_x),\qquad \sigma>0.
\end{equation}
The domain is $\mathcal D=\{\psi\in\ell^2(\Z^3):\sum_x Z_x^2|\psi(x)|^2<\infty\}$. For each realization $H_\sigma$ is self-adjoint there, with the finitely supported vectors as a core (Lemma~\ref{s8:lem:operator}). The spectrum is almost surely $\R$ (Lemma~\ref{s8:lem:spectrum}). We reserve \emph{free band} for $[-6,6]$, the spectrum at $\sigma=0$. Changing the sign of the hopping gives a unitarily equivalent operator by multiplication by $(-1)^{x_1+x_2+x_3}$.

For a vector $\psi$ we write $\mu_\psi$ for its spectral measure, $\mu_x=\mu_{\delta_x}$, and $\mathcal H_\ac(H)$,
$\mathcal H_{\mathrm{pp}}(H)$ for the absolutely continuous and pure point subspaces. For $\im z\ne0$ let
$G(x,y;z)=\langle\delta_x,(H_\sigma-z)^{-1}\delta_y\rangle$; for a finite set $\Omega'\subset\Z^3$ let
$H_{\Omega'}$ be the restriction of $H_\sigma$ to $\ell^2(\Omega')$ (hopping between $\Omega'$ and its complement
removed) and $G_{\Omega'}(x,y;z)$ its Green function. The constant
\begin{equation}\label{s2:g0}
 g_0=\int_{[-\pi,\pi)^3}\frac{1}{6-2\sum_{j=1}^3\cos k_j}\,\frac{dk}{(2\pi)^3}=0.2527310098\ldots
\end{equation}
is one sixth of Watson's integral for the simple cubic lattice~\cite{Watson1939},
\[
 W_3=\frac1{\pi^3}\int_{[0,\pi]^3}\frac{dk}{1-\frac13\sum_j\cos k_j}
 =\frac{\sqrt6}{32\pi^3}\,\Gamma\bigl(\tfrac1{24}\bigr)\Gamma\bigl(\tfrac5{24}\bigr)\Gamma\bigl(\tfrac7{24}\bigr)\Gamma\bigl(\tfrac{11}{24}\bigr)
 =1.5163860591\ldots
\]
(the closed form is due to Glasser and Zucker~\cite{GlasserZucker1977}). The numerical value of $g_0$ is computed in
two independent ways, from this closed form and from the heat-kernel representation
$g_0=\int_0^\infty(e^{-2t}I_0(2t))^3\,dt$; the two values agree within the quadrature error estimate
$3\cdot10^{-10}$.
The coefficient $g_0$ sets the scale of the outer localization estimate in Theorem~\ref{s2:thmB}.

\subsection{Main results}

\begin{mainthm}[Absolutely continuous spectrum in the interior of the band]\label{s2:thmA}
Let $J\subset(-6,6)$ be nonempty and compact. There is $\sigma_0(J)>0$ such that for each fixed $\sigma\in(0,\sigma_0(J))$ there
is an event $\Omega_\sigma$ with $\Prob(\Omega_\sigma)=1$ on which:
\begin{enumerate}
 \item[(i)] $\chi_J(H_\sigma)\ell^2(\Z^3)\subset\mathcal H_\ac(H_\sigma)$; that is, the spectral restriction of
 $H_\sigma$ to $J$ is purely absolutely continuous;
 \item[(ii)] for every $x\in\Z^3$ the density of $\mu_x$ is strictly positive at Lebesgue-almost every point of the
 convex hull $\widehat J$ of $J$; in particular $\langle\delta_x,\chi_I(H_\sigma)\delta_x\rangle>0$ for every
 open interval $I$ with $|I\cap \widehat J|>0$, so every open subinterval of the interior of $J$ has positive
 spectral weight, and $\widehat J\subset\sigma_\ac(H_\sigma)$.
\end{enumerate}
The event $\Omega_\sigma$ depends on $\sigma$; the statement is made separately for each fixed $\sigma$.
\end{mainthm}

Theorem~\ref{s2:thmA} applies in particular to intervals containing $0$ or $\pm2$. The threshold may decrease as the distance from $J$ to either free band edge decreases.

\begin{gdefinition}[Fractional-moment localization region]\label{s2:def:fmr}
An open set $U\subset\R$ lies in the \emph{fractional-moment localization region} of $H_\sigma$ if there are
$s\in(0,1)$, $A<\infty$ and $\mu>0$ such that
\begin{equation}\label{s2:fmb}
 \E\,|G_{\Omega'}(x,y;z)|^s\le A\,e^{-\mu|x-y|_1}
\end{equation}
for every finite $\Omega'\subset\Z^3$, all $x,y\in\Omega'$ and all $z\in\C$ with $\operatorname{Re}z\in U$
(real $z$ included).
\end{gdefinition}

\begin{mainthm}[Localized tails]\label{s2:thmB}
For every $\varepsilon>0$ there is $\sigma_\varepsilon>0$ such that for every $\sigma\in(0,\sigma_\varepsilon)$ the
open set
\[
 U_{\varepsilon,\sigma}=\{E\in\R:\ |E|>6+(g_0+\varepsilon)\sigma^2\}
\]
lies in the fractional-moment localization region of $H_\sigma$, with $s=1/4$. Consequently, for such $\sigma$:
\eqref{s2:fmb} holds also for $\Omega'=\Z^3$ when $\im z\ne0$; there are $A'<\infty$, $\mu'>0$ with
\[
 \E\Bigl(\sup_{t\in\R}\bigl|\langle\delta_x,e^{-itH_\sigma}\chi_{U_{\varepsilon,\sigma}}(H_\sigma)\delta_y\rangle\bigr|\Bigr)
 \le A'e^{-\mu'|x-y|_1}\qquad(x,y\in\Z^3);
\]
and almost surely the spectrum of $H_\sigma$ in $U_{\varepsilon,\sigma}$ is pure point and fills
$U_{\varepsilon,\sigma}$.
\end{mainthm}

Theorems~\ref{s2:thmA} and~\ref{s2:thmB} together locate a transport transition on each side of the band in the
sense of Germinet and Klein~\cite{GerminetKlein2004}. For a lattice random operator they define, through annealed
time-averaged moments of $e^{-itH}X(H)\delta_0$ with energy cutoffs $X\in C^\infty_{c,+}$, a local lower transport
exponent $\beta(E)\in[0,1]$, the strong insulator region $\Sigma_{\mathrm{SI}}$ (strong Hilbert--Schmidt
dynamical localization) and the metallic transport region $\Sigma_{\mathrm{MT}}=\{E:\beta(E)>0\}$; the precise
definitions are recalled in Section~\ref{s9:sec:transport}.

\begin{maincor}[Outer transport mobility edges]\label{s2:corC}
Let $J\subset(-6,6)$ be a compact interval with nonempty interior and let $\varepsilon>0$. For every
$\sigma\in(0,\min\{\sigma_0(J),\sigma_\varepsilon\})$:
\begin{enumerate}
 \item[(i)] $\Sigma_{\mathrm{MT}}(\sigma)$ is a compact set, symmetric under $E\mapsto-E$, with
 \[
  J\cup(-J)\subset\Sigma_{\mathrm{MT}}(\sigma)\subset\bigl[-6-(g_0+\varepsilon)\sigma^2,\ 6+(g_0+\varepsilon)\sigma^2\bigr];
 \]
 \item[(ii)] $\beta(E)\ge1/6$ for every $E\in\Sigma_{\mathrm{MT}}(\sigma)$ and $\beta(E)=0$ for every
 $E\notin\Sigma_{\mathrm{MT}}(\sigma)$;
 \item[(iii)] $E_{\trn}(\sigma)=\max\Sigma_{\mathrm{MT}}(\sigma)$ and $-E_{\trn}(\sigma)$ are transport mobility
 edges in the sense of~\cite{GerminetKlein2004}: $\beta(\pm E_\trn)\ge1/6$ and $\beta=0$ on
 $\{|E|>E_\trn(\sigma)\}$;
 \item[(iv)] almost surely $\sigma_\ac(H_\sigma)\subset\Sigma_{\mathrm{MT}}(\sigma)$; hence
 $\max J\le\sup\sigma_\ac(H_\sigma)\le E_\trn(\sigma)\le 6+(g_0+\varepsilon)\sigma^2$ almost surely.
\end{enumerate}
Moreover $E_\trn(\sigma)\to6$ as $\sigma\downarrow0$.
\end{maincor}

The right endpoint of the absolutely continuous spectrum and the right endpoint of the transport region are defined by different measurements. Part~(iv) orders them. Equality, connectedness of the metallic region, and the spectral type immediately inside its outer boundary at fixed disorder remain open.

\subsection{The finite-volume certificate}\label{s2:sec:certificate}
Theorem~\ref{s2:thmA} is derived in Section~\ref{s8:sec:readout} from a finite-volume statement about the true
Gaussian operator on large tori, proved in Sections~3--7. We fix its form here.

\emph{Scales.} For $0<\sigma\le1/2$ put $n_0=\lfloor\log_4\sigma^{-2}\rfloor\ge1$, so that
$\sigma^24^{n_0}\in(1/4,1]$. For integers $m\ge4n_0$ put
\begin{equation}\label{s2:scales}
 \eta_m=\sigma^2 4^{n_0-m},\qquad L_m=4^{20m},\qquad N_m=L_m^3,\qquad \T_m=(\Z/L_m\Z)^3 .
\end{equation}
Thus $\eta_m\in(4^{-m-1},4^{-m}]$ and $\eta_mL_m\ge4^{19m-1}$. On $\T_m$ let $\mathrm{Adj}_m$ be the
nearest-neighbour adjacency matrix and, for $v\in\R^{\T_m}$, $H_m(v)=-\mathrm{Adj}_m+\diag(v)$. The true torus
operator is $H_{\sigma,m}=H_m(\sigma Z)$ with $(Z_x)_{x\in\T_m}$ independent standard Gaussians.

\begin{gdefinition}[Certificate event]\label{s2:def:cert}
Let $\Theta=(B,p_-,p_+,q_*)$ with $B,q_*>0$ and $0<p_-\le p_+$. For $E\in\R$ let $\mathcal S_{m,E}(\Theta)$ be
the set of $v\in\R^{\T_m}$ for which there exist $A\subset\T_m$ with $|A|\ge N_m/2$ and $r\in\C^A$ with
\[
 |r_i|\le B,\qquad p_-\le\im r_i\le p_+\qquad(i\in A),
\]
such that $H_m(v)-E-\eta_m\diag_A(r)$ is invertible and
\[
 \im\bigl[(H_m(v)-E-\eta_m\diag_A(r))^{-1}\bigr]_{ii}\ge q_*\qquad(i\in A).
\]
Here $\diag_A(r)$ is the diagonal matrix with entry $r_i$ at $i\in A$ and $0$ off $A$. The set
$\mathcal S_{m,E}(\Theta)$ is Borel (Lemma~\ref{s8:lem:borel}).
\end{gdefinition}

Every diagonal entry of $H_m(v)$ in the definition is a true potential value: the damping $\eta_m r_i$ is the only
artificial term, and it is carried by the sites of $A$ alone.

\begin{proposition}[Finite-volume certificate; Sections~3--7]\label{s2:prop:certificate}
For every compact interval $J\subset(-6,6)$ there is $\sigma_0(J)\in(0,1/2]$ such that for every
$\sigma\in(0,\sigma_0(J))$ there are constants $\Theta=\Theta(J,\sigma)$ with the following property. For every
$E\in J$ there is $m_0(\sigma,E)$ such that
\[
 \Prob\bigl(\sigma Z\in\mathcal S_{m,E}(\Theta)\bigr)\ge\tfrac12\qquad\text{for all }m\ge m_0(\sigma,E).
\]
\end{proposition}

\subsection{How to read the proof}\label{s2:sec:overview}\label{s2:sec:map}

The certificate involves the original Gaussian values on \emph{every} site. Its only adjustable quantities are the subset $A$ and the damping on $A$. The sweep constructs a witness using auxiliary random choices. Whenever it succeeds, the unconditioned potential belongs to the Borel event $\mathcal S_{m,E}(\Theta)$, so its success probability bounds the Gaussian probability of that event from below.

There are two inputs to the construction. Sections~\ref{g3:sec}--\ref{g5:sec} bound the probability of failure for a given history. Sections~\ref{s6:sec:init}--\ref{s7:sec:shifted} give the deterministic estimates that make a history admissible. More precisely, the stage induction in Proposition~\ref{s7:prop:induction} uses the local estimates of Section~\ref{g4:sec}. The history count then gives a certificate with probability at least $1-e^{-m}$ in Proposition~\ref{g5:prop-certificate}. Section~\ref{s8:sec:readout} needs only the lower bound $1/2$ stated above.

For the bulk spectral argument one can start with Section~\ref{s8:sec:readout}, taking the certificate as input. For the localized tails one can go directly to Section~\ref{s9:sec:tails} after the operator and averaging lemmas of Section~\ref{s8:sec:operator}. The two arguments first meet in the proof of Corollary~\ref{s2:corC}.

\section{Gaussian revelations and the single-site law}\label{g3:sec}

A trial reveals only part of a site potential. The unrevealed part must have the prescribed law even when past observations determine which site is visited next. We construct the potential from independent increments, give the conditional law of an adaptive query, and compare a trial up to its first large increment with one whose inputs are bounded. The cutoff is imposed before a matrix update. The actual potential at a site is always the sum of its original Gaussian increments.

We use [O] for OpenAI's uniform-disorder paper~\cite{OAI2026AC}. References to its equations and lemmas use the 23 September 2026 edition. Appendix~\ref{gA:sec} gives the hypotheses of the deterministic estimates imported from that paper.

Throughout Sections~\ref{g3:sec}--\ref{g5:sec} the dimension is $d=3$, the
parameters of~[O] are
\begin{equation}\label{g3:eq-params}
 \delta=.01,\quad \kappa=.005\delta,\quad \beta=.42\delta,\quad
 \beta_w=.36\delta,\quad e_0=.44\delta,\quad e_h=.46\delta,\quad
 \nu=10^{-5}\delta/3,
\end{equation}
and we add one exponent,
\begin{equation}\label{g3:eq-varsigma}
 \varsigma=10^{-6}\delta .
\end{equation}
Constants $c,C$ may change from line to line. They depend only on the compact
energy window $J$ of Section~\ref{s6:sec:init} and never on $m$, $E\in J$, the torus
volume, or the history of the construction.

\subsection{The scale schedule and the Gaussian increment array}\label{g3:sub-array}

Let $0<\sigma\le1/2$ and put
\begin{equation}\label{g3:eq-scales}
 n_0=\lfloor\log_4\sigma^{-2}\rfloor,\qquad
 u=\sigma^24^{n_0}\in(1/4,1],\qquad
 s_n=\sigma^24^{n_0-n}=u4^{-n},\qquad
 \eta=s_m,\qquad t_n=s_n+\eta,
\end{equation}
for an integer $m\ge4n_0$ and $n_0\le n\le m$. The bound $u\in(1/4,1]$ holds
because $4^{n_0}\le\sigma^{-2}<4^{n_0+1}$. This is the schedule
of~[O,~(3)] with $\lambda^2/3$ replaced by $\sigma^2$; in particular
$\frac14 4^{-n}<s_n\le4^{-n}$ and $t_n\asymp4^{-n}$ with absolute constants. Let
$L=4^{20m}$, $\T_L=(\Z/L\Z)^3$, $N=L^3$.

\paragraph{The increment array.}
On a probability space $(\Omega,\mathcal A,\Prob)$, depending on $m$, take
independent real random variables
\begin{equation}\label{g3:eq-increments}
 X_{i,n}\sim N(0,s_n-s_{n+1})\quad(i\in\T_L,\ n_0\le n<m),\qquad
 X_{i,*}\sim N(0,s_m)\quad(i\in\T_L),
\end{equation}
and define the true potential, the partial value and the residual by
\begin{equation}\label{g3:eq-true}
 \sigma Z_i=\sum_{n_0\le n<m}X_{i,n}+X_{i,*},\qquad
 P_{i,n}=\sum_{n_0\le k<n}X_{i,k},\qquad
 \xi_{i,n}=\sigma Z_i-P_{i,n}\quad(n_0\le n\le m).
\end{equation}
Since $\sum_{n_0\le n<m}(s_n-s_{n+1})+s_m=s_{n_0}=\sigma^2$, the variables
$Z_i$, $i\in\T_L$, are independent standard normal. The residual
$\xi_{i,n}=\sum_{n\le k<m}X_{i,k}+X_{i,*}$ is $N(0,s_n)$ and independent of
$P_{i,n}$. The periodic operator is
\begin{equation}\label{g3:eq-Hm}
 (H_mf)(i)=-\sum_{|e|_1=1}f(i+e)+\sigma Z_if(i)\qquad(f\in\C^{\T_L}),
\end{equation}
the negative-hopping convention of~[O, Section~2.1] and of
Section~\ref{sec:model}. In the notation of Section~\ref{s2:sec:certificate},
$\eta=\eta_m$, $L=L_m$, $N=N_m$, $\T_L=\T_m$ and $H_m=H_{\sigma,m}=H_m(\sigma Z)$. A new probability space is used for each $m$; no coupling
between different $m$ is needed, because the certificate of
Proposition~\ref{g5:prop-certificate} is a statement about the law of $H_m$
alone.

\paragraph{The three normalized scalars.}
[O] uses a fresh variable in three places. In each place the Gaussian array
supplies a centered normal variable with exactly the variance of~[O].
\begin{enumerate}
\item \emph{Ordinary stage $n\to n+1$.} Here $t=t_n$, the reserve fraction is
 $\theta=t_{n+1}/t_n$ and $w=1-\theta$. Then $wt=t_n-t_{n+1}=s_n-s_{n+1}=3s_n/4$,
 so the physical increment $X_{i,n}$ has variance $wt$. The port-normalized
 scalar of~[O,~(33)] is
 \begin{equation}\label{g3:eq-xi0-ordinary}
  \xi_0=X_{i,n}/\sqrt w=\sqrt t\,Z,\qquad Z:=X_{i,n}/\sqrt{wt}\sim N(0,1).
 \end{equation}
\item \emph{Final residual sweep.} Here $t=t_m=2\eta$, $w=\theta=1/2$, and the
 query is the whole residual $\xi_{i,m}=X_{i,*}\sim N(0,\eta)$; then
 $\xi_0=X_{i,*}/\sqrt w=\sqrt t\,Z$ with $Z=X_{i,*}/\sqrt\eta\sim N(0,1)$.
\item \emph{Heat at stage $j\le\lfloor m/2\rfloor$.} Here $t=t_j$, and the query
 is the whole residual $\xi=\xi_{x,j}\sim N(0,s_j)=N(0,t-\eta)$, as in
 [O,~(89)]; we write $\xi=\sqrt{t-\eta}\,Z$ with $Z\sim N(0,1)$, and
 $\eta/t\le Ct$ because $j\le m/2$.
\end{enumerate}

\paragraph{Auxiliary and order variables.}
Independently of the array~\eqref{g3:eq-increments}, the space carries the
auxiliary fair signs $\varepsilon^{\rm aux}_{n,T,a,i}$ of [O, Section~5.3]
(digit stage $n<m$, tile $T$, attempt $a\ge1$, site $i\in T$). Exactly as in~[O],
an auxiliary physical digit is $\sqrt{3s_n/4}\,\varepsilon^{\rm aux}_{n,T,a,i}$;
its port-normalized scalar is $\sqrt t\,\varepsilon^{\rm aux}$, so
$|\xi_0|=\sqrt t$. Each uniform order $\pi_{n,T,a}$ of the $M$ sites of a tile is
realized by independent \emph{choice variables} $\chi_{n,T,a,k}$, $1\le k\le M$,
with $\chi_{n,T,a,k}$ uniform on $\{1,\dots,M-k+1\}$: slot $k$ is the
$\chi_{n,T,a,k}$-th smallest not yet exposed site of $T$ in a fixed order of
$\T_L$. This gives a uniform permutation, and exposing slot $k$ reveals exactly
$\chi_{n,T,a,k}$. For the analysis only, the space also carries independent
variables $U_{i,n}$, $U_{i,*}$ and $U^{\rm heat}_{i,j}$, uniform on $[0,1]$
(Section~\ref{g3:sub-flag}). The construction never reads them.

The index set of all these families is countable, so the product measure exists.
The joint law of $(Z_i)_{i\in\T_L}$ is the standard Gaussian product law, and it
is the unconditional marginal of $\Prob$ on the true variables.

\subsection{Retained information and predictable sampling}\label{g3:sub-fresh}

The construction of~[O] reveals information by \emph{queries}: it chooses, as a
function of what is already known, a finite set of coordinates of the
independent families above and records their values. Every numerical state,
choice of pivot, ridge, tile order and accept/fail decision is a deterministic
measurable function of the recorded values. We use the following general fact.

\begin{lemma}[Predictable sampling]\label{g3:lem-sampling}
Let $I$ be a countable set and $(W_\alpha)_{\alpha\in I}$ independent random
elements of standard Borel spaces $E_\alpha$, with laws $\mu_\alpha$. For finite
$F\subset I$ write $W_F=(W_\alpha)_{\alpha\in F}$ and
$\mu_F=\bigotimes_{\alpha\in F}\mu_\alpha$. Let $\mathcal G_0$ be a
$\sigma$-field independent of $(W_\alpha)_{\alpha\in I}$. Let
$Q_1,Q_2,\dots$ be random finite subsets of $I$, and put
$S_k=Q_1\cup\dots\cup Q_k$ and
$\mathcal G_k=\mathcal G_{k-1}\vee\sigma(Q_k,W_{Q_k})$. Assume that $Q_k$ is
$\mathcal G_{k-1}$-measurable and $Q_k\cap S_{k-1}=\emptyset$. Then for every
$k\ge0$, every finite $F\subset I$ and every bounded measurable $f$ on
$E_F=\prod_{\alpha\in F}E_\alpha$,
\begin{equation}\label{g3:eq-sampling}
 \E\bigl[f(W_F)\mathbf 1_{\{F\cap S_k=\emptyset\}}\bigm|\mathcal G_k\bigr]
 =\mathbf 1_{\{F\cap S_k=\emptyset\}}\,\mu_F(f)\qquad\text{a.s.}
\end{equation}
In particular, on $\{Q_{k+1}=F\}$ the conditional law of $W_{Q_{k+1}}$ given
$\mathcal G_k$ is $\mu_F$. The same statements hold with $k$ replaced by any
almost surely finite stopping time $\varkappa$ of $(\mathcal G_k)$ and
$\mathcal G_k$ replaced by $\mathcal G_\varkappa$.
\end{lemma}

\begin{proof}
[Proved] Induction on $k$. For $k=0$, \eqref{g3:eq-sampling} is the independence
of $\mathcal G_0$ and the family. Assume \eqref{g3:eq-sampling} at $k$, for all
finite $F$ and all bounded $f$. By linearity we may take $f\ge0$. Since $Q_{k+1}$ is
$\mathcal G_k$-measurable and takes countably many values, $\mathcal G_{k+1}$ is
generated by the $\pi$-system of sets
\[
 A=A_k\cap\{Q_{k+1}=G\}\cap\{W_G\in B\},
 \qquad A_k\in\mathcal G_k,\ G\subset I\text{ finite},\ B\subset E_G\text{ Borel},
\]
whose union is $\Omega$ (partition according to the value of $Q_{k+1}$). On $A$ one has
$S_{k+1}=S_k\cup G$ and $G\cap S_k=\emptyset$. If $F\cap G\ne\emptyset$, both
sides of \eqref{g3:eq-sampling} at $k+1$ vanish on $A$. If $F\cap G=\emptyset$, put
$D=A_k\cap\{Q_{k+1}=G\}\cap\{F\cap S_k=\emptyset\}$. On $D$, both $F$ and $G$ are disjoint from $S_k$. The induction hypothesis applied to $F\cup G$ therefore gives
\[
 \E[\mathbf1_D f(W_F)\mathbf1_B(W_G)]
 =\Prob(D)\,\mu_F(f)\mu_G(B)
 =\mu_F(f)\,\E[\mathbf1_D\mathbf1_B(W_G)] .
\]
The second equality uses the hypothesis for $G$. On $A$, disjointness of $F$ from $S_{k+1}$ is precisely its disjointness from $S_k$. This proves the required integral identity on each generating event. A countable partition by the value of $Q_{k+1}$ gives the identity on $\Omega$, so the monotone class theorem extends it to $\mathcal G_{k+1}$. Restricting~\eqref{g3:eq-sampling} to $\{Q_{k+1}=F\}$ yields the asserted conditional law of the next block.

For a stopping time $\varkappa$ with $\Prob(\varkappa<\infty)=1$ and
$D\in\mathcal G_\varkappa$, the sets $D\cap\{\varkappa=k\}\in\mathcal G_k$ exhaust
$D$ up to a null set, and on $\{\varkappa=k\}$ one has $S_\varkappa=S_k$. Summing
\eqref{g3:eq-sampling} over $k$ against these sets gives the stopped identity.
\end{proof}

\paragraph{The retained filtration.}
Let $(W_\alpha)$ be the union of the families of
Section~\ref{g3:sub-array}: the increments $X_{i,n}$, $X_{i,*}$, the auxiliary
signs, the choice variables, and the analysis variables $U$. The construction
of Sections~\ref{g4:sec}--\ref{g5:sec} is a query process in the sense of
Lemma~\ref{g3:lem-sampling} with $\mathcal G_0$ trivial: an operation queries
one choice variable (a slot is exposed), one increment $X_{i,n}$ (an ordinary
coupled slot), one auxiliary sign (a pending slot), or a whole \emph{block}
\begin{equation}\label{g3:eq-block}
 \mathcal B_{i,n}=\{(i,n),(i,n+1),\dots,(i,m-1),(i,*)\}
\end{equation}
(a heat at stage $n$, a final-sweep slot, or a core completion). The
construction never queries the same coordinate twice, and it never queries any
$U$. We call $\mathcal F^{\rm ret}_k=\mathcal G_k$, restricted to the
coordinates read by the construction, the \emph{retained history}; failed trials
are rolled back numerically but their answers stay in $\mathcal F^{\rm ret}$.

\begin{corollary}[Gaussian conditional freshness]\label{g3:cor-fresh}
At every almost surely finite stopping time of the retained filtration, and
conditionally on the stopped $\sigma$-field, the following hold. The
unqueried increments are independent with their laws~\eqref{g3:eq-increments},
jointly with the unused auxiliary signs, the unexposed choice variables and
all variables $U$. If the next operation queries the single increment $(i,n)$,
then $Z=X_{i,n}/\sqrt{s_n-s_{n+1}}$ is conditionally $N(0,1)$. If it queries
the block $\mathcal B_{i,n}$, then the sum $\xi_{i,n}$ is conditionally
$N(0,s_n)$, and $\xi_{i,n}/\sqrt{s_n}$ is conditionally $N(0,1)$. The next
exposed slot of a tile trial is conditionally uniform among the unexposed sites
of the tile.
\end{corollary}

\begin{proof}
[Proved] Lemma~\ref{g3:lem-sampling} with $\mathcal G_0$ trivial and the family of
Section~\ref{g3:sub-array}. A block sum of independent centered normal variables
is centered normal with the summed variance $s_n$. The slot statement is the
conditional uniformity of $\chi_{n,T,a,k}$ on $\{1,\dots,r_k\}$, $r_k=M-k+1$.
\end{proof}

This is the Gaussian replacement for [O, Lemma~2.2]. Unlike the uniform case, the
conditional law of an unqueried residual is not a shifted interval law that
depends on revealed digits. The increments are independent, so the conditional
law of an unqueried block is its prior law.

\subsection{Principal matrices}\label{g3:sub-minors}

\begin{lemma}[Generic invertibility]\label{g3:lem-minors}
Fix $E\in\R$. Let $\mathsf K$ be a finite set and let $V^{(\ell)}\in\R^{\T_L}$,
$\ell\in\mathsf K$, be random vectors such that for every map
$\ell:\T_L\to\mathsf K$ the vector $(V^{(\ell(x))}_x)_{x\in\T_L}$ has a density on
$\R^N$. For a map $\ell$ put $H^{\ell}=-\mathrm{Adj}+\diag(V^{(\ell(x))}_x)$. Then
almost surely, for every map $\ell$ and every nonempty $S\subset\T_L$, the
principal matrix $(H^\ell-E)_{SS}$ is invertible. In particular, almost surely
every principal matrix of $H_m-E$ is invertible.
\end{lemma}

\begin{proof}
[Proved] Fix $\ell$ and $S$. The determinant of $(H^\ell-E)_{SS}$ is a polynomial
in the variables $v_x=V^{(\ell(x))}_x$, $x\in S$. The monomial
$\prod_{x\in S}v_x$ arises only from the product of the diagonal entries, with
coefficient $1$. So the polynomial is nonzero, and its zero set has Lebesgue
measure zero (induction on the number of variables and Fubini). Because the law
of $(v_x)$ has a density, the determinant vanishes with probability zero. There
are finitely many pairs $(\ell,S)$. The last statement is the case
$|\mathsf K|=1$, $V^{(1)}=\sigma Z$.
\end{proof}

The probability-one event of Lemma~\ref{g3:lem-minors} is fixed once and for
all. It is not queried and adds no information to the retained filtration.
[O, Section~2.3] uses exactly this event for the uniform law. With it, the
matrix state of [O, Section~2.3] is defined verbatim at every committed state:
the active and terminal sets $A,T$; the real symmetric Schur matrix
$M=(\mathcal H-E)_{AA}-(\mathcal H-E)_{AT}(\mathcal H-E)_{TT}^{-1}(\mathcal H-E)_{TA}$,
where $\mathcal H$ carries the current partial values on $A$ and true values on
$T$; the damped inverse $g=(M-t\diag r)^{-1}$; and $h=\sqrt t\,g$,
$K=h\circ h$, $F=|h|^2$, $p=\im r$, $q=Fp$, $D=\diag(pq)-\diag(p)F\diag(p)$,
$X=D^+$. The Ward identity $h\diag(p)h^*=\im g$, $Fp=q$ of [O,~(5)] is an
algebraic identity for real symmetric $M$ (Appendix~\ref{gA:sec}, item~A1). No
bound on the potential enters these definitions. Real potential values of any
size enter $M$ only through the real symmetric part.

\subsection{The tail flag and the surrogate}\label{g3:sub-flag}

For $\Lambda\ge2$ let $\phi$ be the standard normal density, and put
\begin{equation}\label{g3:eq-qd}
 q_\Lambda=\Prob(Z>\Lambda),\qquad
 d_\Lambda^2=\E[Z^2\mid Z>\Lambda]=1+\frac{\Lambda\phi(\Lambda)}{q_\Lambda},\qquad
 b_\Lambda=\frac{-\Lambda+\sqrt{12d_\Lambda^2-3\Lambda^2}}2 .
\end{equation}
The formula for $d_\Lambda^2$ follows from
$\int_\Lambda^\infty z^2\phi(z)\,dz=\Lambda\phi(\Lambda)+q_\Lambda$, which is
integration by parts with $\phi'(z)=-z\phi(z)$. Define
$\Psi_\Lambda:\R\times[0,1]\to\R$ by
\begin{equation}\label{g3:eq-Psi}
 \Psi_\Lambda(z,v)=
 \begin{cases}
  z,& |z|\le\Lambda,\\
  \operatorname{sgn}(z)\,\bigl(\Lambda+(b_\Lambda-\Lambda)v\bigr),& |z|>\Lambda .
 \end{cases}
\end{equation}

\begin{lemma}[The surrogate]\label{g3:lem-surrogate}
Let $\Lambda\ge2$, let $Z\sim N(0,1)$ and $U\sim\mathrm{Unif}[0,1]$ be
independent, and put $Y=\Psi_\Lambda(Z,U)$. Then:
\begin{enumerate}
\item $\Lambda^2+1\le d_\Lambda^2\le\Lambda^2+2$ and
 $\Lambda<b_\Lambda<\Lambda+2/\Lambda\le2\Lambda$;
\item $Y=Z$ on $\{|Z|\le\Lambda\}$, and
 $\Prob(|Z|>\Lambda)=2q_\Lambda\le e^{-\Lambda^2/2}$;
\item $Y$ is symmetric, $\E Y=0$ and $\E Y^2=1$;
\item $|Y|\le b_\Lambda\le2\Lambda$;
\item $\E|Y|^p\le2^p\E|Z|^p$ for every $p>0$;
\item $Y$ has the density
 $\phi(y)\mathbf 1_{\{|y|\le\Lambda\}}
  +\frac{q_\Lambda}{b_\Lambda-\Lambda}\mathbf 1_{\{\Lambda<|y|\le b_\Lambda\}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
[Proved] (1) Since $z/\Lambda\ge1$ on $[\Lambda,\infty)$,
$q_\Lambda\le\int_\Lambda^\infty(z/\Lambda)\phi(z)dz=\phi(\Lambda)/\Lambda$, so
$\Lambda\phi(\Lambda)/q_\Lambda\ge\Lambda^2$. For the reverse bound let
$f(x)=q_x-x\phi(x)/(1+x^2)$. A direct computation using $\phi'=-x\phi$ gives
\[
 \frac{d}{dx}\frac{x\phi(x)}{1+x^2}=\phi(x)\frac{1-2x^2-x^4}{(1+x^2)^2},
 \qquad f'(x)=-\frac{2\phi(x)}{(1+x^2)^2}<0 .
\]
Since $f(x)\to0$ as $x\to\infty$, $f>0$; that is,
$q_\Lambda\ge\Lambda\phi(\Lambda)/(1+\Lambda^2)$, and
$\Lambda\phi(\Lambda)/q_\Lambda\le1+\Lambda^2$. This proves the bounds on
$d_\Lambda^2$. The function $\psi(b)=(b^2+b\Lambda+\Lambda^2)/3$ is strictly
increasing on $[0,\infty)$, and $b_\Lambda$ is the positive root of
$\psi(b)=d_\Lambda^2$. Since $\psi(\Lambda)=\Lambda^2<d_\Lambda^2$ and
$\psi(\Lambda+2/\Lambda)=\Lambda^2+2+4/(3\Lambda^2)>d_\Lambda^2$, we get
$\Lambda<b_\Lambda<\Lambda+2/\Lambda$; and $2/\Lambda\le\Lambda$ for $\Lambda\ge2$.

(2) The first claim is the definition. By symmetry and the bound just proved,
$2q_\Lambda\le2\phi(\Lambda)/\Lambda=\sqrt{2/\pi}\,e^{-\Lambda^2/2}/\Lambda
\le e^{-\Lambda^2/2}$.

(3) The law of $Z$ is symmetric. On $\{|Z|>\Lambda\}$ the modulus of $Y$ is a
function of $U$ alone, and $U$ is independent of $\operatorname{sgn}Z$. Hence
$Y\stackrel d=-Y$, and $\E Y=0$ because $|Y|\le|Z|+b_\Lambda$ is integrable. With
$V=\Lambda+(b_\Lambda-\Lambda)U$ one has
$\E V^2=(b_\Lambda^3-\Lambda^3)/(3(b_\Lambda-\Lambda))=\psi(b_\Lambda)=d_\Lambda^2$.
Therefore
\[
 \E Y^2=\E[Z^2;|Z|\le\Lambda]+2q_\Lambda d_\Lambda^2
 =\E[Z^2;|Z|\le\Lambda]+\E[Z^2;|Z|>\Lambda]=1 .
\]

(4) is immediate from (1). (5) On $\{|Z|\le\Lambda\}$, $|Y|=|Z|$. On the
complement $|Y|\le2\Lambda<2|Z|$. Hence $|Y|^p\le2^p|Z|^p$ pointwise.

(6) For a Borel set $A$, $\Prob(Y\in A)=\int_{A\cap[-\Lambda,\Lambda]}\phi
+q_\Lambda\Prob(V\in A)+q_\Lambda\Prob(-V\in A)$, and $V$ is uniform on
$[\Lambda,b_\Lambda]$.
\end{proof}

A quadrature check of (1)--(5) for $\Lambda\in\{2,2.5,3,4,5,6,8\}$ is saved
with this paper's sources [Numerical]; the proof above does not use it.

\paragraph{The flag.}
At the stage parameter $t$ of a query put
\begin{equation}\label{g3:eq-Lambda}
 \Lambda=\Lambda(t)=t^{-\varsigma},\qquad\Gamma=\Gamma(t)=8\Lambda(t).
\end{equation}
Small $t$ gives $\Lambda\ge2$. A \emph{true scalar query} is one of the three
queries of Section~\ref{g3:sub-array}: an ordinary coupled slot, a final-sweep
slot, or a heat. Its \emph{standardized value} is the variable $Z\sim N(0,1)$
defined there. The query is \emph{flagged} if $|Z|>\Lambda(t)$. The
construction of Section~\ref{g4:sec} tests the flag immediately after the
answer is recorded and before any numerical update is made with it. Queries of
auxiliary signs are never flagged; they have $|\xi_0|=\sqrt t$. Core
completions (Section~\ref{g4:sub-core}) reveal true values without any test.

\subsection{The stopped comparison}\label{g3:sub-comparison}

[O] bounds the failure probability of each \emph{trial} (a tile trial or a
clearing preparation) using a fresh scalar of bounded size. We transfer these
bounds to the Gaussian law by comparing the actual trial with a \emph{shadow}
trial that uses $Y=\Psi_\Lambda(Z,U)$ in place of $Z$ and has no flag.

\paragraph{Abstract trials.}
Fix an a.s.\ finite stopping time $\varkappa_0$ of the retained filtration, the
start of a trial, and write $\mathcal F_0=\mathcal F^{\rm ret}_{\varkappa_0}$. A
\emph{rule} $\mathsf R$ is a deterministic procedure that, from $\mathcal F_0$
and the inputs received so far, either stops with an outcome in
$\{\mathrm{FAIL},\mathrm{DONE}\}$ or performs its next query. A query is of one of
the following kinds: an order variable; an auxiliary sign; or a true scalar
query, which returns a real input $y$ to $\mathsf R$. The trial stops after at
most $M$ true scalar queries ($M$ deterministic). The \emph{actual trial}
answers a true scalar query with the standardized value $Z$; if $|Z|>\Lambda$
it stops at once with outcome FAIL. The \emph{shadow trial} runs $\mathsf R$
with the same order variables and auxiliary signs, answers the $k$-th true
scalar query with $Y=\Psi_\Lambda(Z,U)$, where $U$ is the analysis variable
attached to the queried coordinate, and has no flag.

\begin{lemma}[Stopped comparison]\label{g3:lem-comparison}
In this setting, almost surely,
\begin{equation}\label{g3:eq-comparison}
 \Prob(\text{actual FAIL}\mid\mathcal F_0)
 \le\Prob(\text{shadow FAIL}\mid\mathcal F_0)+Me^{-\Lambda^2/2}.
\end{equation}
Moreover, let $\mathcal G^{\rm sh}_{k}$ be the shadow history: $\mathcal F_0$
together with all coordinates queried by the shadow trial up to its $k$-th
operation, the $U$ attached to each true scalar query included. Conditionally on
$\mathcal G^{\rm sh}_{k-1}$, the input of a true scalar query at operation $k$
has the law of $\Psi_\Lambda(Z,U)$ with $Z,U$ independent standard normal and
uniform. Every other query answers with its prior conditional law, as in
Corollary~\ref{g3:cor-fresh}.
\end{lemma}

\begin{proof}
[Proved] The two trials use the same rule, the same order variables and the same
auxiliary signs. At an unflagged true scalar query, $Y=Z$ by
Lemma~\ref{g3:lem-surrogate}(2). By induction on the number of operations, the
two trials perform the same queries and receive the same inputs up to and
including the first flagged true scalar query reached by the shadow trial. Call
the event that such a query exists $\mathcal E$. Off $\mathcal E$, the actual
trial never sees a flag, and its outcome equals the shadow outcome. On
$\mathcal E$, the shadow trial has reached that flagged query before stopping.
Hence
\[
 \{\text{actual FAIL}\}\subset\{\text{shadow FAIL}\}\cup\mathcal E .
\]
Let $Z_{(k)}$ denote the standardized value of the $k$-th true scalar query of
the shadow trial, with $\mathcal G^{\rm sh}_{(k)-}$ its pre-query history.
Consider the query process that follows the construction up to the stopping time
$\varkappa_0$ and then the shadow trial, which also queries the $U$ attached to
each of its true scalar queries. Its $k$-th query set is predictable, because
$\{\varkappa_0\ge k\}$ is determined by the first $k-1$ operations. Its query sets
are pairwise disjoint, because the shadow trial queries only coordinates that
are unqueried at $\varkappa_0$, together with variables $U$, which the
construction never queries. Lemma~\ref{g3:lem-sampling}, with $\mathcal G_0$
trivial and at the stopping time of the $k$-th true scalar query, shows that
$(Z_{(k)},U_{(k)})$ is conditionally standard normal times uniform given
$\mathcal G^{\rm sh}_{(k)-}\supset\mathcal F_0$. Therefore
\[
 \Prob(\mathcal E\mid\mathcal F_0)
 \le\sum_{k\le M}\E\bigl[\mathbf 1_{\{\text{query }k\text{ reached}\}}
 \Prob(|Z_{(k)}|>\Lambda\mid\mathcal G^{\rm sh}_{(k)-})\bigm|\mathcal F_0\bigr]
 \le M\cdot2q_\Lambda\le Me^{-\Lambda^2/2}.
\]
This proves \eqref{g3:eq-comparison}. The second assertion follows from the same
conditional law, because the shadow input $\Psi_\Lambda(Z_{(k)},U_{(k)})$ is a
fixed function of that pair.
\end{proof}

The comparison conditions only on histories already reached. It never
conditions on the future success of a trial. The shadow trial is an analysis
device: the actual construction and its retained filtration never contain $U$,
and the event in \eqref{g3:eq-comparison} is an event of the actual
construction.

\paragraph{Shadow terminal matrices.}
A shadow clearing preparation provisionally eliminates each heat pivot $x$ at
stage $j$ with the value $P_{x,j}+\sqrt{s_j}\,\Psi_\Lambda(\xi_{x,j}/\sqrt{s_j},
U^{\rm heat}_{x,j})$ in place of the true value $\sigma Z_x$. [O, Proposition~6.6]
assumes that every terminal principal matrix met during the preparation is
invertible. In the shadow trial this follows from Lemma~\ref{g3:lem-minors}
applied to the finite family
\[
 V^{(0)}_x=\sigma Z_x,\qquad
 V^{(j)}_x=P_{x,j}+\sqrt{s_j}\,\Psi_{\Lambda(t_j)}(\xi_{x,j}/\sqrt{s_j},U^{\rm heat}_{x,j})
 \quad(n_0\le j\le m).
\]
For a fixed map $\ell$, the coordinates $V^{(\ell(x))}_x$ are functions of the
disjoint independent families $\{X_{x,\cdot},U^{\rm heat}_{x,\cdot}\}$, so they are
independent. Each has a density: $\sigma Z_x$ is normal, and $V^{(j)}_x$ is the sum
of the independent variable $P_{x,j}$ and a variable with a density
(Lemma~\ref{g3:lem-surrogate}(6)). Every terminal set reachable by a shadow
preparation carries, at each site, one of these values. Hence almost surely all
terminal principal matrices of all shadow preparations are invertible
[Proved]. The surrogate is continuous so that no point mass makes a provisional
shadow minor singular with positive probability.

\subsection{Single-site estimates}\label{g3:sub-scalars}

We now prove the moment bounds of [O,~(35)] and [O,~(97)] for the shadow
scalars. Their pathwise bound grows like $\Lambda$; their conditional moments
are exactly those of [O].

\paragraph{The $\Lambda$-interface.}
A real scalar $\xi_0$ satisfies the \emph{$\Lambda$-interface at scale $t$}
with respect to a history $\mathcal F$ if
\begin{equation}\label{g3:eq-interface}
 \E(\xi_0\mid\mathcal F)=0,\qquad
 \E(\xi_0^2\mid\mathcal F)=t,\qquad
 |\xi_0|\le2\Lambda\sqrt t,\qquad
 \E(|\xi_0|^p\mid\mathcal F)\le(1+2^p\mu_p)\,t^{p/2}\quad(p>0),
\end{equation}
where $\mu_p=\E|Z|^p$. This replaces the interface of [O,~(33)], which
has $|\xi_0|\le C\sqrt t$ with a fixed $C$. By Lemmas~\ref{g3:lem-surrogate}
and~\ref{g3:lem-comparison}, every input of a shadow trial satisfies
\eqref{g3:eq-interface}: a true scalar input of an ordinary or final sweep is
$\sqrt t\,Y$, and an auxiliary input is $\sqrt t\,\varepsilon$ with
$\varepsilon$ a fair sign. In the lemmas below the prestate quantities
$g_{xx},r_x$ are fixed, and expectations are conditional on the prestate and on
the selected port.

\begin{lemma}[Deletion scalar]\label{g3:lem-gamma}
Let $|g_{xx}|+|r_x|\le C_0$, let $\xi_0$ satisfy \eqref{g3:eq-interface}, and put
\[
 \gamma=\frac{\xi_0+tr_x}{\sqrt t\,[1+(\xi_0+tr_x)g_{xx}]},\qquad
 z_x=\sqrt t\,(g_{xx}-r_x).
\]
There are $C,t_0>0$, depending only on $C_0$, such that for $0<t\le t_0$ the
denominator has modulus at least $1/2$, and
\begin{equation}\label{g3:eq-gamma}
 |\gamma|\le\Gamma,\qquad
 \E\gamma=-z_x+O(t),\qquad
 \E\gamma^2=1+O(\sqrt t),\qquad
 \E|\gamma|^2=1+O(\sqrt t),\qquad
 \E|\gamma|^p\le C_p,
\end{equation}
where the implied constants depend only on $C_0$ (and on $p$ for the last one).
None of them depends on $\Lambda$.
\end{lemma}

\begin{proof}
[Proved] Write $\epsilon=\sqrt t$, $\xi_0=\epsilon Y$ and $s=Y+\epsilon r_x$, so
that $\xi_0+tr_x=\epsilon s$ and $\gamma=s/(1+a)$ with $a=\epsilon g_{xx}s$. By
\eqref{g3:eq-interface}, $\E Y=0$, $\E Y^2=1$, $\E|Y|^p\le1+2^p\mu_p$ and
$|s|\le2\Lambda+C_0\epsilon$, hence
$|a|\le C_0\epsilon(2\Lambda+C_0\epsilon)\le1/2$ once
$t^{1/2-\varsigma}\le1/(8C_0)$ and $t\le1/(8C_0^2)$. Then
$|\gamma|\le2|s|\le4\Lambda+2C_0\epsilon\le8\Lambda=\Gamma$. Next, $|\gamma|\le2|s|$
and $\E|s|^p\le C_p$ give the last bound in \eqref{g3:eq-gamma}. Using
$(1+a)^{-1}=1-a+a^2-a^3(1+a)^{-1}$ and $|a|\le1/2$,
\[
 \gamma=s-\epsilon g_{xx}s^2+\epsilon^2g_{xx}^2s^3+\rho_1,\qquad
 |\rho_1|\le2C_0^3\epsilon^3|s|^4 .
\]
Since $\E Y=0$ and $\E Y^2=1$, we have $\E s=\epsilon r_x$ and
$\E s^2=1+\epsilon^2r_x^2$. Moreover $\E|s|^k\le C_k$. Hence
\[
 \E\gamma=\epsilon r_x-\epsilon g_{xx}+O(\epsilon^2)=-z_x+O(t).
\]
Similarly $(1+a)^{-1}=1-a+\rho_2$ with $|\rho_2|\le2|a|^2$, so
$\gamma=s-\epsilon g_{xx}s^2+s\rho_2$ and
\[
 \gamma^2=s^2-2\epsilon g_{xx}s^3+\rho_3,\qquad
 |\rho_3|\le C\epsilon^2(|s|^4+|s|^5+|s|^6).
\]
Taking expectations, $\E\gamma^2=1+O(\epsilon)$, since
$|\E s^3|\le C$. The same expansion of $|\gamma|^2=\gamma\bar\gamma$ gives
$\E|\gamma|^2=1+O(\epsilon)$. Every remainder is a fixed polynomial in $|s|$
with coefficients bounded by powers of $C_0$, so the constants do not depend on
$\Lambda$.
\end{proof}

\begin{lemma}[Heat coefficient]\label{g3:lem-heat}
Let $|g_{xx}|+|r_x|\le C_0$ and $0\le\eta/t\le C_0t$. Let
$\xi=\sqrt{t-\eta}\,Y$, where conditionally $\E Y=0$, $\E Y^2=1$, $|Y|\le2\Lambda$
and $\E|Y|^p\le2^p\mu_p$. Put
\[
 c_x=-\frac{\xi+tr_x}{\sqrt t\,\{1+(\xi+tr_x)g_{xx}\}} .
\]
Then for $0<t\le t_0(C_0)$,
\begin{equation}\label{g3:eq-heat}
 |c_x|\le\Gamma,\qquad
 \E c_x=\sqrt t\,(g_{xx}-r_x)-\frac\eta{\sqrt t}\,g_{xx}+O(t),\qquad
 \E|c_x|^2=1+O(\sqrt t+\eta/t),\qquad
 \E|c_x|^p\le C_p,
\end{equation}
with constants independent of $\Lambda$. If moreover
$|g_{xx}-r_x|\le C_0t^{\beta_w}$ and $\beta_w<1/2$, then
$|\E c_x|\le C\sqrt t\,t^{\beta_w}$.
\end{lemma}

\begin{proof}
[Proved] Put $\varrho=\sqrt{1-\eta/t}\in[1-C_0t,1]$. Then
$\xi/\sqrt t=\varrho Y$, and $c_x=-\gamma$, where $\gamma$ is the scalar of
Lemma~\ref{g3:lem-gamma} computed with $s=\varrho Y+\epsilon r_x$ in place of
$Y+\epsilon r_x$. That proof applies verbatim. The only change is
$\E s^2=\varrho^2+\epsilon^2r_x^2=1-\eta/t+t r_x^2$. Hence
\[
 \E c_x=-\bigl[\epsilon r_x-\epsilon g_{xx}\E s^2\bigr]+O(t)
 =\sqrt t\,(g_{xx}-r_x)-\frac{\eta}{\sqrt t}\,g_{xx}+O(t),
\]
and $\E|c_x|^2=\varrho^2+O(\sqrt t)=1+O(\sqrt t+\eta/t)$. The last assertion
follows from $\eta/\sqrt t\le C_0t^{3/2}$ and $t\le t^{1/2+\beta_w}$.
\end{proof}

Lemmas~\ref{g3:lem-gamma}--\ref{g3:lem-heat} are the Gaussian replacements
for [O,~(35)] (Lemma~4.2) and [O,~(97)] (Lemma~6.4). The conditional means
and second moments are those of~[O] with the same error orders. The only
change is the pathwise bound: $\Gamma=8t^{-\varsigma}$ in place of a constant.
Sections~\ref{g4:sec}--\ref{g5:sec} track where that pathwise bound enters.

\subsection{Exponential tilts}\label{g3:sub-tilt}

The locality estimates of [O, Lemmas~5.1, 5.2, 6.2, 7.2] conjugate the damped
matrix by spatial exponential weights. We record why they hold for unbounded
real potentials.

\begin{lemma}[Tilting commutes with the potential]\label{g3:lem-tilt}
Let $\varphi:\T_L\to\R$ be constant on each connected component of the terminal
set and $1$-Lipschitz for the collapsed distance $d_T$ of [O, Section~5.1], and let
$\Theta_u=\diag(e^{u\varphi})$ for $u\ge0$. Let $\mathcal H=-\mathrm{Adj}+\diag(v)$
with arbitrary real $v\in\R^{\T_L}$, with the terminal block
$(\mathcal H-E)_{TT}$ invertible. Then $\Theta_u\diag(v)\Theta_u^{-1}=\diag(v)$.
Each terminal Schur block $(\mathcal H-E)_{CC}^{-1}$, $C$ a terminal component,
commutes with $\Theta_u$ restricted to $C$. The tilted hopping satisfies
$\|\Theta_u\mathrm{Adj}\,\Theta_u^{-1}-\mathrm{Adj}\|\le6(e^{u}-1)$. None of
these statements involves a bound on $v$.
\end{lemma}

\begin{proof}
[Proved] Diagonal matrices commute. On a terminal component $C$, $\Theta_u$ is a
scalar multiple of the identity, so it commutes with every $C\times C$ matrix.
Each hopping entry $(i,j)$ with $|i-j|_1=1$ is multiplied by
$e^{u(\varphi_i-\varphi_j)}$, and $|\varphi_i-\varphi_j|\le1$; each row has at
most $6$ such entries, and the same holds for columns, so Schur's test gives the
stated bound.
\end{proof}

In [O, Lemmas~5.1, 5.2, 6.2, 7.2] the potential enters the tilted matrices only
through $\diag(v)$ and through the inverse terminal blocks. By
Lemma~\ref{g3:lem-tilt} both are unchanged by the conjugation. The terminal block
is block diagonal over terminal components, because distinct components are
not adjacent. We checked the source of [O, Sections~3--7] for every use of the
coupling and of the support $[-1,1]$: the coupling appears there only through
the scale schedule [O,~(3)], in the parameter $a_\lambda=u$ of
[O, Section~7.4], and in the final-sweep digit formula of [O, Section~5.3]; the
support bound $|V_i|\le1$ is never invoked. Hence those lemmas hold verbatim for
Gaussian potentials (Appendix~\ref{gA:sec}, items A5--A8). This is the sense in
which the single-site estimates of~[O] are taken ``under tilt'': spatial tilts
never see the site law. A tilt of the \emph{law}, that is, a conditional law of
a partially revealed site, does not arise, by Corollary~\ref{g3:cor-fresh}.

\section{Local sweeps and clearings under the Gaussian law}\label{g4:sec}

A large Gaussian draw has two effects. It stops the local trial before the draw enters the matrix, and it changes which variables are available on a retry. We first specify the marking rule that records this information. We then estimate a trial at a valid prestate, and finally show how to return the vertices of a failed trial to the construction. The bounds needed for counting are the conditional probabilities in Propositions~\ref{g4:prop-trial} and~\ref{g4:prop-clearing}.

We write $\ell=1+\log(1/t)$, $H_*=t^{1+\delta}$, $\Lambda=t^{-\varsigma}$ and $\Gamma=8\Lambda$. The Ward identity gives $\|K\|\le\|F\|\le C$ at a prestate. The absolute row estimate required for the local trial follows from the shifted contraction in Proposition~\ref{s7:prop:row}. Appendix~\ref{gA:sec} records the other deterministic inputs.

\subsection{The construction with the tail flag}\label{g4:sub-rules}

The construction is that of [O, Sections~5.3, 7 and~8], with the Gaussian
array of Section~\ref{g3:sub-array} in place of the binary digits and with one
added test. We list the rules in full, because the retained-history invariant
depends on them.

\paragraph{Site states.} At each committed state the sites are partitioned into
active and terminal sites. A terminal site carries its true value $\sigma Z_i$,
has been Schur-eliminated, and never changes again. An active site is
\emph{coupled} or \emph{pending}. Initially, at stage $n_0$, every site is
active and coupled, with partial value $P_{i,n_0}=0$.

\paragraph{Ordinary sweep from stage $n$ to $n+1$ ($n<m$).} Tiles of side
$L_{\rm tile}=4^{6n}$ are processed in a fixed order, as in
[O, Section~5.3]. A trial exposes the sites of the tile in the order
$\pi_{n,T,a}$, one slot at a time. A terminal slot is skipped. At an active
slot the trial deletes the bit port of the site and applies
[O, Lemma~4.2] with the scalar $\xi_0$ chosen as follows.
\begin{itemize}
\item \emph{First trial, coupled site $i$:} query $X_{i,n}$ and compute
 $Z=X_{i,n}/\sqrt{s_n-s_{n+1}}$. If $|Z|>\Lambda(t_n)$, the trial stops with
 FAIL \emph{before} the update. Otherwise
 $\xi_0=X_{i,n}/\sqrt w=\sqrt t\,Z$.
\item \emph{First trial, pending site $i$:} $\xi_0=\sqrt t\,\varepsilon^{\rm aux}_{n,T,1,i}$.
\item \emph{Retry $a\ge2$:} $\xi_0=\sqrt t\,\varepsilon^{\rm aux}_{n,T,a,i}$ at every
 active site, with the new order $\pi_{n,T,a}$.
\end{itemize}
After each update the local budgets and validity conditions of [O,~(75)--(76)]
are tested exactly as in [O, Section~5.3]. The trial stops with FAIL at the
first violation, keeping the update that produced it. If all slots finish, the
trial is accepted. On FAIL (by a flag or by a test) the numerical state of the
tile is restored to its pre-tile value, every query and answer is retained, and
after a first-trial failure every active site of the tile is marked pending.
Previously terminal sites stay terminal. Retries are run until acceptance,
before the cutoff of Section~\ref{g5:sub-cutoff}. After the cutoff a first-trial
failure aborts the construction.

\paragraph{Final residual sweep ($n=m$).} It is entered only if no site is
pending. Here $t=t_m=2\eta$ and $w=\theta=1/2$. The single trial at each tile
queries, at each active slot $i$, the block $\mathcal B_{i,m}=\{(i,*)\}$,
computes $Z=X_{i,*}/\sqrt\eta$, aborts if $|Z|>\Lambda(t_m)$, and otherwise
updates with $\xi_0=\sqrt2\,X_{i,*}=\sqrt t\,Z$. Any failure aborts. There is
no retry.

\paragraph{Clearings at stage $j\le\lfloor m/2\rfloor$.} The schedule (snapshot
components of pending sites at range $R_j=4^{8j}$, components with
$|B|\le t_j^{-\nu}$ attempted once in anchor order), the predictable ridge and
pivot rules, and the heat limit $n_h=\lfloor t^{-1-e_h}\rfloor$ are those of
[O, Section~6, (79), and the opening of Section~7]. A heat at the selected exterior pivot $x$ queries the
block $\mathcal B_{x,j}$ and computes $Z=\xi_{x,j}/\sqrt{s_j}$. If
$|Z|>\Lambda(t_j)$ the preparation stops with FAIL before the update. Otherwise
the heat of [O,~(96)] is performed with $\xi=\xi_{x,j}$. On FAIL (by a flag or
by a test of [O, Section~6]) the pretrial matrix and partial values are
restored, all answers are retained, and the core and all inspected exterior
sites, the breaking pivot included, are marked pending. On DONE all not yet
queried coordinates of the core sites are queried without any test, the
core is completed deterministically (Section~\ref{g4:sub-core}), and core and
heat pivots are committed as terminals in one operation. The diagonal reset of
[O, Proposition~7.4] follows the clearing stage. It reads no randomness.

\begin{lemma}[Retained-history invariant]\label{g4:lem-invariant}
At the start of every reached stage $n$, every coupled active site $i$ has had
exactly the coordinates $(i,n_0),\dots,(i,n-1)$ queried, and its partial value
is $P_{i,n}$. Every terminal site carries its true value. At every true scalar
query of a first ordinary trial, a final-sweep trial or a heat, the queried
coordinate or block has not been queried before. Consequently,
Corollary~\ref{g3:cor-fresh} applies at each such query: its standardized value
is conditionally $N(0,1)$ given the retained history before the query (and the
newly exposed slot), and the next slot of a tile trial is conditionally uniform.
\end{lemma}

\begin{proof}
[Proved] Induction over operations. A first ordinary trial queries $(i,n)$ only
at coupled sites. If that trial is accepted, the coupled site has consumed
$X_{i,n}$ and its partial value becomes $P_{i,n+1}$ (the numerical update adds
$\sqrt w\,\xi_0=X_{i,n}$ to the partial potential, [O, Section~4.2]). If the trial
fails, for any reason, including a flag, every active site of the tile becomes
pending, so no coupled site keeps a queried future coordinate. Pending sites and
retries use auxiliary signs only, each used once. A heat pivot is coupled with
an untouched block $\mathcal B_{x,j}$. This is the geometric argument of
[O, Section~7.1, ``The true residual at a selected pivot''], which uses only the
schedule, the marking rules and the snapshot geometry, all unchanged here. A
failed clearing marks every inspected site pending. A successful one makes every
queried site terminal with its true value. The core completion queries the
remaining blocks of core sites, which are pending or coupled; for coupled core
sites these blocks are untouched, and for pending ones their unqueried part is
queried now, so no coordinate is queried twice. The final sweep queries
$(i,*)$ at coupled sites, which by the invariant have queried
$(i,n_0),\dots,(i,m-1)$ only. Decisions to schedule, skip or abort are
functions of the retained history. Hence every query index is predictable and
new, and Corollary~\ref{g3:cor-fresh} applies.
\end{proof}

\subsection{Increment estimates with a pathwise scalar bound}\label{g4:sub-increments}

The sweep estimates of [O, Section~4] are proved for a fixed prestate and a
family of hypothetical next deletions $x\in\mathcal B$. They use the fresh
scalar only through $\gamma_x$, $\rho_x=|\gamma_x|^2-p_x/(q_x-p_xF_{xx})$ and
$\gamma_x^2-a_x^{-1}$, in two ways. Conditional means use the moments
[O,~(35)]; pathwise stacks and jumps use $|\gamma_x|\le C$. Under the
$\Lambda$-interface the moments are unchanged
(Lemma~\ref{g3:lem-gamma}), and the pathwise bounds become
\begin{equation}\label{g4:eq-coeff}
 |\gamma_x|\le\Gamma,\qquad
 |\gamma_x^2-a_x^{-1}|\le\Gamma^2+2,\qquad
 |\rho_x|\le\Gamma^2+2,
\end{equation}
because $a_x=1-K_{xx}=1+O(t)$ and $p_x/(q_x-p_xF_{xx})=1+O(t^\beta)$ at a
valid prestate [O, Lemma~4.3].

\begin{proposition}[Sweep increments under the $\Lambda$-interface]\label{g4:prop-increments}
Assume the hypotheses of [O, Proposition~4.8], except that the fresh scalars
satisfy the $\Lambda$-interface \eqref{g3:eq-interface} in place of [O,~(33)].
Then for all sufficiently small $t$ the conclusions of [O, Lemmas~4.4--4.7]
and [O, Proposition~4.8] hold with the following bounds, up to constants
independent of $\Lambda$, $t$, the torus and the prestate:
\[
\begin{array}{c|c|c|c}
 \text{increment}&\text{summed mean}&\text{square stack}&\text{jump}\\ \hline
 J_x&t^\beta&\Gamma^2t^{\delta/2}&\Gamma t^{\delta/4}\\
 B^*L_xB&t^\beta&\Gamma^2t^{\delta/2}&\Gamma t^{\delta/4}\\
 \Delta\widetilde U_i^x&\ell(t^{2\beta}+\sqrt t)+\ell^2\Gamma^3t^{\delta/2}&
   \ell^2\Gamma^2t^\delta&\ell\Gamma t^{\delta/2}\\
 R_i^x/H_*&t^\kappa&\Gamma^2t^\kappa&\Gamma t^{\kappa/2}
\end{array}
\]
In addition, the $\ell^1$ stack of [O,~(49)] is at most $C\Gamma^2t^{-1}D(f)$,
and the dual stack [O,~(50)] is at most $C\Gamma^2t^{\delta/2}D(f)$.
\end{proposition}

\begin{proof}
[Proved] The algebraic identities [O,~(34), (36)--(39)] and the cumulative Schur
identities [O,~(40)] do not involve the law. We go through the four lemmas of
[O, Section~4] and change only the lines where the size of the scalar
enters.

\emph{$J$ [O, Lemma~4.4].} The mean bound [O,~(46)] uses only
$\|\mu\|_\infty\le C\sqrt t\,t^\beta$ for $\mu_x=\E\gamma_x$ and
$|\E\gamma_x^2-a_x^{-1}|\le C\sqrt t$. Both hold by Lemma~\ref{g3:lem-gamma}
and the prestate bound $|g_{xx}-r_x|\le Ct^\beta$, so it is unchanged. In the
proof of the stack [O,~(47)], the deterministic arrays
$A_x=\diag(l)h_{RR}\diag(l)$ and $B_x=l^2(l^2)^\top$ satisfy
$\sum_x\|A_xu\|^2\le C(T_*^2+tH_*)\|u\|^2$ and
$\sum_x\|B_xu\|^2\le CH_*\|u\|^2$, where $T_*\le Ct^{\delta/4}$ is the quantity of
[O,~(56)]; the scalar was then bounded by a constant. With
\eqref{g4:eq-coeff},
\[
 \sum_x\|J_xu\|^2\le8\Gamma^2C(T_*^2+tH_*)\|u\|^2+2(\Gamma^2+2)^2CH_*\|u\|^2
 \le C\Gamma^2t^{\delta/2}\|u\|^2,
\]
since $\Gamma^2H_*\le t^{\delta/2}$ for small $t$. The adjoint stack is the same
by complex symmetry, and $\|J_x\|\le C\Gamma t^{\delta/4}$.

\emph{$L$ [O, Lemma~4.5].} The mean [O,~(48)] uses $\mu_x$ and $|\E\rho_x|\le
Ct^\beta$, which follows from $\E|\gamma_x|^2=1+O(\sqrt t)$; it is unchanged. In
the stacks, the linear output satisfies $|(L^{(1)}_xf)_i|\le2|\gamma_x||h_{ix}|
|\sum_{j\ne x}h_{xj}u^i_j|$, and [O] bounds the deterministic factor's
$\ell^2$ and $\ell^1$ stacks by $Ct^{\delta/2}D(f)$ and $Ct^{-1}D(f)$. The
quadratic output is at most $|\rho_x|Q_{xi}$ with $\sum_{x,i}Q_{xi}^2\le
C\sqrt{H_*}\mathcal E(f)$ and $\sum_x(\sum_iQ_{xi})^2\le C\mathcal E(f)$. Hence
\[
 \sum_x\|L_xf\|_2^2\le C\Gamma^2t^{\delta/2}D(f)+C\Gamma^4t^{1/2+\delta/2}D(f),
 \qquad
 \sum_x\|L_xf\|_1^2\le C\Gamma^2t^{-1}D(f)+C\Gamma^4D(f),
\]
and both second terms are absorbed because $\Gamma^2t^{1/2}\le1$. The dual
stack follows from the charge estimate of [O, Lemma~3.2] exactly as in [O]. By
H\"older with exponents $3/2$ and $3$,
\[
 \sum_xW^*(L_xf)\le C\Gamma^2t^{\delta/2}D(f)
 +Cb\,(C\Gamma^2t^{-1})^{2/3}(C\Gamma^2t^{\delta/2})^{1/3}D(f)
 \le C\Gamma^2t^{\delta/2}D(f),
\]
using $b\le t$ and $1/3+\delta/6>\delta/2$.

\emph{Lag [O, Lemma~4.6].} The forcing means [O,~(60)] use only conditional
moments, which are unchanged. In [O,~(59)] the direct forcing has coefficient
$|\gamma_x+z_x/a_x|\le2\Gamma$. The linear part of $J_xu$ has coefficient $2\Gamma$
and the quadratic part has coefficient $\Gamma^2+2$, so
\[
 A_2(Y)\le C\Gamma t^{\delta/2}+C\Gamma T_*t^\beta+C\Gamma^2t^\beta\sqrt{H_*}
 \le C\Gamma t^{\delta/2}.
\]
In [O,~(63)]--(64) the linear and quadratic outputs carry the same
coefficients:
\[
 A_2(JW)\le C\Gamma^2(H_*^{1/4}+H_*^{1/2})A_2(W),\qquad
 A_1(JW)\le C\Gamma^2A_2(W).
\]
Thus $q_*=CL_P\Gamma^2(H_*^{1/4}+H_*^{1/2})\le C\ell t^{1/4+\delta/4-2\varsigma}<1/2$
for small $t$. The series solution of [O,~(57)] converges, and no power of
$\Gamma$ accumulates along it:
$A_2(\Delta u)\le2L_PA_2(Y)\le CL_P\Gamma t^{\delta/2}$. The remainder
$\Delta u-QY=\mathcal C\Delta u$ satisfies
$A_1(\mathcal C\Delta u)\le L_PA_1(J\Delta u)\le CL_P^2\Gamma^3t^{\delta/2}$. The
mask term of [O,~(62)] is at most $CL_P\Gamma t^{\delta/2}$. Collecting terms,
\[
 \max_i\Bigl|\sum_x\E\Delta u_i^x\Bigr|
 \le C\bigl[L_P(t^{2\beta}+\sqrt t)+L_P^2\Gamma^3t^{\delta/2}\bigr],
 \qquad A_2(\Delta u)^2\le CL_P^2\Gamma^2t^\delta .
\]
With $L_P\le C\ell$ this is the third row of the table.

\emph{Fourth powers [O, Lemma~4.7].} The linear part of $R^x_i$ is
$-4\Re(\gamma_xA_{ix})$ with $\sum_x|A_{ix}|^2\le Ct^\kappa H_*^2$. Its stack is
at most $C\Gamma^2t^\kappa H_*^2$. Its summed mean uses $\mu_x$ only, as in [O].
The nonlinear error is at most
$C(|a|^2|b|^2+|b|^4)$ with $a=h_{ij}$, $b=\gamma_xh_{ix}h_{xj}$. Its conditional
mean uses $\E|\gamma_x|^2,\E|\gamma_x|^4\le C$, so the bias bound of [O] is
unchanged. Its pathwise absolute sum is at most
$C\Gamma^4((F^3)_{ii}+H_*^2)\le C\Gamma^4t^\kappa H_*$, whose square is at most
$C\Gamma^8t^{2\kappa}H_*^2\le C\Gamma^2t^\kappa H_*^2$, since
$\Gamma^6t^\kappa\le1$ for small $t$. Hence the stack is
$C\Gamma^2t^\kappa H_*^2$ and the jump is $C\Gamma t^{\kappa/2}H_*$.

\emph{Pullback [O, Proposition~4.8].} The pullback by the fixed map $B$ and the
centering are linear operations applied to the bounds above, and they change no
power of $\Gamma$.
\end{proof}

\begin{lemma}[Prospective update]\label{g4:lem-prospective}
Under the hypotheses of [O, Lemma~5.3], with the fresh scalar satisfying the
$\Lambda$-interface, the poststate exists and satisfies, for small $t$,
\[
 |g'_{ii}-g_{ii}|\le C\Gamma t^{\delta/2}=o(t^\beta),\qquad
 \sup_i\sum_j|h'_{ij}|^2\le C,\qquad
 \|J_x\|\le C\Gamma t^{\delta/4}=o(1).
\]
The tail bounds [O,~(71)--(72)] hold with a larger constant $C$ in the
prefactor $t^{-C}$.
\end{lemma}

\begin{proof}
[Proved] In the proof of [O, Lemma~5.3], the scalar enters through
$|g'_{ii}-g_{ii}|=|\gamma||h_{ix}|^2/\sqrt t$, through
$\sum_j|h'_{ij}|^2\le2\sum_j|h_{ij}|^2+2|\gamma|^2|h_{ix}|^2\sum_j|h_{xj}|^2$,
and through $\|J_x\|$. With $|\gamma|\le\Gamma$, $|h_{ix}|^2\le\sqrt{H_*}$ and
Proposition~\ref{g4:prop-increments}, these are the displayed bounds, because
$\Gamma^2\sqrt{H_*}\le1$. The cap $\|K'\|<1$, or its shifted form in
Section~\ref{s7:sec:shifted}, then follows as in [O] from $\|J_x\|=o(1)$. In
[O,~(71)--(72)] the scalar enters as a factor at most $\Gamma^4\le t^{-4\varsigma}$,
which the prefactor $t^{-C}$ absorbs.
\end{proof}

\subsection{One trial}\label{g4:sub-trial}

\begin{proposition}[One Gaussian tile trial]\label{g4:prop-trial}
Under the hypotheses of [O, Lemma~5.7], with the trial rule of
Section~\ref{g4:sub-rules}, there are $c>0$ and $t_0>0$ such that for $t\le t_0$
the conditional probability, given the full retained history at the start of a
first trial, that the trial fails is at most $\exp(-t^{-c})$. The same bound
holds for each retry. Moreover, an actual retry fails with conditional
probability at most $\exp(-t^{-c})$ given its start.
\end{proposition}

\begin{proof}
[Proved] \emph{Step 1: the shadow trial.} Apply Lemma~\ref{g3:lem-comparison} to
the first trial. The rule is the trial rule of [O, Section~5.3]; the true scalar
queries are the coupled slots, at most $M=L_{\rm tile}^3\le Ct^{-18}$ of them.
Then
\[
 \Prob(\text{FAIL}\mid\mathcal F_0)\le
 \Prob(\text{shadow FAIL}\mid\mathcal F_0)+Ct^{-18}e^{-t^{-2\varsigma}/2}.
\]
In the shadow trial, by Lemma~\ref{g3:lem-comparison} and Lemma~\ref{g4:lem-invariant},
the next slot is conditionally uniform among unexposed sites. The scalar at a
coupled slot is $\sqrt t\,\Psi_\Lambda(Z,U)$, and at a pending slot it is
$\sqrt t\,\varepsilon^{\rm aux}$. Both satisfy the $\Lambda$-interface
conditionally on the shadow history and the slot.

\emph{Step 2: concentration for the shadow trial.} We repeat the proof of
[O, Lemma~5.7] for the shadow trial, with Proposition~\ref{g4:prop-increments}
and Lemma~\ref{g4:lem-prospective} in place of [O, Proposition~4.8 and
Lemma~5.3]. The deterministic parts are unchanged: the local pullback
[O, Lemma~5.4], the transfer [O, Lemma~5.5], and the contradiction showing that
every failure includes a local budget crossing. The averaging over the uniform
next slot and the harmonic sum $\sum_kr_k^{-1}\le C\ell$ give the variance
envelopes, centered jumps, budgets and summed means
\[
\begin{array}{c|cccc}
 \text{quantity}&V&\text{jump}&\text{budget }a&\text{summed mean}\\\hline
 \widetilde U_i&\ell^3\Gamma^2t^\delta&\ell\Gamma t^{\delta/2}&t^{.44\delta}
   &\ell^2(t^{2\beta}+\sqrt t)+\ell^3\Gamma^3t^{\delta/2}\\
 J,\ B_T^*LB_T&\ell\Gamma^2t^{\delta/2}&\Gamma t^{\delta/4}&t^{.125\delta}&\ell t^\beta\\
 \text{row proxy}&\ell\Gamma^2t^\kappa&\Gamma t^{\kappa/2}&t^{.0005\delta}&\ell t^\kappa
\end{array}
\]
up to constants. Each summed mean is less than half its budget for small $t$.
For the lag, $\delta/2-3\varsigma>.44\delta$; for $J,L$, $\beta>.125\delta$; and
for the row proxy, $\kappa>.0005\delta$. The Freedman ratios satisfy
\[
\begin{aligned}
 \widetilde U:&\quad a^2/V\ge c\ell^{-3}t^{-.12\delta+2\varsigma},
   && a/J\ge c\ell^{-1}t^{-.06\delta+\varsigma},\\
 J,L:&\quad a^2/V\ge c\ell^{-1}t^{-.25\delta+2\varsigma},
   && a/J\ge ct^{-.125\delta+\varsigma},\\
 \text{row}:&\quad a^2/V\ge c\ell^{-1}t^{-.004\delta+2\varsigma},
   && a/J\ge ct^{-.002\delta+\varsigma}.
\end{aligned}
\]
By \eqref{g3:eq-varsigma}, every exponent is at least $.0019\delta$. The
matrix concentration inequality [O, Lemma~5.6] (Appendix~\ref{gA:sec}, item~A9)
needs only the martingale structure, the predictable variance envelope and the
jump bound, all verified above under the shadow filtration. Its dimension
prefactors sum to at most $Ct^{-18}$. Therefore
$\Prob(\text{shadow FAIL}\mid\mathcal F_0)\le Ct^{-18}\exp(-ct^{-.0019\delta}/\ell^3)$.

\emph{Step 3.} Combining the two steps, for small $t$,
$\Prob(\text{FAIL}\mid\mathcal F_0)\le Ct^{-18}\bigl(e^{-ct^{-.0019\delta}/\ell^3}
+e^{-t^{-2\varsigma}/2}\bigr)\le\exp(-t^{-c})$ with $c=\varsigma$, because
$\varsigma<.0019\delta$. A retry
has no true scalar query: all its active sites are pending. Its inputs are
auxiliary signs, which satisfy the interface of [O,~(33)]. Step~2 with
$\Gamma$ replaced by a constant, that is, [O, Lemma~5.7] itself, gives the
same bound.
\end{proof}

\begin{proposition}[Ordinary Gaussian sweep]\label{g4:prop-ordinary}
Under the hypotheses of [O, Proposition~5.8], except that the slot and scalar
interface is that of the trial rule of Section~\ref{g4:sub-rules}, the
following hold. The retry process terminates almost surely. Every completed
sweep leaves the terminal set unchanged and has the endpoint bounds of
[O, Proposition~5.8]. A first trial at any tile fails with conditional
probability at most $\exp(-t^{-c})$.
\end{proposition}

\begin{proof}
[Proved] Termination: for each attempt number $a$, the stopped successive
conditioning of [O, Section~5.5, after Lemma~5.7] applies verbatim with
Proposition~\ref{g4:prop-trial}. It gives
$\Prob(\text{the next }k\text{ trials fail}\mid\mathcal F_T)\le e^{-kt^{-c}}$.
Endpoint bounds: they are deduced in [O] from the accepted budgets through
[O, Lemmas~5.5 and~5.3] and the exact padded Schur identities. They involve no
fresh scalar beyond the prospective bound, supplied by
Lemma~\ref{g4:lem-prospective}. The cap statement $\|K_{\rm new}\|\le\|K_{\rm
old}\|+t^{.10\delta}$ is replaced by its shifted form in Section~\ref{s7:sec:shifted}. The
last assertion is Proposition~\ref{g4:prop-trial}.
\end{proof}

\paragraph{The final residual sweep.} [O, end of Section~5] uses the interface
for the whole residual $\xi_i$ with $|\xi_i|\le\sqrt{3\eta}$. In the Gaussian
construction the final sweep is a first trial with true scalar queries
$Z=X_{i,*}/\sqrt\eta$. By Lemma~\ref{g4:lem-invariant} these are conditionally
$N(0,1)$ given the retained history before the query, which includes the event
that the final sweep has been reached. Proposition~\ref{g4:prop-trial} at
$t=t_m=2\eta$ bounds the conditional probability of an abort at each tile by
$\exp(-t_m^{-c})$. On a history that completes the final sweep without abort,
each accepted update inserts $\sqrt w\,\xi_0=X_{i,*}$, so every active site
carries $P_{i,m}+X_{i,*}=\sigma Z_i$. The artificial term changes from
$-2\eta r_i$ to $-\eta r_i$, as in [O]. Terminal sites already carry true values.
Thus the final active inverse is the Schur inverse of $H_m-E-\eta\diag_Ar$ over
the true terminal block [Proved].

\subsection{Clearings: the heat residual and the leverage drift}\label{g4:sub-clearing}

\paragraph{The residual at a pivot.} By Lemma~\ref{g4:lem-invariant}, the residual
$\xi=\xi_{x,j}$ queried at a heat pivot is conditionally $N(0,s_j)=N(0,t-\eta)$
given the retained history before the query, with $\eta/t\le Ct$ for
$j\le m/2$. This replaces [O,~(89)] and the paragraph ``The true residual at a
selected pivot'' of [O, Section~7.1]. In the shadow preparation the residual is
$\sqrt{t-\eta}\,Y$ with $Y=\Psi_\Lambda(Z,U)$, so that
\begin{equation}\label{g4:eq-heat-input}
 \E(\xi\mid\mathcal F)=0,\qquad\E(\xi^2\mid\mathcal F)=t-\eta,\qquad
 |\xi|\le2\Lambda\sqrt t,\qquad\E(|\xi|^p\mid\mathcal F)\le C_pt^{p/2}.
\end{equation}

\begin{lemma}[Gaussian leverage drift]\label{g4:lem-drift}
The conclusions of [O, Lemma~6.4],
\[
 |\E(\mathcal A'-\mathcal A)|=o(m_*),\qquad
 \E(\mathcal P'-\mathcal P)\le-(1-o(1))m_*^2,
\]
hold uniformly over prestates satisfying its hypotheses, with the residual
hypothesis [O,~(94)] replaced by \eqref{g4:eq-heat-input} and with
$\Lambda=t^{-\varsigma}$. The update at which a poststate cap first fails is
included.
\end{lemma}

\begin{proof}
[Proved] We follow the proof of [O, Lemma~6.4] and mark each use of the scalar.
The update [O,~(96)] and the identities [O,~(99), (101), (103)--(106)] are
algebraic. The bounds [O,~(98), (100)] on $v$ and $b_x$ concern the prestate.
The moments [O,~(97)] are replaced by Lemma~\ref{g3:lem-heat}: the same means and
second moments, $|c_x|\le\Gamma$ and $\E|c_x|^p\le C_p$. Write $m=m_*\le4l_*$.

\emph{Pathwise uses.} [O] uses $|c_x|\le C$ pathwise only to invert $\Id+D_*$
and to bound $\|W\|$. From [O,~(101)],
\[
 \|D_*\|_1\le(|c_x|^2\|v\|^2+1)m+2|c_x|\,\|b_x\|\sqrt m
 \le C(1+|c_x|^2)m+C|c_x|\frac m{\sqrt t},
\]
so pathwise $\|D_*\|\le\|D_*\|_1\le C\Gamma t^{1/2+e_0}=o(1)$, and
$\|(\Id+D_*)^{-1}\|\le2$. Also $\|W\|\le1+|c_x|\|v\|\sqrt m\le
1+C\Gamma t^{(1+e_0)/2}\le2$.

\emph{Uses inside conditional expectations.} Every other bound of the proof has
the form $|X|\le\mathsf p(|c_x|)\,B$, where $B$ is a prestate quantity and
$\mathsf p$ is a polynomial of degree at most $8$ with fixed coefficients. [O]
then bounds $\E|X|$ by $\sup\mathsf p\cdot B$; we bound it by
$\E\mathsf p(|c_x|)\,B\le CB$, using $\E|c_x|^p\le C_p$. This covers
[O,~(102)]: $\E\|D_*\|_1\le Cm/\sqrt t$ and
$\E\tr D_*^2\le\E\|D_*\|_1^2\le Cm^2/t$. The mean $\|\E D_*\|_1\le Cm\varepsilon_t$
uses only $\E c_x$ and $\E|c_x|^2$. It also covers the row replacement
[O,~(108)]: the trace-norm factor has $\mathsf p(s)=C(s+s^2)$, so the
conditional mean is at most $Cm\sqrt m\,\E[(|c_x|+|c_x|^2)\|D_*\|_1]\le
Cm\sqrt m\cdot m/\sqrt t$. The second-order normalization term satisfies
$|\tr(D_*^2(\Id+D_*)^{-1}W^*M_RW)|\le2\|W\|^2\|M_R\|\tr D_*^2\le8m\tr D_*^2$,
with conditional mean at most $Cm^3/t$. The square terms [O,~(109)--(110)] have
$\mathsf p$ of degree at most $8$. Each resulting mean bound coincides with the
bound of [O], so the comparison with $-m^2$, through the exponents
[O,~(95)] and the factors listed there, is unchanged.
\end{proof}

\begin{lemma}[Heat count]\label{g4:lem-count}
[O, Lemma~6.5] holds for the shadow preparation. In particular, with the
Gaussian drift of Lemma~\ref{g4:lem-drift}, the number $H$ of heats satisfies
[O,~(113)].
\end{lemma}

\begin{proof}
[Proved] The proof of [O, Lemma~6.5] uses the drift [O,~(112)], which follows
from Lemma~\ref{g4:lem-drift} exactly as in [O, Section~6.4]. It also uses the
monotonicity [O,~(111)] under ridge decreases, the bound
$\Phi\ge-10l_*\mathcal A\ge-10l_*r_*$, and the predictability of ridge and
pivot. None of these involves the size of the residual.
\end{proof}

\subsection{Distortion budgets and the clearing trial}\label{g4:sub-budgets}

The budgets [O,~(116)] are monitored by the matrix concentration lemma. The
conditional variances are conditional second moments, so they use
$\E|c_x|^2,\E|c_x|^4\le C$ and are unchanged. Only the jumps change. From
[O,~(122)--(124)] and $|c_x|\le\Gamma$, $\|D_*\|_1\le C\Gamma m/\sqrt t$:
\[
\begin{array}{c|c|c|c}
 \text{monitored quantity}&\text{jump in [O]}&\text{jump here}&\text{ratio }a/J\\\hline
 \text{entry }\hat h_{ik}&Ct^{\delta/2}&C\Gamma t^{\delta/2}&\ge ct^{-.08\delta+\varsigma}\\
 \text{row of }\hat h&CH_*^{1/4}&C\Gamma H_*^{1/4}&\ge ct^{-1/4-.125\delta+\varsigma}\\
 \text{Frobenius}&C&C\Gamma&\ge c\sqrt{n_h}\,t^{-.005\delta+\varsigma}\\
 \text{leverage }d_i/l_*&C(H_*^{1/4}+l_*/\sqrt t)&C\Gamma^2(H_*^{1/4}+l_*/\sqrt t)&
   \ge ct^{-1/4-\delta/4+2\varsigma}
\end{array}
\]
For the leverage change, $|d_i^0|\le2|c_x||v_i|\sqrt{mm_i}+|c_x|^2|v_i|^2m\le
C\Gamma^2l_*|v_i|$. The normalization part is at most $Cl_*\|D_*\|\le
C\Gamma l_*^2/\sqrt t$. The leverage budget is a fixed multiple of $l_*$
[O,~(127)]; the jump divided by $l_*$ is at most
$C\Gamma^2(t^{1/4+\delta/4}+t^{1/2+e_0})\le C\Gamma^2t^{1/4+\delta/4}$. Its conditional variance
[O,~(126)] uses second moments only, and is unchanged. The biases
[O,~(123), (125)] use $\E c_x$, $\E|c_x|^2$, $\E\|D_*\|$ and $\E\tr D_*^2$, and are
unchanged by Lemma~\ref{g3:lem-heat}. The variance margins $a^2/V$ of [O] are
unchanged: $t^{-.16\delta}$, $t^{-.02\delta}$, $t^{-.01\delta}$ for entries,
rows and Frobenius norm, and $t^{-.27\delta}$ for leverage by [O,~(126)]. Every
ratio still tends to infinity as a positive power of $t^{-1}$.

\begin{proposition}[Gaussian preparation of a small component]\label{g4:prop-clearing}
Under the hypotheses of [O, Proposition~6.6], with the residual law of
Lemma~\ref{g4:lem-invariant} and the flag of Section~\ref{g4:sub-rules} in
place of [O,~(89)], and with the invertibility of true terminal principal
matrices from Lemma~\ref{g3:lem-minors}, there are $c_2>0$ and $t_0>0$ such
that for $t\le t_0$
\[
 \Prob(\mathrm{FAIL}\mid\mathcal F_0)\le\exp(-t^{-c_2}),
\]
uniformly in the component and the retained history. On DONE, the conclusions
of [O, Proposition~6.6] hold. Moreover every heat performed satisfies
$|c_x|\le\Gamma$.
\end{proposition}

\begin{proof}
[Proved] Apply Lemma~\ref{g3:lem-comparison}. The true scalar queries are the
heats, at most $n_h\le t^{-1-e_h}$ of them. Hence
\[
 \Prob(\mathrm{FAIL}\mid\mathcal F_0)\le\Prob(\text{shadow FAIL}\mid\mathcal F_0)
 +t^{-1-e_h}e^{-t^{-2\varsigma}/2}.
\]
The shadow preparation satisfies every hypothesis of [O, Proposition~6.6]. The
residual inputs satisfy \eqref{g4:eq-heat-input}. The terminal principal
matrices met are invertible almost surely (Section~\ref{g3:sub-comparison},
``Shadow terminal matrices''). The location, range localization and finite
monitoring arguments of [O, Section~6] are deterministic. In the proof
of [O, Proposition~6.6], replace [O, Lemma~6.4] by Lemma~\ref{g4:lem-drift},
[O, Lemma~6.5] by Lemma~\ref{g4:lem-count}, and the jump bounds by the table
above. With these replacements every stopping probability is still at most
$\exp(-ct^{-c'})$ after restriction to a polynomial number of monitored
coordinates. Hence $\Prob(\text{shadow FAIL}\mid\mathcal F_0)\le
\exp(-t^{-c_2'})$ for some $c_2'>0$. Take $c_2=\min(c_2',\varsigma)/2$. On DONE
the actual and shadow preparations coincide, because no flag occurred.
The last assertion is Lemma~\ref{g3:lem-heat}.
\end{proof}

\subsection{Core completion and committed assembly}\label{g4:sub-core}

On DONE the remaining true values of the core are revealed and the core is
completed. [O, Lemma~6.1] and [O, Corollary~6.3] are deterministic statements
valid for arbitrary real true values on $B$, under the invertibility of the
relevant true terminal principal matrices. Lemma~\ref{g3:lem-minors} supplies
that invertibility almost surely for Gaussian values. No tail test is applied
to core values, and none is needed: the bounds of [O, Lemma~6.1] do not depend
on the size of the values inserted, since they come from the unitarity of the
scattering matrix and the projection bound [O,~(118)].

\begin{lemma}[Committed assembly]\label{g4:lem-assembly}
[O, Propositions~7.3--7.5] hold for the Gaussian construction, with
Section~\ref{s7:sec:shifted} supplying the shifted contraction.
\end{lemma}

\begin{proof}
[Proved] In [O, Section~7] the fresh variable enters only through the heat
increments of committed clearings, $\Delta\hat h_{ij}=c_xh_{ix}h_{xj}$ with
$|c_x|\le C$ [O, proof of Proposition~7.3]. A committed clearing had no flag, so
$|c_x|\le\Gamma$ by Proposition~\ref{g4:prop-clearing}. In the decay estimate
[O,~(131)] this changes the factor $Ct^{-1}$ to $C\Gamma t^{-1}\le Ct^{-1-\varsigma}$,
which the polynomial prefactor of [O,~(131)] absorbs. The entry, row and
Frobenius bounds [O,~(130)] come from the accepted budgets and are unchanged.
The reset [O, Proposition~7.4] reads no randomness. The induction
[O, Proposition~7.5] combines these deterministic estimates.
\end{proof}

\section{Failure histories and the Gaussian certificate}\label{g5:sec}

One failed tile can leave many sites pending. Counting sites as independent failures would give the wrong probability. We assign a label to the trial that first creates a pending set, order the labels by the time at which a decision can be made, and bound their joint probability by successive conditioning. The geometric count of [O, Section~8] can then be applied without an independence assumption between trials.

Fix the disorder strength and an energy $E$ in the enlarged compact interval $J_1$ of Section~\ref{s6:sec:init}. All probabilities in this section refer to the Gaussian increments and the auxiliary trial randomness of Section~\ref{g3:sub-array}. We take their marginal on the true potential only at the end.

\subsection{Birth labels and the conditional birth bound}\label{g5:sub-births}

Births, birth labels, their deterministic order, skipped slots, and the
relabelling of marked sites are defined exactly as in [O, Section~8.1]. A birth
is a first tile-trial failure in a one-digit sweep, indexed by the post-sweep
index $j$, or a failed clearing preparation at stage $j$. A failure caused by
a flag is a failure, and it is labelled and marks sites in the same way. The
final residual sweep is treated separately in Section~\ref{g5:sub-cutoff}. For
a potential label $a$ let $B_a$ be its birth indicator (zero at a skipped slot),
and let $\mathcal F_a^-$ be the retained history when the slot is reached.

\begin{lemma}[Gaussian birth bound]\label{g5:lem-birth}
There are $c_b>0$ and $n_*$ such that for $n_0\ge n_*$, every $m\ge4n_0$, every
$u\in(1/4,1]$, $E\in J_1$ and every potential label $a$ of index
$j=j(a)\le\lfloor m/2\rfloor$,
\begin{equation}\label{g5:eq-birth}
 \E(B_a\mid\mathcal F_a^-)\le p_j:=\exp(-4^{c_bj})\qquad\text{a.s.}
\end{equation}
\end{lemma}

\begin{proof}
[Proved] The time at which slot $a$ is reached is a stopping time of the
retained filtration. Every decision to schedule or skip is recorded, and the
time is almost surely finite because retries terminate almost surely
(Proposition~\ref{g4:prop-ordinary}). Whether the slot is scheduled is
$\mathcal F_a^-$-measurable, and on a skipped slot $B_a=0$. On a scheduled tile
slot of the sweep from $j-1$ to $j$, $B_a$ is the indicator of failure of the
first trial. Proposition~\ref{g4:prop-trial} at $t=t_{j-1}$ gives
$\E(B_a\mid\mathcal F_a^-)\le\exp(-t_{j-1}^{-c})$. Its hypotheses at the stopped
history come from Lemma~\ref{g4:lem-invariant} and the stopped form of
Lemma~\ref{g3:lem-sampling}. On a scheduled clearing slot,
Proposition~\ref{g4:prop-clearing} at $t=t_j$ gives
$\E(B_a\mid\mathcal F_a^-)\le\exp(-t_j^{-c_2})$. By the scale comparison
[O,~(156)], $\frac144^{-j}<t_j\le2\cdot4^{-j}$, so $t_{j-1}\le8\cdot4^{-j}$ and
$t_{j-1}^{-c}\ge8^{-c}4^{cj}$. With $c_b<\min(c,c_2)$ and $n_0$ large (so that
$j\ge n_0$ is large), both bounds are at most $\exp(-4^{c_bj})$. The bounds are
uniform in the retained history, $u$, $E$ and $m$, because those of
Propositions~\ref{g4:prop-trial} and~\ref{g4:prop-clearing} are.
\end{proof}

\begin{lemma}[Chronological joint bound]\label{g5:lem-joint}
For distinct deterministic labels $a_1<\dots<a_s$ with indices at most
$\lfloor m/2\rfloor$,
$\Prob(B_{a_1}=\dots=B_{a_s}=1)\le\prod_{b=1}^sp_{j(a_b)}$.
\end{lemma}

\begin{proof}
[Proved] Write $P_{s-1}=\prod_{j<s} B_{a_j}$. When the decision at $a_s$ is made, $P_{s-1}$ is already known. Thus
\[
 \E[P_{s-1} B_{a_s}]
 =\E[P_{s-1}\E(B_{a_s}\mid\mathcal F^-_{a_s})]
 \le p_{j(a_s)}\,\E[P_{s-1}].
\]
Iteration in reverse chronological order gives the product bound, including a skipped slot, whose indicator is zero. This is the conditioning argument in [O,~(157)].

\end{proof}

\subsection{The pending-site bound}\label{g5:sub-pending}

\begin{proposition}[Pending-site bound]\label{g5:prop-pending}
There are $c_{\rm h}>0$ and $n_*$ such that for $n_0\ge n_*$, every
$n_0\le j\le\lfloor m/2\rfloor$ and every site $x$,
\[
 \Prob(x\text{ is pending at the end of stage }j)\le\exp(-4^{c_{\rm h}j}),
\]
uniformly in $m\ge4n_0$, $u\in(1/4,1]$ and $E\in J_1$.
\end{proposition}

\begin{proof}
[Proved] This is [O, Proposition~8.1] with $c$ replaced by $c_b$. Its proof uses
four inputs: the joint bound [O,~(157)], here Lemma~\ref{g5:lem-joint}; the mark
radius [O,~(158)]; the persistence of pending sites; and the snapshot geometry
of the clearing schedule. The last three are deterministic consequences of the
schedule and the marking rules. These are identical in the Gaussian
construction: a flagged failure marks exactly the sites a failure marks, namely
the active sites of the tile, or the core and the inspected exteriors. The
witness construction, the recursion [O,~(159)] with exponent
$c_{\rm h}=\min\{c_b\alpha_{\rm h}/4,\nu/20\}$ [O,~(160)] for $d=3$, and the
initial entropy bound [O,~(161)] then apply verbatim. The law-independent part
is formalized by Xu as \texttt{AndersonAC.SolS78.pending\_site\_bound\_proof}
and \texttt{AndersonAC.SolS78.close\_history\_recursion\_proof}
(Appendix~\ref{gA:sec}, items A15--A16).
\end{proof}

\subsection{The cutoff, late failures, and the final Gaussian sweep}\label{g5:sub-cutoff}

Let $J_c=\lfloor m/2\rfloor$. At the end of stage $J_c$ the construction aborts
if some site is pending. Otherwise it runs the remaining ordinary sweeps without
clearings, aborting at any first-trial failure (flag or test), and then the
final residual sweep of Section~\ref{g4:sub-rules}, aborting at any flag or
failure.

\begin{lemma}[Abort probability]\label{g5:lem-abort}
There are $q>0$, $C$ and $M_0$ such that for $n_0\ge n_*$ and every $m\ge4n_0$,
\[
 \Prob(\text{abort})\le[1+C(m+1)]\exp\{60m\log4-4^{q(m/2-1)}\},
\]
which is at most $e^{-m}$ when $m\ge M_0$. The bound is uniform in $u\in(1/4,1]$
and $E\in J_1$.
\end{lemma}

\begin{proof}
[Proved] By Proposition~\ref{g5:prop-pending} and a union over the $N=4^{60m}$
sites,
\[
 \Prob(\text{some site pending at the end of }J_c)\le\exp\{60m\log4-4^{c_{\rm h}J_c}\};
\]
this is [O,~(162)] with $d=3$. After the cutoff there are at most $(m+1)N$ tile
trials, including those of the final sweep. Give a trial after an earlier
abort the failure indicator zero. Each scheduled first trial at a stage $n\ge
J_c$ fails with conditional probability at most
$\exp(-t_n^{-c})\le\exp(-4^{c'J_c})$, by Proposition~\ref{g4:prop-trial}
(including $t=t_m=2\eta$ for the final sweep) and [O,~(156)]. This bound
includes the flag. Successive conditioning on the stopped histories at the
trial starts, which uses no independence between trials, gives
$\Prob(\text{late failure})\le C(m+1)N\exp(-4^{c'J_c})$, which is [O,~(163)]. With
$q=\min(c',c_{\rm h})$ the sum of the two bounds is at most the displayed
quantity, which is [O,~(164)]. Choose $M_0$ with $4^{q(m/2-1)}\ge(60\log4+2)m$
and $1+C(m+1)\le e^m$ for $m\ge M_0$.
\end{proof}

\paragraph{The endpoint.} On the event of no abort, every active site is coupled
at the cutoff, and by Lemma~\ref{g4:lem-invariant} its block $\{(i,*)\}$ is
unqueried when the final sweep reaches it. Each accepted final update inserts
$X_{i,*}$, so every active site carries $\sigma Z_i$. Every terminal site
already carries its true value. No auxiliary retry contributes to this endpoint,
because after the cutoff there are no retries. The flag at the final sweep is
part of the abort event of Lemma~\ref{g5:lem-abort}. The final sweep conditions
on nothing beyond the retained history at each query, in particular not on its
own success.

\subsection{The Gaussian finite-volume certificate}\label{g5:sub-certificate}

Section~\ref{s7:sec:cert} assembles Proposition~\ref{s2:prop:certificate} from
the deterministic side, citing the present section for the probabilistic
inputs. The next proposition gives the same assembly from the probabilistic
side. It adds the quantitative bound $1-e^{-m}$, the explicit threshold
$m_0=4n_0$, and constants that do not depend on $\sigma$.

\begin{proposition}[Gaussian finite-volume certificate]\label{g5:prop-certificate}
There are $n_*=n_*(J)$ and constants $\Theta_J=(C_*,c_*,C_*,c_*)$ with
$0<c_*\le C_*$, depending only on $J$, with the following property. Let
$0<\sigma\le1/2$ with $n_0=\lfloor\log_4\sigma^{-2}\rfloor\ge n_*$, let
$m\ge4n_0$ and $E\in J_1$. Then, in the notation of
Definition~\ref{s2:def:cert},
\[
 \Prob\bigl(\sigma Z\in\mathcal S_{m,E}(\Theta_J)\bigr)\ge1-e^{-m}\ge\tfrac12 ,
\]
uniformly in $E\in J_1$ and $u\in(1/4,1]$. In particular
Proposition~\ref{s2:prop:certificate} holds with $\sigma_0(J)=2^{-n_*}$,
$\Theta=\Theta_J$ independent of $\sigma$, and $m_0(\sigma,E)=4n_0$.
\end{proposition}

\begin{proof}
[Proved mod Sections~\ref{s6:sec:init}--\ref{s7:sec:shifted}] \emph{The construction.} Start at
stage $n_0$ from the initial state of Section~\ref{s6:sec:init}: all sites active and
coupled with partial value $0$, damping $t_{n_0}$, and the stage-boundary
bounds there. For $n=n_0,\dots,m-1$ run the ordinary sweep of
Section~\ref{g4:sub-rules}, then, if $n+1\le J_c$, the clearing stage, then the
diagonal reset; then run the final residual sweep. Abort as in
Section~\ref{g5:sub-cutoff}.

\emph{Deterministic invariants.} Along committed states, the stage-boundary
bounds are maintained by Proposition~\ref{g4:prop-ordinary},
Lemma~\ref{g4:lem-assembly}, and the shifted contraction of
Section~\ref{s7:sec:shifted}. That section supplies the cap and the inverse-row input
that [O] obtains from $\|K\|\le1/3$. The active count $|A|\ge N/2$ is part of
these bounds: the deterministic induction [O, Proposition~7.5] in the form of
Proposition~\ref{s7:prop:induction}, with the shifted cap in place of
$\|K\|\le1/3$.

\emph{Random inputs.} Lemma~\ref{g4:lem-invariant} supplies every conditional
law used, at every stopping time and after failed trials, through
Lemma~\ref{g3:lem-sampling}. No estimate conditions on the future success of a
trial. Retries terminate almost surely (Proposition~\ref{g4:prop-ordinary}).
Each clearing has at most $n_h$ heats, and the reset reads no randomness. At
fixed $m$ there are finitely many scales, tiles and components, so each
scheduled operation is reached after an almost surely finite number of
operations.

\emph{Success.} By Lemma~\ref{g5:lem-abort}, the construction reaches the end of
the final sweep without abort with probability at least $1-e^{-m}$ for $m\ge
M_0$. Increase $n_*$ so that $4n_*\ge M_0$; then every $m\ge4n_0$ satisfies
$m\ge M_0$, and the success probability is at least $1-e^{-m}\ge1/2$. On the
success event,
by the endpoint paragraph of Section~\ref{g5:sub-cutoff}, every potential in the
final matrix is the true value $\sigma Z_i$. The frozen coefficients satisfy
$|r_i|\le C$ and $c\le\im r_i\le C$. The final active inverse is the Schur
inverse of $H_m-E-\eta\diag_Ar$ over the true terminal block. That block is
invertible by Lemma~\ref{g3:lem-minors}. The active Schur block has strictly
negative definite imaginary part before inversion, so the full inverse exists.
Its active diagonal entries have imaginary part at least a fixed $c>0$, by the
endpoint diagonal-lag bound $|g_{ii}-r_i|\le Ct^\beta$ of the last sweep and
$\im r_i\ge c$, exactly as in [O, proof of Proposition~2.1]. Hence $\sigma Z\in
\mathcal S_{m,E}(\Theta_J)$ on the success event, with constants $c_*,C_*$ that
depend only on $J$.

\emph{Measurability and the true marginal.} By Lemma~\ref{s8:lem:borel},
$\mathcal S_{m,E}(\Theta_J)$ is Borel; its proof exhausts the unbounded potential
space by the boxes $[-k,k]^{\T_m}$, which replace the compact cube $[-1,1]^N$ of
[O, Proposition~8.3]. The success event is contained in
$\{\sigma Z\in\mathcal S_{m,E}(\Theta_J)\}$, and the law of $\sigma Z$ under
$\Prob$ is the Gaussian product law. So
$\Prob(\sigma Z\in\mathcal S_{m,E}(\Theta_J))$ is a probability for the true
potential alone, and it is at least the success probability. No conditional law
on successful outcomes and no measurable selection of $(A,r)$ is used.

\emph{Uniformity and the threshold.} Every constant above depends only on $J$.
The schedule enters only through $t_n=u(4^{-n}+4^{-m})$ with $u\in(1/4,1]$
[O,~(156)], so all bounds are uniform in $u$, $E\in J_1$ and $m\ge4n_0$. If
$\sigma<2^{-n_*}$ then $\sigma^{-2}>4^{n_*}$, so $n_0\ge n_*$. Increasing $n_*$
also gives $2\sigma^2\le t_J$, the smallness required by
Theorem~\ref{s6:thm:init}.
\end{proof}

Proposition~\ref{g5:prop-certificate} is the input of the spectral readout in
Section~\ref{s8:sec:readout}. There the probability of the certificate event is
used under the unconditional Gaussian law.

\providecommand{\lu}{\_\allowbreak}
\providecommand{\ld}{.\allowbreak}
\providecommand{\lean}[1]{\textup{(Lean: \texttt{#1})}}
\providecommand{\avgu}{\operatorname{avg}_u}
\providecommand{\avgl}{\operatorname{avg}_l}
\section{Initialization on a compact interval of the band}\label{s6:sec:init}

The first sweep begins on a torus with all partial potentials equal to zero. We must choose a diagonal damping whose resolvent reproduces that damping on the diagonal. For a translation-invariant start this is one scalar fixed-point equation. Its imaginary part gives a Ward identity that controls the norm of the entrywise square $K$. To propagate the inverse of $I-K$, we also need a strict contraction for $(I+K)/2$.

Two other estimates control the subsequent random updates. The fourth powers in a row of the normalized Green matrix must have small sum, and the Dirichlet form from its squared moduli must have a quantitative inverse on mean-zero vectors. Both estimates come from correlations of two translated free resolvents on the finite frequency grid. A phase-uniform bound for a one-dimensional oscillatory sum allows the two energy shells to be tangent, as they may be at interior energies. Theorem~\ref{s6:thm:init} collects the estimates with one choice of scale for the whole window.

\subsection{Conventions}\label{s6:sec:conv}

\emph{Energy window.} Fix a compact interval $J\subset(-6,6)$ and a number $\mu=\mu_J\in(0,1]$ with
$J\subset[-6+4\mu,6-4\mu]$. Put
\[
 J_1=[-6+3\mu,\,6-3\mu],\qquad \mathcal A_\mu=[-6+\mu,\,6-\mu].
\]
Thus $J$ lies in the interior of $J_1$. All results of this section hold for every $E\in J_1$; this is the open
neighbourhood of $J$ used in Theorem~\ref{s2:thmA}. All constants below are explicit functions of $\mu$; none
depends on $E$, $\sigma$, $m$ or $L$.

\emph{The grid.} For an integer $L\ge1$ and $x\in\Z/L\Z$ let $\omega(x)=2\pi c/L$, where $c$ is the representative of
$x$ with $-L/2\le c<L/2$; thus $\omega(x)\in[-\pi,\pi)$, and $x\mapsto\omega(x)$ is a bijection of $\Z/L\Z$ onto
$(2\pi/L)\Z\cap[-\pi,\pi)$. The frequency grid is $\Kgrid=(\Z/L\Z)^3$, with $N=L^3$ points;
we identify $k\in\Kgrid$ with its angle vector $(\omega(k_1),\omega(k_2),\omega(k_3))$ and write
$k_j$ for $\omega(k_j)$ inside trigonometric functions. Since $\omega(x+y)-\omega(x)-\omega(y)\in2\pi\Z$, every
$2\pi$-periodic function of the angles is a function on the group $\Kgrid$. We write
$|\zeta|=(\sum_j\omega(\zeta_j)^2)^{1/2}$, and
$\avgk f=N^{-1}\sum_{k\in\Kgrid}f(k)$; $\avgl$ and $\avgu$ are the same average in another variable.
For even $L$ let $Q\in\Kgrid$ have all coordinates $L/2$, so that $\omega(Q_j)=-\pi$.

\emph{Dispersion and resolvents.} Put
\[
 a(k)=-2\sum_{j=1}^3\cos k_j,\qquad R_z(k)=\frac1{a(k)-z}\quad(\im z>0).
\]
The free hopping matrix $H_0=-\mathrm{Adj}_L$ on $\T_L=(\Z/L\Z)^3$ is the Fourier multiplier $a$: with unnormalized
coefficients $\widehat y(k)=\sum_xy_xe^{-ik\cdot x}$, one has $(H_0-z)^{-1}_{xy}=N^{-1}\sum_{k\in\Kgrid}
R_z(k)e^{ik\cdot(x-y)}$. We write $z=E+tr=\alpha+iv$, so $\alpha=E+t\Rea r$ and
$v=t\im r$; $R_{E+tr}$ is \texttt{gridResolvent E t r}. For even $L$, $a(k+Q)=-a(k)$; always $a(-k)=a(k)$, and
$|a(k+\zeta)-a(k)|\le2\sum_j|\omega(\zeta_j)|\le2\sqrt3|\zeta|$.

\emph{Scales.} With $n_0=\lfloor\log_4\sigma^{-2}\rfloor$ and the scales of Section~\ref{s2:sec:certificate},
$s_n=\sigma^24^{n_0-n}$, $\eta=\eta_m=s_m$, $t_n=s_n+\eta$, the startup scale is $t=t_{n_0}=\sigma^2(1+4^{n_0-m})
\in[\sigma^2,2\sigma^2]$, and $L=L_m=4^{20m}$ is even. Since $\sigma^2>4^{-n_0-1}$ and $m\ge4n_0\ge n_0+1$,
\begin{equation}\label{s6:eq:Lt}
 L\ge t^{-20}.
\end{equation}
We also use the abbreviations of~\cite[\S2]{OAI2026AC}: $\delta=.01$ and $\kappa=.005\delta$, and for a state $g=(M-t\diag r)^{-1}$, $h=\sqrt t\,g$,
$K_{ij}=h_{ij}^2$, $F_{ij}=|h_{ij}|^2$, $q_i=\im g_{ii}$, $D=\diag(pq)-\diag(p)F\diag(p)$ with $p=\im r$, and $X=D^+$
on neutral charges. At the free state these are \texttt{initialK}, \texttt{initialF}, \texttt{initialD},
\texttt{initialX}, and $\sum_j|h_{ij}|^4$ is \texttt{fourthRow}. $\Lambda$ is the positive nearest-neighbour Laplacian
of $\T_L$, with symbol
\begin{equation}\label{s6:eq:lambda}
 \ell(\zeta)=4\sum_{j=1}^3\sin^2(\omega(\zeta_j)/2),\qquad \frac4{\pi^2}|\zeta|^2\le\ell(\zeta)\le|\zeta|^2 .
\end{equation}
The two-sided bound follows from $(2/\pi)|y|\le|\sin y|\le|y|$ for $|y|\le\pi/2$. Unless a prefix is shown, Lean
names refer to the namespace \texttt{GaussianAC3DInterior}, and \texttt{Osc.} to its subnamespace
\texttt{GaussianAC3DInterior.Osc}.

\subsection{One-dimensional grid sums}\label{s6:sec:osc}

The first lemma is a form of the inequality of Kuzmin (1927) and Landau (1928) for exponential sums with monotone
phase steps; we include its proof.

\begin{lemma}[Kuzmin--Landau summation; Proved]\label{s6:lem:kl}
Let $N\ge0$, let $h_0,\dots,h_{N+1}$ be real, and put $d_m=h_{m+1}-h_m$. Suppose $0<\delta_0\le d_0\le d_1\le\dots\le
d_N<\pi$. Then
\[
 \Bigl|\sum_{m=0}^Ne^{ih_m}\Bigr|\le1+\cot(\delta_0/2)
 .
\]
Consequently, if $h_0,\dots,h_N$ have steps $d_0,\dots,d_{N-1}$ of one sign, with $\delta_0\le|d_m|<\pi$ and $|d_m|$
monotone in $m$, where $0<\delta_0\le\pi$, then $|\sum_{m=0}^Ne^{ih_m}|\le2+\cot(\delta_0/2)$.
\end{lemma}

\begin{proof}
Write $e_m=e^{ih_m}$. Since $0<d_m<\pi$, $e^{id_m}\ne1$ and $e_m=c_m(e_{m+1}-e_m)$ with
\[
 c_m=\frac1{e^{id_m}-1}=\frac{e^{-id_m/2}}{2i\sin(d_m/2)}=-\frac12-\frac i2\,\chi_m,\qquad\chi_m=\cot(d_m/2).
\]
The real part telescopes: $\sum_{m=0}^N(-\frac12)(e_{m+1}-e_m)=-\frac12(e_{N+1}-e_0)$ has modulus at most $1$. For the
rest, summation by parts gives
\[
 \sum_{m=0}^N\chi_m(e_{m+1}-e_m)=\chi_Ne_{N+1}-\chi_0e_0-\sum_{m=1}^N(\chi_m-\chi_{m-1})e_m .
\]
Since $d_m/2\in(0,\pi/2)$ is nondecreasing and $\cot$ is positive and decreasing on $(0,\pi/2)$, the $\chi_m$ are
positive and nonincreasing, so $\sum_{m=1}^N|\chi_m-\chi_{m-1}|=\chi_0-\chi_N$. The modulus of the right side is
therefore at most $\chi_N+\chi_0+\chi_0-\chi_N=2\chi_0$, and $|\sum_me_m|\le1+\frac12\cdot2\chi_0\le
1+\cot(\delta_0/2)$, since $d_0\ge\delta_0$.

For the second statement: if $N=0$ the sum has modulus $1\le2+\cot(\delta_0/2)$ (here $\cot(\delta_0/2)\ge0$ because
$\delta_0\le\pi$). If $N\ge1$, the four cases reduce to positive nondecreasing steps: replacing $h_m$ by $-h_m$
conjugates the sum and changes the sign of the steps, and replacing $h_m$ by $h_{N-m}$ reverses the order of the
terms and turns the steps $d_m$ into $-d_{N-1-m}$; neither changes the modulus. With positive nondecreasing steps
$d_0,\dots,d_{N-1}$, the first statement applied to $h_0,\dots,h_N$ (with $N-1$ in place of $N$) bounds the first $N$
terms by $1+\cot(\delta_0/2)$, and the last term has modulus $1$.
\end{proof}

For $\theta\in\R$ and $\lambda\ge0$ put
\[
 S_L(\theta,\lambda)=\sum_{x\in\Z/L\Z}e^{i\lambda\cos(\omega(x)+\theta)}.
\]
It is the grid analogue of $L$ times the Bessel function $J_0(\lambda)$.

\begin{lemma}[Phase-uniform discrete Bessel bound; Proved]\label{s6:lem:bessel}
For every integer $L\ge1$, every $\theta\in\R$ and every $0\le\lambda\le L/8$,
\[
 |S_L(\theta,\lambda)|\le\frac{4L}{\sqrt{1+\lambda}}.
\]
\end{lemma}

\begin{proof}
As $x$ runs over $\Z/L\Z$, $\omega(x)$ runs over the residues $2\pi n/L$, $0\le n<L$, modulo $2\pi$, so
$S_L(\theta,\lambda)=\overline{S}$ with $S=\sum_{n=0}^{L-1}e^{i\phi_n}$ and $\phi_n=-\lambda\cos(\theta+2\pi n/L)$.
If $\lambda<8$, then $|S|\le L\le4L/\sqrt{1+\lambda}$ because $\sqrt{1+\lambda}<3$. Let $\lambda\ge8$; then
$L\ge8\lambda\ge64$.

\emph{Normalization.} Replacing $\theta$ by $\theta+2\pi j/L$ with $j\in\Z$ permutes the terms of $S$ cyclically; we
may therefore assume that $\psi_0:=\theta+\pi/L$ satisfies $-\pi/2\le\psi_0\le-\pi/2+2\pi/L$. Put $\psi_n=\theta+\pi(2n+1)/L=\psi_0+2\pi n/L$. Then
$-\pi/2\le\psi_0<\psi_1<\dots<\psi_{L-1}=\psi_0+2\pi-2\pi/L\le3\pi/2$, and
\[
 \phi_{n+1}-\phi_n=\lambda\bigl(\cos(\theta+2\pi n/L)-\cos(\theta+2\pi(n+1)/L)\bigr)=A\sin\psi_n,\qquad
 A=2\lambda\sin(\pi/L)
\], with $0<A\le2\pi\lambda/L\le\pi/4$.

\emph{Six runs.} Put $\gamma=\pi/\sqrt{2\lambda}$; since $2\lambda\ge16$, $0<\gamma\le\pi/4$. For $c\in\R$ let $i(c)$ be
the least $n\ge0$ with $\psi_n\ge c$; since $\psi_L=\psi_0+2\pi\ge3\pi/2$,
\[
 0\le i(-\gamma)\le i(\gamma)\le i(\pi/2)\le i(\pi-\gamma)\le i(\pi+\gamma)\le L .
\]
These five indices split $\{0,\dots,L-1\}$ into six runs of consecutive indices $n$, on which $\psi_n$ lies in
\[
 [-\tfrac\pi2,-\gamma),\quad[-\gamma,\gamma),\quad[\gamma,\tfrac\pi2),\quad[\tfrac\pi2,\pi-\gamma),\quad
 [\pi-\gamma,\pi+\gamma),\quad[\pi+\gamma,\tfrac{3\pi}2]
\]
respectively. The second and fifth runs are windows: their $\psi_n$ lie in an interval of length $2\gamma$ with
spacing $2\pi/L$, so each has at most $\gamma L/\pi+1$ terms, and contributes at most that
much. On each of the other four runs, the arc of $\psi$ is one on which $\sin\psi$ has a constant sign,
$|\sin\psi|\ge\sin\gamma$, and $\sin$ is monotone. For consecutive indices $n,n+1$ of such a run the step
$\phi_{n+1}-\phi_n=A\sin\psi_n$ therefore has a constant sign, its modulus lies in $[\delta_0,\pi/4]$ with
$\delta_0=A\sin\gamma$, and it is monotone in $n$. By the second part of Lemma~\ref{s6:lem:kl} each of the four runs
contributes at most $2+\cot(\delta_0/2)$.

\emph{The step bound.} Since $\sin y\ge2y/\pi$ on $[0,\pi/2]$, and $\pi/L,\gamma\le\pi/2$,
$\delta_0/2=\lambda\sin(\pi/L)\sin\gamma\ge\lambda\cdot\frac2L\cdot\frac{2\gamma}\pi=\frac{4\lambda\gamma}{\pi L}$; also $\delta_0/2\le\pi/8$, and $\cot y\le1/y$ on $(0,\pi/2)$. Hence $\cot(\delta_0/2)\le\pi L/(4\lambda\gamma)$, and
\[
 |S|\le4\Bigl(2+\frac{\pi L}{4\lambda\gamma}\Bigr)+2\Bigl(\frac{\gamma L}\pi+1\Bigr)
 =10+\frac{\pi L}{\lambda\gamma}+\frac{2\gamma L}\pi=10+\frac{4L}{\sqrt{2\lambda}}
 ,
\]
because $\pi/(\lambda\gamma)=\sqrt{2\lambda}/\lambda=2/\sqrt{2\lambda}$ and $2\gamma/\pi=2/\sqrt{2\lambda}$.

\emph{Conclusion.} For $\lambda\ge8$, $4\sqrt{1+\lambda}\le3\sqrt{2\lambda}$ (equivalently $16\le2\lambda$) and
$10\sqrt{1+\lambda}\le L$ (since $100(1+\lambda)\le512\lambda\le64\lambda^2\le L^2$). Therefore
$10+4L/\sqrt{2\lambda}\le L/\sqrt{1+\lambda}+3L/\sqrt{1+\lambda}=4L/\sqrt{1+\lambda}$.
\end{proof}

\subsection{Free resolvent averages}\label{s6:sec:free}

\begin{lemma}[Grid Laplace bounds; Proved]\label{s6:lem:G0}
Let $L\ge1$ and $\im z=v>0$. Then
\begin{align*}
 \avgk R_z&=i\int_0^\infty e^{izs}\Bigl(\frac{S_L(0,2s)}L\Bigr)^3ds,&
 |\avgk R_z|&\le64+\frac{16}{Lv^2},\\
 \avgk R_z^2&=-\int_0^\infty s\,e^{izs}\Bigl(\frac{S_L(0,2s)}L\Bigr)^3ds,&
 |\avgk R_z^2|&\le\frac{41}{\sqrt v}+\frac{32}{Lv^3}.
\end{align*}
\end{lemma}

\begin{proof}
For $\im w>0$, $\int_0^\infty e^{iws}ds=i/w$ and $\int_0^\infty se^{iws}ds=-1/w^2$. With $w=z-a(k)$ this gives $R_z(k)=i\int_0^\infty e^{i(z-a(k))s}ds$ and
$R_z(k)^2=-\int_0^\infty se^{i(z-a(k))s}ds$. Average over the finite set $\Kgrid$ and use
\[
 \sum_{k\in\Kgrid}e^{-ia(k)s}=\prod_{j=1}^3\sum_{x\in\Z/L\Z}e^{2is\cos\omega(x)}=S_L(0,2s)^3
 ;
\]
this proves the two formulas.

For $s\ge0$ we claim $(|S_L(0,2s)|/L)^3\le64(1+2s)^{-3/2}+16s/L$. If $2s\le L/8$ this
is Lemma~\ref{s6:lem:bessel}; otherwise $16s/L>1\ge(|S_L|/L)^3$. Since $|e^{izs}|=e^{-vs}\le1$,
\[
 |\avgk R_z|\le\int_0^\infty\frac{64\,ds}{(1+2s)^{3/2}}+\frac{16}L\int_0^\infty se^{-vs}ds=64+\frac{16}{Lv^2}.
\]
For the square use $s\cdot64(1+2s)^{-3/2}\le64s(2s)^{-3/2}=16\sqrt2\,s^{-1/2}$:
\[
 |\avgk R_z^2|\le16\sqrt2\int_0^\infty s^{-1/2}e^{-vs}ds+\frac{16}L\int_0^\infty s^2e^{-vs}ds
 =\frac{16\sqrt{2\pi}}{\sqrt v}+\frac{32}{Lv^3},
\]
and $16\sqrt{2\pi}\le41$.
\end{proof}

\begin{lemma}[Dyadic heights; Proved]\label{s6:lem:dyadic}
Let $L\ge1$, $\im z=v>0$, $b\ge1$ and let $j_*\ge0$ be an integer. Then
\[
 \avgk|R_z|\le2b\,(j_*+1)\Bigl(64+\frac{16}{Lv^2}\Bigr)+\frac1{b^{j_*}v}
 .
\]
\end{lemma}

\begin{proof}
Let $D\in\R$ and $\rho=(D^2+v^2)^{1/2}$. We show
\[
 \frac1\rho\le2b\sum_{j=0}^{j_*}\frac{b^jv}{D^2+(b^jv)^2}+\frac1{b^{j_*}v}.
\]
If $\rho>b^{j_*}v$ the last term alone suffices. Otherwise let $j\le j_*$ be least with $\rho\le b^jv$. Then
$b^jv\le b\rho$ (for $j=0$ because $v\le\rho$, for $j\ge1$ because $b^{j-1}v<\rho$), and $D^2\le\rho^2\le(b^jv)^2$, so
$b^jv/(D^2+(b^jv)^2)\ge1/(2b^jv)\ge1/(2b\rho)$; all other terms are nonnegative. Apply this with $D=a(k)-\Rea z$: then
$1/\rho=|R_z(k)|$ and $b^jv/(D^2+(b^jv)^2)=\im R_{z_j}(k)$ with $z_j=\Rea z+ib^jv$. Averaging over $k$ and using
$\avgk\im R_{z_j}\le|\avgk R_{z_j}|\le64+16/(L(b^jv)^2)\le64+16/(Lv^2)$ (Lemma~\ref{s6:lem:G0}) proves the claim.
\end{proof}

\subsection{Shell counts}\label{s6:sec:patch}

Put
\[
 c_\mu=\frac{(\mu/96)^2}{4\pi^3}.
\]

\begin{lemma}[Grid shells; Proved]\label{s6:lem:patch}
Let $L$ be even, $\alpha\in\mathcal A_\mu$, $0<w\le1$, $L\ge96\pi/\mu$ and $L\ge4\pi/w$.
\begin{enumerate}
\item[(a)] $N^{-1}\#\{k\in\Kgrid:|a(k)-\alpha|\le w\}\ge c_\mu w$.
\item[(b)] If moreover $w\le\mu/16$, then for every $\epsilon\in\{\pm1\}^3$ there is a set $\mathcal S^\epsilon\subset
\Kgrid$ with $\#\mathcal S^\epsilon\ge c_\mu wN$ such that every $k\in\mathcal S^\epsilon$ satisfies
$|a(k)-\alpha|\le w$ and $\epsilon_j\sin k_j\ge\mu/16$ for $j=1,2,3$.
\end{enumerate}
\end{lemma}

The proof uses only the Lipschitz bound $|\cos x-\cos y|\le|x-y|$ and a count of grid angles in an interval; no
transversality or curvature of the level sets of $a$ enters.

\begin{proof}
\emph{One-dimensional count.} If $c\in\R$ and $\lambda\ge0$ with $|c|+\lambda\le3$, then
$\#\{x:|\omega(x)-c|\le\lambda\}\ge\lambda L/\pi-1$: the interval
$[c-\lambda,c+\lambda]\subset[-3,3]\subset[-\pi,\pi)$ has length $2\lambda$, the grid angles are exactly the points of
$(2\pi/L)\Z$ in $[-\pi,\pi)$, and an interval of length $2\lambda$ contains at least $2\lambda L/(2\pi)-1$ of them.

\emph{The case $\alpha\le0$, $\epsilon=(1,1,1)$.} Let $\beta=\arccos(-\alpha/6)$, so $\cos\beta=-\alpha/6\in[0,1-\mu/6]$
and $\beta\in(0,\pi/2]$; moreover $\beta>\mu/48$, because $\cos(\mu/48)\ge1-\mu^2/4608>1-\mu/6$. Let
$I_1=\{x:|\omega(x)-\beta|\le\mu/48\}$. Since $\beta+\mu/48\le3$, $\#I_1\ge\mu L/(48\pi)-1\ge\mu L/(96\pi)$, by
$L\ge96\pi/\mu$. For $x,y\in I_1$ put
\[
 c_3=-\frac\alpha2-\cos\omega(x)-\cos\omega(y)=\cos\beta-(\cos\omega(x)-\cos\beta)-(\cos\omega(y)-\cos\beta),
\]
using $-\alpha/2=3\cos\beta$. By the Lipschitz bound, $c_3\in[\cos\beta-\mu/24,\cos\beta+\mu/24]\subset[-\mu/24,1-\mu/8]$.
Let $\theta_3=\arccos c_3$. Since $c_3\ge-1/24>\cos(\pi-1)$, $\theta_3<\pi-1$, and since $c_3\le1-\mu/8<\cos(\mu/32)$,
$\theta_3>\mu/32$. Let $I_3=\{x:|\omega(x)-\theta_3|\le w/2\}$; since $\theta_3+w/2\le3$, $\#I_3\ge wL/(2\pi)-1\ge
wL/(4\pi)$, by $L\ge4\pi/w$. For $k=(x,y,x_3)$ with $x,y\in I_1$ and $x_3\in I_3$,
\[
 a(k)-\alpha=-2\bigl(\cos\omega(x_3)-c_3\bigr),\qquad|a(k)-\alpha|\le2|\omega(x_3)-\theta_3|\le w .
\]
Distinct triples are distinct grid points, and $I_3$ depends on $(x,y)$ only through $c_3$; hence there are at least
$(\mu L/(96\pi))^2\cdot wL/(4\pi)=c_\mu wN$ such points. This proves (a) for $\alpha\le0$.

Let $w\le\mu/16$. For $x\in I_1$, $\omega(x)\in(0,\pi)$ and $\cos\omega(x)\in[-\mu/48,1-7\mu/48]$; for $x_3\in I_3$,
$\omega(x_3)\in[\theta_3-\mu/32,\theta_3+\mu/32]\subset(0,\pi)$ and $\cos\omega(x_3)\in[c_3-\mu/32,c_3+\mu/32]\subset
[-7\mu/96,1-3\mu/32]$. So all three angles $\theta$ of $k$ lie in $(0,\pi)$ with $|\cos\theta|\le1-m$, $m=3\mu/32$.
For such $\theta$, $\sin\theta=(1-\cos^2\theta)^{1/2}\ge(2m-m^2)^{1/2}\ge m\ge\mu/16$, since $m\le1$. This is (b) for
$\alpha\le0$ and $\epsilon=(1,1,1)$.

\emph{The other cases.} For even $L$ the map $k\mapsto Q-k$ is a bijection of $\Kgrid$; the angles of $Q-k$ are
$-\pi-k_j$ modulo $2\pi$, so $a(Q-k)=-a(k)$ and $\sin(Q_j-k_j)=\sin k_j$. Applying
the case $\alpha\le0$ to $-\alpha$ and mapping the set by $k\mapsto Q-k$ gives the case $\alpha>0$. The reflection $k_j\mapsto-k_j$ of one coordinate is a bijection of $\Kgrid$ that preserves
$a$ and changes the sign of $\sin k_j$; composing reflections gives every $\epsilon$.
\end{proof}

\subsection{The free row: fixed point and Ward normalization}\label{s6:sec:fixed}

Put
\begin{gather*}
 a_0=\frac{(\mu/96)^2}{8\pi^3}=\frac{c_\mu}2,\qquad B=65,\qquad t_J=\Bigl(\frac{a_0^2}{10^{20}}\Bigr)^{16},\\
 \mathfrak B=\{r\in\C:|\Rea r|\le B,\ a_0\le\im r\le B\}
\end{gather*}.
For $r\in\mathfrak B$ one has $v=t\im r\in[a_0t,Bt]$.

\begin{lemma}[Thresholds; Proved]\label{s6:lem:thresholds}
Let $0<t\le t_J$ and $L\ge t^{-20}$. Then
\begin{enumerate}
\item[(a)] $a_0\le10^{-6}\mu^2\le1$, $t\le a_0$, $t\le a_0/26896$, $t\le(a_0/8192)^{16}$, $65t\le\mu/16$ and
$\sqrt t\le\mu/32$;
\item[(b)] $L\ge8$, $L\ge96\pi/\mu$, $L\ge4\pi/(ta_0)$, $L\ge16/(ta_0)^2$ and $L\ge128/(t^2a_0^3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\pi^3\ge27$, $a_0\le\mu^2/(9216\cdot8\cdot27)\le10^{-6}\mu^2$. As $a_0\le1$, $t\le t_J=a_0^{32}10^{-320}$
gives $t\le10^{-320}a_0$, hence $t\le a_0$ and $t\le a_0/26896$; and $t\le a_0^{16}10^{-320}\le(a_0/8192)^{16}$ because
$8192^{16}=2^{208}<10^{63}$. Then $65t\le65a_0\le65\cdot10^{-6}\mu^2\le\mu/16$ and $\sqrt t\le\sqrt{a_0}\le10^{-3}\mu
\le\mu/32$.
(b) Since $t\le10^{-320}$, $t^{-20}\ge8$, and $t^{15}\le1/128$. By (a), $1/\mu\le10^{-6}/t$, so $96\pi/\mu\le1/t\le
t^{-20}$; and $a_0\ge t$ gives $4\pi/(ta_0)\le4\pi t^{-2}$, $16/(ta_0)^2\le16t^{-4}$ and $128/(t^2a_0^3)\le128t^{-5}$,
each at most $t^{-20}$.
\end{proof}

\begin{proposition}[Free row; Proved]\label{s6:prop:fixed}
Let $0<t\le t_J$, let $L\ge t^{-20}$ be even, and let $E\in J_1$. The map $\Phi_E(r)=\avgk R_{E+tr}$ sends $\mathfrak B$ into itself and satisfies $|\Phi_E(r)-\Phi_E(r')|\le\frac12|r-r'|$
on $\mathfrak B$. Its unique fixed point $r=r(E)\in\mathfrak B$ depends continuously on $E$. With $p=\im r$ and
$g=(H_0-E-tr)^{-1}$,
\begin{equation}\label{s6:eq:ward}
 g_{ii}=r,\qquad t\avgk|R_z|^2=1,\qquad \sum_jF_{ij}=1,\qquad Fp=q=p\mathbf 1 .
\end{equation}
\end{proposition}

\begin{proof}
Let $r\in\mathfrak B$, $z=E+tr$. By Lemma~\ref{s6:lem:thresholds}(a), $|E|+65t\le6-3\mu+\mu/16\le6-\mu$, so
$\alpha=E+t\Rea r\in\mathcal A_\mu$; and $v=t\im r\in[ta_0,65t]$ with $65t\le1$.

\emph{$\Phi_E(\mathfrak B)\subset\mathfrak B$.} By Lemma~\ref{s6:lem:G0} and
$L\ge16/(ta_0)^2$, $|\Phi_E(r)|\le64+16/(Lv^2)\le64+16/(L(ta_0)^2)\le65$; hence $|\Rea\Phi_E(r)|\le65$ and
$\im\Phi_E(r)\le65$. On the shell $\{k:|a(k)-\alpha|\le v\}$ one has $\im R_z=v/((a-\alpha)^2+v^2)\ge1/(2v)$, and
$\im R_z>0$ everywhere. Lemma~\ref{s6:lem:patch}(a) applies with $w=v\le1$, since $L\ge96\pi/\mu$ and
$L\ge4\pi/(ta_0)\ge4\pi/v$. Hence $\im\Phi_E(r)\ge c_\mu v/(2v)=c_\mu/2=a_0$.

\emph{Contraction.} The map $\Phi_E$ is holomorphic on $\{\im r>0\}$ with $\Phi_E'(r)=t\avgk R_z^2$. By Lemma~\ref{s6:lem:G0},
\[
 |\Phi_E'(r)|\le t\Bigl(\frac{41}{\sqrt v}+\frac{32}{Lv^3}\Bigr)\le41\sqrt{\frac t{a_0}}+\frac{32}{Lt^2a_0^3}
 \le\frac14+\frac14,
\]
because $t\le a_0/26896=a_0/164^2$ gives $41\sqrt{t/a_0}\le1/4$, and $L\ge128/(t^2a_0^3)$. Since $\mathfrak B$ is
convex, $\Phi_E$ is $\frac12$-Lipschitz on $\mathfrak B$; since $\mathfrak B$ is closed and $\Phi_E(\mathfrak
B)\subset\mathfrak B$, the contraction mapping theorem gives a unique fixed point.
For $E,E'\in J_1$, $|r(E)-r(E')|\le\frac12|r(E)-r(E')|+|\Phi_E(r(E'))-\Phi_{E'}(r(E'))|$, and the last term tends to
$0$ as $E'\to E$ (a finite average of continuous functions of $E$); hence $r$ is continuous.

\emph{Ward normalization.} The matrix $g$ is the Fourier multiplier $R_z$, so $g_{ii}=\avgk R_z=r$. Since $\im R_z=
v|R_z|^2$ and $v=tp$, taking imaginary parts of $r=\avgk R_z$ gives $p=tp\avgk|R_z|^2$; divide by $p>0$. By
Parseval, $\sum_jF_{ij}=t\sum_x|g_{0x}|^2=t\avgk|R_z|^2=1$, and $q_i=\im g_{ii}=p$.
\end{proof}

\subsection{The shifted contraction}\label{s6:sec:shifted}

At the fixed point of Proposition~\ref{s6:prop:fixed}, the matrices $K$ and $F$ are circulant, hence normal, and are
diagonalized by the Fourier transform with eigenvalues~\cite[eq.~(19)]{OAI2026AC}
\begin{equation}\label{s6:eq:symbols}
 \widehat K(\zeta)=t\avgl R_z(l)R_z(\zeta-l),\qquad
 \widehat F(\zeta)=t\avgk R_z(k)\overline{R_z(k+\zeta)},\qquad\zeta\in\Kgrid
\end{equation}. Indeed
$\sum_xt\,g_{0x}^2e^{-i\zeta\cdot x}=tN^{-1}\sum_lR_z(l)R_z(\zeta-l)$; since $R_z(-k)=R_z(k)$, also
$\widehat K(\zeta)=t\avgk R_z(k)R_z(k+\zeta)$. The symbol $\widehat F$ is real (substitute $k\mapsto-k-\zeta$),
$\widehat F(0)=1$ by~\eqref{s6:eq:ward}, and by $|R_z(k)R_z(k')|\le\frac12(|R_z(k)|^2+|R_z(k')|^2)$, the shift
invariance of $\avgk$ and~\eqref{s6:eq:ward}, $|\widehat K(\zeta)|,|\widehat F(\zeta)|\le t\avgk|R_z|^2=1$.

\begin{proposition}[Shifted contraction; Proved]\label{s6:prop:shifted}
Put $c_J=c_\mu/(4B)=a_0/130$ and $\rho_J=(1-c_J/2)^{1/2}=(1-a_0/260)^{1/2}$. For $0<t\le t_J$, every even
$L\ge t^{-20}$ and every $E\in J_1$, the state of Proposition~\ref{s6:prop:fixed} satisfies
\[
 \|K\|\le1,\qquad \Rea\langle x,Kx\rangle\le(1-c_J)\|x\|^2\ \ (x\in\C^{\T_L}),\qquad
 \Bigl\|\frac{\Id+K}2\Bigr\|\le\rho_J<1
\].
\end{proposition}

\begin{proof}
Since $K$ is normal with eigenvalues $\widehat K(\zeta)$, $\|K\|=\max_\zeta|\widehat K(\zeta)|\le1$. Write $R_z=X+iY$
with $Y=\im R_z>0$. For $\zeta\in\Kgrid$,
\begin{align*}
 \Rea\widehat K(\zeta)&=t\avgl\bigl(X(l)X(\zeta-l)-Y(l)Y(\zeta-l)\bigr)\\
 &\le t\avgl\tfrac12\bigl(X(l)^2+X(\zeta-l)^2\bigr)=t\avgk X^2=1-t\avgk Y^2
\end{align*}, by~\eqref{s6:eq:ward}. On the shell $|a(k)-\alpha|\le v$, $Y(k)\ge1/(2v)$, and by Lemma~\ref{s6:lem:patch}(a) with $w=v$ (applicable as in the proof of
Proposition~\ref{s6:prop:fixed}) the shell has at least $c_\mu vN$ points. Hence
\[
 t\avgk Y^2\ge t\,\frac{c_\mu v}{4v^2}=\frac{c_\mu}{4p}\ge\frac{c_\mu}{4B}=c_J
 .
\]
Thus $\Rea\widehat K\le1-c_J$, which is the quadratic-form bound. With $|\widehat K|\le1$,
\[
 |1+\widehat K(\zeta)|^2=1+2\Rea\widehat K(\zeta)+|\widehat K(\zeta)|^2\le4-2c_J,
\]
and $\|(\Id+K)/2\|=\max_\zeta|1+\widehat K(\zeta)|/2\le(1-c_J/2)^{1/2}$.
\end{proof}

\begin{gremark}[The band centre]\label{s6:rem:centre}
The fixed-point equation at $E=0$ is invariant under $r\mapsto-\bar r$. Indeed $k\mapsto k+Q$ permutes the even grid and $a(k+Q)=-a(k)$, so $\Phi_0(-\bar r)=-\overline{\Phi_0(r)}$. Uniqueness in the symmetric rectangle gives $r=ip$. Consequently
\[
 R_{itp}(k+Q)=-\overline{R_{itp}(k)},\qquad
 \widehat K(Q)=-t\avgk |R_{itp}(k)|^2=-1 .
\]
The last equality is the Ward identity. The checkerboard eigenvector therefore has eigenvalue zero for $(\Id+K)/2$. Continuity in $E$ also shows why the original cap $\|K\|\le 1/3$ fails on a neighbourhood of zero.

\end{gremark}

\subsection{Correlation of two resolvent shells}\label{s6:sec:corr}

For $\im z>0$ and $\zeta\in\Kgrid$ put
\begin{equation}\label{s6:eq:G}
 G_z(\zeta)=\avgu R_z(u)\overline{R_z(u+\zeta)},
\end{equation}
so that $\widehat F(\zeta)=t\,G_{E+tr}(\zeta)$. When $\zeta$ is far from $0$, the shells
$\{a=\alpha\}$ and $\{a(\cdot+\zeta)=\alpha\}$ meet in a set of small measure, and $G_z(\zeta)$ is small. We prove this
on the grid by writing the product of the two resolvents as an average of squares of a single resolvent whose
dispersion has phase-shifted amplitudes.

\begin{lemma}[Symmetric Feynman parameter; Proved]\label{s6:lem:feynman}
Let $X,Y\in\C$ with $\im X<0$ and $\im Y<0$, and put $P(y)=\frac{X+Y}2+y\,\frac{X-Y}2$. Then $P(y)\ne0$ for
$y\in[-1,1]$ and
\[
 \frac1{XY}=\int_0^1\frac{P(y)^{-2}+P(-y)^{-2}}2\,dy.
\]
\end{lemma}

\begin{proof}
For $y\in[-1,1]$, $P(y)=\frac{1+y}2X+\frac{1-y}2Y$ is a convex combination, so $\im P(y)<0$. If $X=Y$ then $P\equiv X$
and the identity is trivial. Otherwise $\frac d{dy}P(y)^{-1}=-\frac{X-Y}2P(y)^{-2}$, so
$\int_{-1}^1P(y)^{-2}dy=-\frac2{X-Y}\bigl(X^{-1}-Y^{-1}\bigr)=\frac2{XY}$; split the integral at $0$ and substitute
$y\mapsto-y$ on $[-1,0]$.
\end{proof}

The symmetric form puts the point $y=0$, where the two weights $\frac{1\pm y}2$ coincide, at an endpoint; the integrals
below are $\int_0^1y^{-7/8}dy=8$.

\begin{lemma}[Correlation bound; Proved]\label{s6:lem:corr}
Let $L\ge1$, $z=\alpha+iv$ with $v>0$, and $\zeta\in\Kgrid$. If $\nu>0$ and some coordinate satisfies
$\nu^2\le2(1-\cos\omega(\zeta_{j_0}))$, then
\[
 |G_z(\zeta)|\le512\,\nu^{-1/2}\,\Gamma(5/8)\,v^{-5/8}+\frac{32}{Lv^3}.
\]
\end{lemma}

\begin{proof}
\emph{Feynman form.} For $u\in\Kgrid$ put $X_u=a(u)-z$ and $Y_u=\bar z-a(u+\zeta)$; both have imaginary part $-v<0$, and
$R_z(u)\overline{R_z(u+\zeta)}=(a(u)-z)^{-1}(a(u+\zeta)-\bar z)^{-1}=-(X_uY_u)^{-1}$. Let $P_u(y)$ be
the polynomial of Lemma~\ref{s6:lem:feynman} for $(X_u,Y_u)$. A direct computation gives
\[
 P_u(y)=b_y(u)-c_y,\qquad b_y(u)=\frac{(1+y)a(u)-(1-y)a(u+\zeta)}2,\qquad c_y=y\alpha+iv
\].
Put $\mathcal Q(y)=\avgu P_u(y)^{-2}$. Lemma~\ref{s6:lem:feynman}, averaged over the finite set $\Kgrid$, gives
\[
 G_z(\zeta)=-\int_0^1\frac{\mathcal Q(y)+\mathcal Q(-y)}2\,dy.
\]
\emph{Phase-shifted amplitudes.} For $y\in[-1,1]$ and each $j$ write $(1+y)-(1-y)e^{i\omega(\zeta_j)}=A_je^{i\varphi_j}$
with $A_j\ge0$. Since $(1+y)\cos\theta-(1-y)\cos(\theta+\omega)=\Rea\bigl(e^{i\theta}((1+y)-(1-y)e^{i\omega})\bigr)$,
and $\cos(u_j+\zeta_j)=\cos(\omega(u_j)+\omega(\zeta_j))$,
\[
 -b_y(u)=\sum_{j=1}^3A_j\cos(\omega(u_j)+\varphi_j).
\]
Moreover $A_j^2=2+2y^2-2(1-y^2)\cos\omega(\zeta_j)$, which gives
\[
 A_j\le2,\qquad A_j\ge2|y|,\qquad A_j^2\ge2(1-\cos\omega(\zeta_j)),\ \text{so } A_{j_0}\ge\nu .
\]
\emph{Laplace form.} Since $\im(c_y-b_y(u))=v>0$, the second formula in the proof of Lemma~\ref{s6:lem:G0} gives
$P_u(y)^{-2}=(c_y-b_y(u))^{-2}=-\int_0^\infty se^{i(c_y-b_y(u))s}ds$, and averaging,
\[
 \mathcal Q(y)=-\int_0^\infty s\,e^{ic_ys}\,\prod_{j=1}^3\frac{S_L(\varphi_j,sA_j)}L\,ds
 ,
\]
because $\sum_ue^{-isb_y(u)}=\prod_j\sum_{x\in\Z/L\Z}e^{isA_j\cos(\omega(x)+\varphi_j)}$.

\emph{The product.} Let $0<|y|\le1$ and $s>0$, and put $\varrho_j=|S_L(\varphi_j,sA_j)|/L\le1$. We claim
\[
 \varrho_1\varrho_2\varrho_3\le64\,\nu^{-1/2}|y|^{-7/8}s^{-11/8}+\frac{16s}L .
\]
If $s>L/16$ the product is at most $1<16s/L$. If $s\le L/16$, then $sA_j\le2s\le L/8$ and Lemma~\ref{s6:lem:bessel}
gives $\varrho_j\le4(1+sA_j)^{-1/2}$. Hence $\varrho_{j_0}\le4(1+\nu s)^{-1/2}\le4(\nu s)^{-1/2}$, and for the two other
indices $\varrho_j\le4(1+|y|s)^{-1/2}$, whose product is $16(1+|y|s)^{-1}\le16(|y|s)^{-7/8}$ (for $\lambda>0$,
$(1+\lambda)^{-1}\le\lambda^{-7/8}$, as one sees separately for $\lambda\ge1$ and $\lambda<1$).

\emph{Integration.} With $|e^{ic_ys}|=e^{-vs}$ and $\int_0^\infty s^{a-1}e^{-vs}ds=\Gamma(a)v^{-a}$,
\[
 |\mathcal Q(y)|\le64\,\nu^{-1/2}|y|^{-7/8}\int_0^\infty s^{-3/8}e^{-vs}ds+\frac{16}L\int_0^\infty s^2e^{-vs}ds
 =64\,\nu^{-1/2}|y|^{-7/8}\,\Gamma(5/8)\,v^{-5/8}+\frac{32}{Lv^3}
\], and the same bound holds for $\mathcal Q(-y)$. Integrating over $y\in(0,1]$ with
$\int_0^1y^{-7/8}dy=8$ gives the claim.
\end{proof}

\begin{corollary}[Smallness of $\widehat F$ at high frequency; Proved]\label{s6:cor:highF}
Let $0<a_*\le1$, let $r\in\C$ with $\im r\ge a_*$, $E\in\R$, $0<t\le(a_*/8192)^{16}$ and $L\ge t^{-20}$. Then for
every $\zeta\in\Kgrid$ with $|\zeta|\ge\sqrt t$,
\[
 |\widehat F(\zeta)|\le\frac{t^{1/16}}2\le\frac{t^\kappa}2 .
\]
The second bound is the statement of; the first is what its proof establishes.
\end{corollary}

\begin{proof}
Put $\tau=t^{1/16}$; then $8192\tau\le a_*\le1$ and $L\tau^{36}\ge L\tau^{320}=Lt^{20}\ge1$. Since $\sum_j
\omega(\zeta_j)^2\ge t$, some coordinate has $\omega(\zeta_{j_0})^2\ge t/3$. Jordan's inequality
$2(1-\cos\theta)\ge4\theta^2/\pi^2$ on $[-\pi,\pi]$ and $\pi^2\le10$ give
$2(1-\cos\omega(\zeta_{j_0}))\ge2t/15\ge t/16=\nu^2$ with $\nu=\tau^8/4$, so $\nu^{-1/2}=2\tau^{-4}$. Here
$v=t\im r\ge a_*\tau^{16}$, so $v^{-5/8}\le a_*^{-5/8}\tau^{-10}\le a_*^{-1}\tau^{-10}$, and $\Gamma(5/8)\le8/5$, because $\tfrac58\Gamma(5/8)=\Gamma(13/8)\le\tfrac38\Gamma(1)+\tfrac58\Gamma(2)=1$ by convexity of $\Gamma$. By Lemma~\ref{s6:lem:corr},
\[
 |\widehat F(\zeta)|=t|G_z(\zeta)|\le\tau^{16}\cdot1024\,\tau^{-4}\cdot\frac85\cdot\frac{\tau^{-10}}{a_*}
 +\frac{32\,\tau^{16}}{La_*^3\tau^{48}}
 \le\frac{8192\,\tau^2}{5a_*}+\frac{32}{8192^3L\tau^{35}}\le\frac\tau5+\frac\tau4\le\frac\tau2,
\]
using $a_*\ge8192\tau$ twice and $L\tau^{36}\ge1$. Finally $\tau=t^{1/16}\le t^\kappa$ because $t\le1$ and
$\kappa=1/20000<1/16$.
\end{proof}

\subsection{Fourth-power rows}\label{s6:sec:fourth}

\begin{proposition}[Fourth rows through correlations; Proved]\label{s6:prop:core}
Let $L\ge4$, $t>0$, and let $r$ with $\im r>0$ satisfy $r=\Phi_E(r)$; put $z=E+tr$. Let $\lambda\ge0$ and $M\ge0$ be
such that the correlation~\eqref{s6:eq:G} satisfies $|G_z(\zeta)|\le M$ for every $\zeta\in\Kgrid$ with $|\omega(\zeta_j)|\ge\lambda$ for some $j$. Then for every
$i$,
\[
 \sum_j|h_{ij}|^4\le t^2M\bigl(\avgk|R_z|\bigr)^2+\Bigl(\frac\lambda\pi+\frac1L\Bigr)^3
 .
\]
\end{proposition}

\begin{proof}
The row $j\mapsto K_{ij}=h_{ij}^2$ of the circulant $K$ has Fourier transform $\widehat K$, so by Parseval
$\sum_j|h_{ij}|^4=\operatorname{avg}_\zeta|\widehat K(\zeta)|^2$, and by~\eqref{s6:eq:symbols}
$|\widehat K(\zeta)|^2=t^2N^{-2}|\sum_lR_lR_{\zeta-l}|^2$, where $R_l=R_z(l)$. Expanding
the square and substituting $u=\zeta-l$,
\[
 \sum_\zeta\Bigl|\sum_lR_lR_{\zeta-l}\Bigr|^2=\sum_{l,m}R_l\overline{R_m}\,T(l-m),\qquad
 T(\zeta)=\sum_uR_u\overline{R_{u+\zeta}}=N\,G_z(\zeta)
\]. By Cauchy--Schwarz and~\eqref{s6:eq:ward},
$|T(\zeta)|\le\sum_u|R_u|^2=N/t$ for every $\zeta$. Let $\mathcal N_\lambda=\{\zeta:
|\omega(\zeta_j)|<\lambda\ \text{for}\ j=1,2,3\}$. Then $|T(\zeta)|\le NM+\mathbf1_{\mathcal
N_\lambda}(\zeta)N/t$ for all $\zeta$, and with $|R_l||R_m|\le\frac12(|R_l|^2+|R_m|^2)$,
\[
 \sum_{l,m}|R_l||R_m||T(l-m)|\le NM\Bigl(\sum_l|R_l|\Bigr)^2+\frac Nt\,\#\mathcal N_\lambda\sum_l|R_l|^2
 =N^3M\bigl(\avgk|R_z|\bigr)^2+\frac{N^2}{t^2}\#\mathcal N_\lambda .
\]
Multiplying by $t^2N^{-3}$ gives $\sum_j|h_{ij}|^4\le t^2M(\avgk|R_z|)^2+\#\mathcal N_\lambda/N$. Finally an open
interval of length $2\lambda$ contains at most $\lambda L/\pi+1$ grid angles, so
$\#\mathcal N_\lambda/N\le((\lambda L/\pi+1)/L)^3$.
\end{proof}

\begin{proposition}[Fourth-power rows; Proved]\label{s6:prop:fourth}
Let $L\ge4$, $0<a_*\le1$, and let $r$ with $\im r\ge a_*$ satisfy $r=\Phi_E(r)$. If $0<t\le(a_*^2/10^{20})^{16}$ and
$L\ge t^{-20}$, then
\[
 \max_i\sum_j|h_{ij}|^4\le\frac{t^{17/16}}{10}\le\frac1{10}t^{1+\delta}.
\]
The second bound is the statement of; the first is what its proof establishes.
\end{proposition}

\begin{proof}
Put $\tau=t^{1/16}$. The hypothesis gives $10^{20}\tau\le a_*^2\le a_*$, so $\tau\le10^{-20}$, and $L\tau^n\ge
L\tau^{320}\ge1$ for $n\le320$. Also $v=t\im r\ge a_*\tau^{16}$.

\emph{Far frequencies.} Take $\lambda=\tau^6$. If $|\omega(\zeta_{j_0})|\ge\tau^6$, Jordan's inequality and
$\pi^2\le10$ give $2(1-\cos\omega(\zeta_{j_0}))\ge\frac25\tau^{12}\ge\tau^{12}/16=\nu^2$ with $\nu=\tau^6/4$, so
$\nu^{-1/2}=2\tau^{-3}$. Lemma~\ref{s6:lem:corr}, $\Gamma(5/8)\le8/5$ and $v^{-5/8}\le a_*^{-1}\tau^{-10}$ give
$|G_z(\zeta)|\le M$ with
\[
 M=\frac{8192}{5a_*\tau^{13}}+\frac{32}{La_*^3\tau^{48}} .
\]
\emph{The average of $|R_z|$.} Let $j_*\ge0$ be the least integer with $2^{j_*}a_*\tau\ge1$; then $2^{j_*}a_*\tau\le2$.
With $b=2^{16}$, $b^{j_*}v\ge2^{16j_*}a_*\tau^{16}\ge(2^{j_*}a_*\tau)^{16}\ge1$ (as $a_*\ge a_*^{16}$), and
$Lv^2\ge La_*^2\tau^{32}\ge10^{20}L\tau^{33}\ge10^{20}$, so $16/(Lv^2)\le1$. Lemma~\ref{s6:lem:dyadic} gives
$\mathsf A:=\avgk|R_z|\le2\cdot2^{16}\cdot65\,(j_*+1)+1\le10^7(j_*+1)$. Since $(j+1)^2\le4\cdot2^j$ for every integer
$j\ge0$,
\[
 \mathsf A^2a_*\tau\le10^{14}\cdot4\cdot2^{j_*}a_*\tau\le8\cdot10^{14}.
\]
\emph{The two terms.} By Proposition~\ref{s6:prop:core},
$\sum_j|h_{ij}|^4\le\tau^{32}M\mathsf A^2+(\tau^6/\pi+1/L)^3$. Using $\mathsf A^2a_*\tau\le8\cdot10^{14}$,
$a_*^2\ge10^{20}\tau$ and $L\tau^{36}\ge1$,
\begin{gather*}
 \frac{8192\,\tau^{19}\mathsf A^2}{5a_*}=\frac{8192\,\tau^{18}}5\cdot\frac{\mathsf A^2a_*\tau}{a_*^2}
 \le\frac{8192\cdot8\cdot10^{14}}{5\cdot10^{20}}\,\tau^{17}\le\frac{\tau^{17}}{40},\\
 \frac{32\,\mathsf A^2}{La_*^3\tau^{16}}=\frac{32\,\mathsf A^2a_*\tau}{La_*^4\tau^{17}}
 \le\frac{32\cdot8\cdot10^{14}}{10^{40}}\cdot\frac{\tau^{17}}{L\tau^{36}}\le\frac{\tau^{17}}{40}.
\end{gather*}
For the near term, $\tau^6/\pi+1/L\le\tau^6+\tau^{320}\le2\tau^6$, and $8\tau^{18}\le\tau^{17}/20$ since
$\tau\le1/160$. The total is at most $\tau^{17}(\frac1{40}+\frac1{40}+\frac1{20})=t^{17/16}/10$, and $t^{17/16}\le
t^{1+\delta}$ because $t\le1$ and $17/16\ge1+\delta$.
\end{proof}

\subsection{The gap of \texorpdfstring{$F$}{F} and the inverse Dirichlet form}\label{s6:sec:gap}

Put
\[
 c_g=\frac{c_\mu\,\mu^2}{49152\,B^3},\qquad C_g=\frac6{a_0^2}.
\]

\begin{lemma}[Two-sided gap; Proved]\label{s6:lem:gap}
For $0<t\le t_J$, even $L\ge t^{-20}$, $E\in J_1$, and every $\zeta\in\Kgrid\setminus\{0\}$, at the state of
Proposition~\ref{s6:prop:fixed},
\[
 c_g\min\Bigl(1,\frac{|\zeta|^2}{t^2}\Bigr)\le1-\widehat F(\zeta)\le C_g\min\Bigl(1,\frac{|\zeta|^2}{t^2}\Bigr).
\]
\end{lemma}

\begin{proof}
By~\eqref{s6:eq:ward} and since $\widehat F$ is real,
$\avgk|R_z-R_z(\cdot+\zeta)|^2=2/t-2\widehat F(\zeta)/t$, that is
\begin{equation}\label{s6:eq:gapid}
 1-\widehat F(\zeta)=\frac t2\avgk|R_z(k)-R_z(k+\zeta)|^2 .
\end{equation}
\emph{Upper bound.} $R_z(k)-R_z(k+\zeta)=(a(k+\zeta)-a(k))R_z(k)R_z(k+\zeta)$ with $|a(k+\zeta)-a(k)|\le2\sqrt3|\zeta|$
and $|R_z(k+\zeta)|\le1/v$, so by~\eqref{s6:eq:ward} $1-\widehat F\le6|\zeta|^2/v^2\le6|\zeta|^2/(a_0t)^2$. Also
$1-\widehat F\le1+|\widehat F|\le2\le C_g$.

\emph{Lower bound, $|\zeta|\le\mu/32$.} Let $\epsilon_j=\operatorname{sign}\omega(\zeta_j)$ (with
$\operatorname{sign}0=1$), and let $\mathcal S^\epsilon$ be the set of Lemma~\ref{s6:lem:patch}(b) for
$\alpha=\Rea z\in\mathcal A_\mu$ and $w=v$; it applies because $v\le65t\le\mu/16$ and $L\ge\max(96\pi/\mu,4\pi/v)$ by
Lemma~\ref{s6:lem:thresholds}. For $k\in\mathcal S^\epsilon$ and $s\in[0,1]$, $\epsilon_j\sin(k_j+s\omega(\zeta_j))\ge
\epsilon_j\sin k_j-|\zeta|\ge\mu/32$, so
\[
 a(k+\zeta)-a(k)=\int_0^1\sum_{j=1}^32\sin\bigl(k_j+s\omega(\zeta_j)\bigr)\,\omega(\zeta_j)\,ds
 \ge\frac\mu{16}\sum_j|\omega(\zeta_j)|\ge\frac\mu{16}|\zeta| .
\]
At each $k\in\mathcal S^\epsilon$, $|R_z(k)|\ge1/(\sqrt2v)$ and $|a(k+\zeta)-z|\le2\sqrt3|\zeta|+2v$, so
\[
 |R_z(k)-R_z(k+\zeta)|^2\ge\frac{(\mu/16)^2|\zeta|^2}{2v^2(2\sqrt3|\zeta|+2v)^2}
 \ge\frac{(\mu/16)^2|\zeta|^2}{24v^2(|\zeta|+v)^2}.
\]
Keeping only these nonnegative terms in~\eqref{s6:eq:gapid} and using $\#\mathcal S^\epsilon\ge c_\mu vN$, $t/v\ge1/B$
and $|\zeta|+v\le B(|\zeta|+t)$,
\[
 1-\widehat F(\zeta)\ge\frac t2\,c_\mu v\,\frac{(\mu/16)^2|\zeta|^2}{24v^2(|\zeta|+v)^2}
 \ge\frac{c_\mu(\mu/16)^2}{48B^3}\,\frac{|\zeta|^2}{(|\zeta|+t)^2}
 \ge c_g\min\Bigl(1,\frac{|\zeta|^2}{t^2}\Bigr),
\]
since $|\zeta|^2/(|\zeta|+t)^2\ge\frac14\min(1,|\zeta|^2/t^2)$. No error term was subtracted, so this holds down to
$|\zeta|=2\pi/L$.

\emph{Lower bound, $|\zeta|>\mu/32$.} Then $|\zeta|\ge\sqrt t$ (Lemma~\ref{s6:lem:thresholds}(a)), and
Corollary~\ref{s6:cor:highF} with $a_*=a_0$, whose hypotheses hold by Lemma~\ref{s6:lem:thresholds}, gives $|\widehat F|\le1/2$, so
$1-\widehat F\ge1/2\ge c_g$.
\end{proof}

\begin{proposition}[Inverse Dirichlet form; Proved]\label{s6:prop:forms}
For $0<t\le t_J$, even $L\ge t^{-20}$ and $E\in J_1$, the state of Proposition~\ref{s6:prop:fixed} has
$D=p^2(\Id-F)$, $\ker D=\C\mathbf1$, and on neutral charges
\[
 X\ge c\,t^2\Lambda^+,\qquad X\ge c\,\Id,\qquad X\le C_0\Id+Ct^2\Lambda^+,\qquad
 X\le(1+t^\kappa)p^{-2}\Id+Ct\Lambda^+,
\]
with $c=4/(\pi^2B^2C_g)$, $C_0=1/(a_0^2c_g)$ and $C=2/(a_0^2c_g)$. These are the comparisons
of~\cite[eq.~(15)]{OAI2026AC}, so the state satisfies~\cite[eq.~(7)]{OAI2026AC} with startup scale $b=t_{n_0}t=t^2$.
\end{proposition}

\begin{proof}
At the fixed point $q=p\mathbf1$, so $D=p^2(\Id-F)$, a circulant with symbol $p^2(1-\widehat F)$, which vanishes only
at $\zeta=0$ by Lemma~\ref{s6:lem:gap}; hence $\ker D=\C\mathbf1$, and on neutral charges $X$ is the circulant with
symbol $\widehat X(\zeta)=p^{-2}(1-\widehat F(\zeta))^{-1}$, $\zeta\ne0$. All operators involved are simultaneously
diagonalized, so each inequality is the corresponding inequality of symbols at every $\zeta\in\Kgrid\setminus\{0\}$.
By Lemma~\ref{s6:lem:gap} and $a_0\le p\le B$,
\[
 \frac1{B^2C_g}\max\Bigl(1,\frac{t^2}{|\zeta|^2}\Bigr)\le\widehat X(\zeta)\le\frac1{a_0^2c_g}
 \Bigl(1+\frac{t^2}{|\zeta|^2}\Bigr).
\]
By~\eqref{s6:eq:lambda}, $4/(\pi^2\ell)\le|\zeta|^{-2}\le1/\ell$, and $c\le1/(B^2C_g)$. This gives the first three
inequalities. For the last: if $|\zeta|\ge\sqrt t$, then $|\widehat F|\le t^\kappa/2\le1/2$ by
Corollary~\ref{s6:cor:highF} with $a_*=a_0$, and $(1-\widehat F)^{-1}\le1+2|\widehat F|\le1+t^\kappa$ (for real $x\le1/2$,
$(1-x)^{-1}\le1+2|x|$). If $|\zeta|<\sqrt t$, then $1\le t/|\zeta|^2$ and $t^2/|\zeta|^2\le t/|\zeta|^2$, so
$\widehat X\le(2/(a_0^2c_g))\,t/|\zeta|^2\le Ct/\ell$. In both cases $\widehat X\le(1+t^\kappa)p^{-2}+Ct\ell^{-1}$.
\end{proof}

\subsection{The initial state}\label{s6:sec:thm}

\begin{theorem}[Initialization on $J$; Proved]\label{s6:thm:init}
Let $J\subset(-6,6)$ be a compact interval and $\mu=\mu_J$. Put
\[
 a_0=\frac{(\mu/96)^2}{8\pi^3},\qquad B=65,\qquad t_J=\Bigl(\frac{a_0^2}{10^{20}}\Bigr)^{16},\qquad
 \rho_J=\Bigl(1-\frac{a_0}{260}\Bigr)^{1/2}<1,
\]
and let $c,C,C_0$ be the constants of Proposition~\ref{s6:prop:forms}; all depend only on $J$. Let $0<\sigma$ with
$2\sigma^2\le t_J$, let $m\ge4n_0$, $L=4^{20m}$, $t=t_{n_0}$, and $E\in J_1$. Take all sites active, all partial
potentials zero, and $g=(H_0-E-tr)^{-1}$. Then:
\begin{enumerate}
\item[(i)] there is a unique $r\in\mathfrak B$ with $r=\avgk R_{E+tr}$; it depends continuously on $E$, and
$|\Rea r|\le B$, $a_0\le p=\im r\le B$;
\item[(ii)] $g_{ii}=r$, $t\avgk|R_{E+tr}|^2=1$, and $Fp=q=p\mathbf1$;
\item[(iii)] $\|K\|\le1$ and $\|(\Id+K)/2\|\le\rho_J$;
\item[(iv)] $\max_i\sum_j|h_{ij}|^4\le\frac1{10}t^{17/16}\le\frac1{10}t^{1+\delta}$;
\item[(v)] $\ker D=\C\mathbf1$ and the four comparisons of Proposition~\ref{s6:prop:forms} hold on neutral
charges, i.e.~\cite[eq.~(15)]{OAI2026AC};
\item[(vi)] $|\widehat F(\zeta)|\le t^{1/16}/2\le t^\kappa/2$ for $\zeta\in\Kgrid$ with $|\zeta|\ge\sqrt t$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $t=t_{n_0}\le2\sigma^2\le t_J$ and $L\ge t^{-20}$ by~\eqref{s6:eq:Lt}, Lemma~\ref{s6:lem:thresholds} applies.
Items (i)--(ii) are Proposition~\ref{s6:prop:fixed}, and (iii) is Proposition~\ref{s6:prop:shifted}. Item (iv) is
Proposition~\ref{s6:prop:fourth} with $a_*=a_0$, whose hypotheses $L\ge4$, $a_0\le1$, $\im r\ge a_0$, $t\le(a_0^2/10^{20})^{16}$
and $L\ge t^{-20}$ hold. Item (vi) is Corollary~\ref{s6:cor:highF} with $a_*=a_0$, whose hypothesis $t\le(a_0/8192)^{16}$ holds by
Lemma~\ref{s6:lem:thresholds}(a). Item (v) is Proposition~\ref{s6:prop:forms}.
\end{proof}

\begin{gremark}[{Relation to~\cite[Proposition~3.6]{OAI2026AC}}]\label{s6:rem:oai}
Theorem~\ref{s6:thm:init} supplies every conclusion of~\cite[Proposition~3.6]{OAI2026AC} on the window $J$, with one
exception: the clause $\|K\|\le1/10$ is replaced by (iii). The stage induction~\cite[Proposition~7.5]{OAI2026AC}
uses the initial state only through these conclusions (its proof begins ``Initialization supplies the assertions at
the first stage, with $\|K\|=o(1)$''); Section~\ref{s7:sec:shifted} shows that every later use of $\|K\|\le1/3$ goes
through with the cap $\|(\Id+K)/2\|\le\rho<1$. The lattice lemmas of~\cite[\S3.1, Lemmas~3.1--3.4]{OAI2026AC}
(dual forms, the charge estimate, the weighted cube inequality, lattice counting) are dimension-general and do not
involve the energy; they are used unchanged. The bottom-of-band lemma~\cite[Lemma~3.5]{OAI2026AC} is replaced by
Lemmas~\ref{s6:lem:bessel}, \ref{s6:lem:G0} and~\ref{s6:lem:patch}. Items (iv) and (vi) hold with the exponents
$17/16>1+\delta$ and $1/16>\kappa$. In the Lean formalization~\cite{XuAndersonAC2026}, the initialization
enters through \texttt{AndersonAC.\allowbreak{}Blueprint.\allowbreak{}Packages.\allowbreak{}initialization} (built from
\texttt{AndersonAC.\allowbreak{}S3.\allowbreak{}initialization\_\allowbreak{}normalized\_\allowbreak{}proof} and \texttt{AndersonAC.\allowbreak{}S3.\allowbreak{}initializationInput\_\allowbreak{}proof}) for the
window $e_2=1/200$; the statements above are its replacement on $J$.
\end{gremark}

\begin{gremark}[Formalization of the initial state]\label{s6:rem:formal}
The Lean development \texttt{GaussianAC3DInterior} contains the finite-grid initialization on compact interior windows. Its assembled declaration is \texttt{initialization\_interior}. This is the starting state for the random iteration. Yao Xu's development~\cite{XuAndersonAC2026} supplies corresponding infrastructure for the uniform model.
\end{gremark}

\section{The shifted contraction through sweeps, clearing and reset}\label{s7:sec:shifted}\label{g7:sec}

The free initial state satisfies $\|K\|\le1$. At the band centre the checkerboard mode attains equality with eigenvalue $-1$. Set
\[
 \Bsh=(\Id+K)/2,\qquad
 (\Id-K)^{-1}=\tfrac12(\Id-\Bsh)^{-1}
              =\tfrac12\sum_{j\ge0}\Bsh^j
 \quad\text{when }\|\Bsh\|<1 .
\]
The Schur updates still use $K$. We use $\Bsh$ to bound their inverses and show that eliminating a block preserves a contraction margin. Each completed stage consumes a summable fraction of the initial margin. The row estimate in Proposition~\ref{s7:prop:row} is where an operator-norm bound alone would be insufficient. Section~\ref{s7:sec:table} gives the correspondence with the original sweep.

Notation is that of~\cite[\S\S2,4]{OAI2026AC} and Section~\ref{s6:sec:conv}: $\delta=.01$, $\kappa=.005\delta$,
$\beta=.42\delta$, $\nu=10^{-5}\delta/3$, $H_*=t^{1+\delta}$, $u=t^3$, $\theta\in[1/4,5/8]$ the reserve fraction,
$w=1-\theta$, port weights $k_{\rm bit}=w^{1/4}$, $k_{\rm res}=\theta^{1/4}$. Equation numbers~(5), (7), (27)--(32),
(36), (40)--(43), (67)--(72), (132), (133), (144), (150)--(154) refer to~\cite{OAI2026AC}.

\subsection{Matrix lemmas}\label{s7:sec:matrix}

\begin{lemma}[Ward norm bound; Proved]\label{s7:lem:ward}
Let $F\ge0$ entrywise and symmetric, $p>0$, and $Fp=q$. Then $\|F\|\le\max_iq_i/p_i$. If $|K_{ij}|=F_{ij}$, then
$\|K\|\le\|F\|$.
\end{lemma}

\begin{proof}
For vectors $x,y$, using $|x_i||y_j|\le\frac12(\frac{p_j}{p_i}|x_i|^2+\frac{p_i}{p_j}|y_j|^2)$ and the symmetry of
$F$, $\sum_{ij}F_{ij}|x_i||y_j|\le\frac12\sum_i|x_i|^2\frac{(Fp)_i}{p_i}+\frac12\sum_j|y_j|^2\frac{(Fp)_j}{p_j}\le
\max_i\frac{q_i}{p_i}\cdot\frac{\|x\|^2+\|y\|^2}2$. Take unit vectors. Finally
$|\langle x,Ky\rangle|\le\sum_{ij}F_{ij}|x_i||y_j|$.
\end{proof}

By the Ward identity~(5) and its port version~\cite[Lemma~4.1]{OAI2026AC}, $Fp=q$ at every state and prestate of
the construction. Hence $\|K\|\le1$ at every stage boundary, where $q=p$, and $\|K\|\le1+Ct^\beta$ at every sweep
prestate, where $q=p+O(t^\beta)$~\cite[eq.~(43)]{OAI2026AC}.

For a square matrix $M$ indexed by $R\sqcup\mathcal E$ with $M_{\mathcal E\mathcal E}$ invertible,
$\schur_{\mathcal E}M=M_{RR}-M_{R\mathcal E}M_{\mathcal E\mathcal E}^{-1}M_{\mathcal ER}$, as in~\cite[\S2.3]{OAI2026AC}.

\begin{lemma}[Schur algebra; Proved]\label{s7:lem:schur}
\begin{enumerate}
\item[(a)] $\schur_{\mathcal E}(cM)=c\,\schur_{\mathcal E}M$ for $c\ne0$.
\item[(b)] If $\mathcal E=\mathcal E_1\sqcup\mathcal E_2$ and the displayed inverses exist,
$\schur_{\mathcal E}M=\schur_{\mathcal E_2}(\schur_{\mathcal E_1}M)$.
\item[(c)] If $Z$ is supported on $R\times R$, then $\schur_{\mathcal E}(M+Z)=\schur_{\mathcal E}M+Z_{RR}$.
\item[(d)] If $\|C\|\le\rho<1$, then $\Id-C_{\mathcal E\mathcal E}$ is invertible and
$\widehat C:=\Id-\schur_{\mathcal E}(\Id-C)=C_{RR}+C_{R\mathcal E}(\Id-C_{\mathcal E\mathcal E})^{-1}C_{\mathcal ER}$
satisfies $\|\widehat C\|\le\rho$.
\item[(e)] $\|M_{RR}\|\le\|M\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (c) are immediate from the definition, since $Z$ does not enter $M_{R\mathcal E}$, $M_{\mathcal E\mathcal E}$,
$M_{\mathcal ER}$. (b) For $v$ on $R$, $(\schur_{\mathcal E}M)v=(Mu)_R$, where $u_R=v$ and $u_{\mathcal E}$ is the
unique solution of $(Mu)_{\mathcal E}=0$. Applying this characterization to $\schur_{\mathcal E_1}M$ on
$R\sqcup\mathcal E_2$, and then to its Schur complement over $\mathcal E_2$, produces a vector $u$ with $u_R=v$ and
$(Mu)_{\mathcal E_1}=(Mu)_{\mathcal E_2}=0$; by uniqueness it is the vector for $\mathcal E$, so both sides send $v$
to $(Mu)_R$. (d) $\|C_{\mathcal
E\mathcal E}\|\le\rho<1$. For $v$ on $R$ put $u_R=v$, $u_{\mathcal E}=(\Id-C_{\mathcal E\mathcal E})^{-1}C_{\mathcal
ER}v$. Then $(Cu)_{\mathcal E}=u_{\mathcal E}$ and $(Cu)_R=\widehat Cv$, so
$\|u_{\mathcal E}\|^2+\|\widehat Cv\|^2=\|Cu\|^2\le\rho^2(\|u_{\mathcal E}\|^2+\|v\|^2)$ and $\|\widehat Cv\|\le\rho\|v\|$.
The formula for $\widehat C$ is the definition of $\schur_{\mathcal E}(\Id-C)$ expanded. (e) $M_{RR}$ is a
compression of $M$.
\end{proof}

Part~(d) is the Schur contraction argument of~\cite[after eq.~(41)]{OAI2026AC}.

\begin{lemma}[Duplication; Proved]\label{s7:lem:dup}
Let $U_{xi}=k_x^2\mathbf1_{\{x\text{ above }i\}}$ on the initial ports of a sweep. Then $U^\top U=\Id$,
$K_0=UK^{\rm phys}U^\top$, and
\[
 \Bsh_0=U\Bsh^{\rm phys}U^\top+\tfrac12(\Id-UU^\top),\qquad \|\Bsh_0\|\le\max(\|\Bsh^{\rm phys}\|,\tfrac12).
\]
\end{lemma}

\begin{proof}
$(U^\top U)_{ij}=\delta_{ij}\sum_{x\text{ above }i}k_x^4=\delta_{ij}(w+\theta)=\delta_{ij}$. By the
definitions~\cite[eq.~(28)]{OAI2026AC}, $K_{0,xy}=t\,k_x^2k_y^2(g^{\rm phys}_{ij})^2=k_x^2k_y^2K^{\rm phys}_{ij}$ for
$x$ above $i$, $y$ above $j$. Hence $\frac12(\Id+K_0)=\frac12(UU^\top+(\Id-UU^\top)+UK^{\rm phys}U^\top)$. For
$z=Uy+w$ with $U^\top w=0$, $\Bsh_0z=U\Bsh^{\rm phys}y+w/2$ and $\|\Bsh_0z\|^2=\|\Bsh^{\rm phys}y\|^2+\|w\|^2/4\le
\max(\|\Bsh^{\rm phys}\|,\frac12)^2\|z\|^2$.
\end{proof}

This is kernel-checked as \texttt{shifted\_\allowbreak{}duplicate\_\allowbreak{}apply} and \texttt{shifted\_\allowbreak{}duplicate\_\allowbreak{}norm\_\allowbreak{}le}.
In~\cite[Lemma~4.1]{OAI2026AC} the corresponding statement is ``the operator norm of $K$ is unchanged''.

\subsection{The exact padded Schur identity and transport through a sweep}\label{s7:sec:transport}

\begin{proposition}[Shifted cumulative identity; Proved, importing~{\cite[Lemma~4.2]{OAI2026AC}}]
\label{s7:prop:transport}
At every numerical prefix of a sweep, with $E_{\rm del}$ the deleted bit ports and $J_x$ the Schur errors
of~\cite[Lemma~4.2, eq.~(36)]{OAI2026AC} padded by zero,
\[
 \Id-K_{\rm cur}=\schur_{E_{\rm del}}\Bigl(\Id-K_0-\sum_xJ_x\Bigr),\qquad
 \Id-\Bsh_{\rm cur}=\schur_{E_{\rm del}}\Bigl(\Id-\Bsh_0-\tfrac12\sum_xJ_x\Bigr).
\]
Consequently, if $\|\Bsh_0\|+\frac12\|\sum_xJ_x\|\le\rho<1$, then $\|\Bsh_{\rm cur}\|\le\rho$, and every scalar pivot
$1-K_{xx}=2(1-\Bsh_{xx})$ met along the way is nonzero. Under the global cap~\cite[eq.~(41)]{OAI2026AC},
$\|\Bsh_{\rm cur}\|\le\max(\|\Bsh^{\rm phys}\|,\frac12)+\frac12t^{.10\delta}$.
\end{proposition}

\begin{proof}
The single-deletion identity~\cite[eq.~(36)]{OAI2026AC} is $\Id-K'=\schur_{\{x\}}(\Id-K)-J_x$ on the remaining ports.
Assume $\Id-K_{\rm cur}=\schur_{\mathcal E}(M)$ with $M=\Id-K_0-\sum_{y\in\mathcal E}J_y$. Deleting $x$, by
Lemma~\ref{s7:lem:schur}(b),(c),
\[
 \Id-K_{\rm new}=\schur_{\{x\}}\schur_{\mathcal E}(M)-J_x=\schur_{\mathcal E\cup\{x\}}(M)-J_x
 =\schur_{\mathcal E\cup\{x\}}(M-J_x),
\]
because the padded $J_x$ is supported on the survivors. Induction from $\mathcal E=\emptyset$ gives the first
identity, which is~\cite[eq.~(40)]{OAI2026AC}. Multiply by $\frac12$ and use Lemma~\ref{s7:lem:schur}(a): since
$\frac12(\Id-K_0)=\Id-\Bsh_0$, the second identity follows. Apply Lemma~\ref{s7:lem:schur}(d) with
$C=\Bsh_0+\frac12\sum J_x$; the same lemma at each intermediate prefix shows $|\Bsh_{xx}|\le\rho<1$, so the scalar
pivots are nonzero. The last claim combines Lemma~\ref{s7:lem:dup} with $\|\sum J_x\|\le t^{.10\delta}$.
\end{proof}

\begin{proposition}[Reserve normalization; Proved, re-derived from~{\cite[Lemma~4.1]{OAI2026AC}}]
\label{s7:prop:reserve}
At a stage start ($q^{\rm phys}=p^{\rm phys}=p$), for potentials $f$ and neutral charges $y$ on the initial ports,
with $\bar f_i=\sum_{x\text{ above }i}k_x^4f_x$ and $(y_\Sigma)_i=\sum_{x\text{ above }i}y_x$:
\begin{align}
 D_0(f)&=D^{\rm phys}(\bar f)+\sum_ip_i^2\sum_{x\text{ above }i}k_x^4|f_x-\bar f_i|^2,\label{s7:eq:D0}\\
 X_0(y)&=X^{\rm phys}(y_\Sigma)+\sum_x\frac{|y_x|^2}{k_x^4p_i^2}-\sum_i\frac{|(y_\Sigma)_i|^2}{p_i^2},
 \label{s7:eq:X0}\\
 \theta X_0(y_{\rm res})&=\theta X^{\rm phys}(y)+(1-\theta)\sum_i\frac{|y_i|^2}{p_i^2}.\label{s7:eq:res}
\end{align}
When every bit port has been deleted,
\begin{equation}\label{s7:eq:endpoint}
 \begin{gathered}
 h_{\rm cur}=\sqrt{\theta t}\,g^{\rm phys,new},\qquad K_{\rm cur}=K^{\rm phys,new},\qquad
 \Bsh_{\rm cur}=\Bsh^{\rm phys,new},\\
 p_{\rm cur}=\sqrt\theta\,p,\qquad D_{\rm cur}=\theta D^{\rm phys,new},\qquad
 X^{\rm phys,new}(y)=\theta X_{\rm cur}(y_{\rm res}),
 \end{gathered}
\end{equation}
where the new physical state is taken at the scale $t'=\theta t$ with the frozen $r$.
\end{proposition}

\begin{proof}
By~\cite[eq.~(28)]{OAI2026AC}, $p_x=k_x^2p_i$, $q_x=k_x^2q_i$ and $F_{0,xy}=k_x^2k_y^2F^{\rm phys}_{ij}$. Hence
$D_0(f)=\sum_ip_iq_i\sum_xk_x^4|f_x|^2-\sum_{ij}p_ip_jF_{ij}\overline{\bar f_i}\bar f_j$, while
$D^{\rm phys}(\bar f)=\sum_ip_iq_i|\bar f_i|^2-\sum_{ij}p_ip_jF_{ij}\overline{\bar f_i}\bar f_j$. Since
$\sum_xk_x^4=1$, $\sum_xk_x^4|f_x|^2-|\bar f_i|^2=\sum_xk_x^4|f_x-\bar f_i|^2$; with $q=p$ this is~\eqref{s7:eq:D0},
and it shows $\ker D_0=\C\mathbf1$. For~\eqref{s7:eq:X0} use $X_0(y)=\sup_f\{2\Rea\langle y,f\rangle-D_0(f)\}$ and
write $f_x=\bar f_i+\phi_x$ with $\sum_xk_x^4\phi_x=0$ above each $i$; then $\langle y,f\rangle=\langle
y_\Sigma,\bar f\rangle+\sum_xy_x\phi_x$ and the supremum splits. The $\bar f$ part is $X^{\rm phys}(y_\Sigma)$. Above
a site $i$, with $\psi_x=k_x^2\phi_x$ and $Y_x=y_x/k_x^2$, maximize $2\Rea\langle Y,\psi\rangle-p_i^2\|\psi\|^2$ over
$\psi\perp\kappa=(k_x^2)_x$: the value is $p_i^{-2}\|\Pi_{\kappa^\perp}Y\|^2=p_i^{-2}(\sum_x|y_x|^2/k_x^4-
|(y_\Sigma)_i|^2/\|\kappa\|^2)$ with $\|\kappa\|^2=\sum_xk_x^4=1$. For~\eqref{s7:eq:res}, $y_{\rm res}$ has
$(y_\Sigma)_i=y_i$ and $\sum_x|y_x|^2/k_x^4=|y_i|^2/\theta$; substitute into~\eqref{s7:eq:X0} and multiply by
$\theta$. At the endpoint every site has one port, the reserve, and the prefix
matrix~\cite[eq.~(27)]{OAI2026AC} is $g^{\rm phys,new}=(M_{\rm cur}-\theta t\diag r)^{-1}$; by~(28),
$g_{\rm cur}=k_{\rm res}^2g^{\rm phys,new}=\sqrt\theta g^{\rm phys,new}$, so $h_{\rm cur}=\sqrt t\,g_{\rm cur}=
\sqrt{t'}g^{\rm phys,new}=h^{\rm phys,new}$. This gives $K$, $F$ and $\Bsh$. Also $p_{\rm cur}=\sqrt\theta p$,
$q_{\rm cur}=\sqrt\theta q^{\rm phys,new}$, so $D_{\rm cur}=\theta D^{\rm phys,new}$ and $X_{\rm cur}=\theta^{-1}
X^{\rm phys,new}$ on neutral charges.
\end{proof}

\subsection{The absolute row bound through the shifted matrix}\label{s7:sec:row}

\begin{proposition}[Absolute row bound; Proved, replacing~{\cite[Lemma~5.2]{OAI2026AC}}]\label{s7:prop:row}
For an active inverse or its port representation as in~\cite[Lemma~5.1]{OAI2026AC}, assume the metric
input~\cite[eq.~(67)]{OAI2026AC}, $c_p\le p\le C_p$, $\|\Bsh\|\le\rho_0<1$, and
\[
 Fp=q,\qquad q_i=p_i+O(t^\beta),\qquad\beta>0 .
\]
Then $P=(\Id-K)^{-1}$ exists and, for $t$ below a threshold depending on $\rho_0,c_p,C_p$ and the constants
of~\cite[Lemma~5.1]{OAI2026AC},
\[
 \|P\|_{\infty\to\infty}\le C\log(1/t),\qquad |P_{ij}|\le\frac{e^{-u\distT(i,j)}}{1-\rho_0},\qquad u=t^3,
\]
with $C$ depending only on $\rho_0$, $C_p/c_p$ and the constants of~\cite[Lemma~5.1]{OAI2026AC}.
\end{proposition}

\begin{proof}
Existence: $\Id-K=2(\Id-\Bsh)$ and $\|\Bsh\|<1$. Put $\rho'=(1+\rho_0)/2$. Let $Q$ be multiplication by
$e^{u\distT(z,i)}$ for a centre $z$. Since $QIQ^{-1}=\Id$, $Q\Bsh Q^{-1}-\Bsh=\frac12(QKQ^{-1}-K)$. The proof
of~\cite[Lemma~5.2]{OAI2026AC} bounds every row and column sum of $QKQ^{-1}-K$ by $\sup_i\sum_jF_{ij}(e^{u\distT(i,j)}
-1)=O(t)$, uniformly in $z$, using only the Ward row bound $\sum_jF_{ij}\le C$ and the decay
of~\cite[Lemma~5.1]{OAI2026AC}; it does not use any bound on $\|K\|$. Hence $\|Q\Bsh Q^{-1}\|\le\rho_0+Ct\le\rho'$ for
small $t$, so $|(\Bsh^j)_{ik}|\le\|Q\Bsh^jQ^{-1}\|e^{-u\distT(i,k)}\le\rho'^je^{-u\distT(i,k)}$ (take $z=k$). Summing,
$|P_{ik}|\le\frac12\sum_j\rho'^je^{-u\distT(i,k)}=e^{-u\distT(i,k)}/(1-\rho_0)$.

For the row sums, $|\Bsh_{ik}|=\frac12|\delta_{ik}+K_{ik}|\le\frac12(\delta_{ik}+F_{ik})$, so entrywise
$|\Bsh^j|\le((\Id+F)/2)^j$, and $((\Id+F)/2)p=(p+q)/2\le(1+Ct^\beta)p$. Hence $\sum_k|(\Bsh^j)_{ik}|\le
(C_p/c_p)(1+Ct^\beta)^j\le2C_p/c_p$ for $j\le k_0=\lceil C_1\log(1/t)\rceil$ and small $t$. For $j>k_0$ use the
entrywise bound and $\sum_ke^{-u\distT(i,k)}\le Cu^{-3}=Ct^{-9}$ (two ports per site at most, shells embedded in
$\Z^3$ as in~\cite[Lemma~5.2]{OAI2026AC}). With $C_1=9/\log(1/\rho')$, $\sum_{j>k_0}\rho'^jCt^{-9}\le C/(1-\rho')$.
Thus $\|P\|_{\infty\to\infty}\le\frac12(2(C_p/c_p)(k_0+1)+C/(1-\rho'))\le C\log(1/t)$.
\end{proof}

\emph{No circularity.} The hypothesis $q=p+O(t^\beta)$ is obtained before any row bound: $P$ exists by
$\|\Bsh\|<1$, so the transformed lag $\widetilde U=P(g_{\rm diag}-r)$ of~\cite[\S4.3]{OAI2026AC} is defined, its cap
$\|\widetilde U\|_\infty\le t^\beta$~\cite[eq.~(42)]{OAI2026AC} is a trial test, and $g_{\rm diag}-r=(\Id-K)\widetilde
U$ with $|K_{ij}|=F_{ij}$ gives $|g_{ii}-r_i|\le t^\beta(1+q_i/\min p)$, then $q=p+O(t^\beta)$, by the argument
of~\cite[Lemma~4.3]{OAI2026AC}, which uses only Ward.

\subsection{Prospective update, ordinary sweep, clearing assembly, reset}\label{s7:sec:steps}

Fix the constants of Theorem~\ref{s6:thm:init} and put
\[
 \rho_*=\frac{1+\rho_J}2,\qquad\rho_0=\frac{3+\rho_J}4,\qquad\rho_1=\frac{7+\rho_J}8 .
\]
Since $\rho_J\ge2^{-1/2}>1/2$, all three exceed $1/2$, and $\rho_J<\rho_*<\rho_0<\rho_1<1$.

\begin{proposition}[Prospective update; Proved, replacing the cap clauses of~{\cite[Lemma~5.3]{OAI2026AC}}]
\label{s7:prop:prospective}
Assume the hypotheses of~\cite[Lemma~5.3]{OAI2026AC} with the boundary cap $\|K^{\rm phys}\|\le1/3$ replaced by
$\|\Bsh^{\rm phys}\|\le\rho_*$. Then at the prestate $\|\Bsh\|\le\rho_*+\frac12t^{.10\delta}\le\rho_0$. If one
bit-port update has $\|J_x\|\le\varepsilon_J$ with $\varepsilon_J\le(\rho_1-\rho_0)\cdot2$, the poststate satisfies
$\|\Bsh'\|\le\rho_0+\varepsilon_J/2\le\rho_1$, so $\Id-K'$ is invertible with $\|(\Id-K')^{-1}\|\le(2(1-\rho_1))^{-1}$,
and Proposition~\ref{s7:prop:row} applies to the poststate with $\rho_0$ replaced by $\rho_1$. All other conclusions
of~\cite[Lemma~5.3]{OAI2026AC} hold with the same proofs, using Proposition~\ref{s7:prop:row} in place
of~\cite[Lemma~5.2]{OAI2026AC}.
\end{proposition}

\begin{proof}
The prestate bound is Proposition~\ref{s7:prop:transport}. The exact next-step identity
$\Id-K'=\schur_{\{x\}}(\Id-K)-J_x$ becomes, after multiplication by $\frac12$, $\Id-\Bsh'=\schur_{\{x\}}(\Id-\Bsh)-
\frac12J_x$, i.e.\ $\Bsh'=\widehat\Bsh+\frac12J_x$ with $\|\widehat\Bsh\|\le\|\Bsh\|$ by Lemma~\ref{s7:lem:schur}(d).
The remaining assertions of~\cite[Lemma~5.3]{OAI2026AC} (diagonal change, row norms, tail
bounds~\cite[eqs.~(71)--(72)]{OAI2026AC}) do not use the cap except through the existence of $P'$ and its entrywise
decay, which Proposition~\ref{s7:prop:row} supplies.
\end{proof}

In the Gaussian construction $\varepsilon_J=C\Gamma t^{\delta/4}=o(1)$ by Lemma~\ref{g4:lem-prospective}, so the
hypothesis holds for small $t$.

\begin{proposition}[Ordinary sweep; Proved, replacing the $K$ line of~{\cite[Proposition~5.8]{OAI2026AC}}]
\label{s7:prop:sweep}
Under the hypotheses of~\cite[Proposition~5.8]{OAI2026AC}, with $\|K_{\rm old}\|\le1/3$ replaced by
$\|\Bsh_{\rm old}\|\le\rho_*$, every completed sweep satisfies
$\|\Bsh_{\rm new}\|\le\max(\|\Bsh_{\rm old}\|,\frac12)+\frac12t^{.10\delta}$, and all other endpoint bounds
of~\cite[Proposition~5.8]{OAI2026AC} hold.
\end{proposition}

\begin{proof}
A completed sweep satisfies the global cap~\cite[eq.~(41)]{OAI2026AC} at its endpoint. By
Proposition~\ref{s7:prop:transport} and~\eqref{s7:eq:endpoint}, $\Bsh_{\rm new}=\Bsh_{\rm cur}$ has the stated norm.
The other endpoint bounds are proved in~\cite[\S5]{OAI2026AC} from the accepted budgets, the exact identities and
the inverse-row input, supplied here by Propositions~\ref{s7:prop:row} and~\ref{s7:prop:prospective}.
\end{proof}

\begin{proposition}[Committed clearing assembly; Proved, replacing~{\cite[eq.~(132)]{OAI2026AC}}]
\label{s7:prop:assembly}
In the setting of~\cite[Proposition~7.3]{OAI2026AC}, every committed prefix $0\le k\le k_{\max}$ satisfies
$\|\Bsh^{(k)}\|\le\|\Bsh^{(0)}\|+\frac12(Ct^{.125\delta-3\nu}+\varepsilon_t)\le\|\Bsh^{(0)}\|+\frac12t^{.10\delta}$.
\end{proposition}

\begin{proof}
The proof of~\cite[Proposition~7.3]{OAI2026AC} gives the exact telescoping identity
$K^{(k)}=K^{(0)}|_{A_k\times A_k}+\sum_{a\le k}\Delta K^{(a)}|_{A_k\times A_k}$ and bounds the row and column sums of
$\sum_a\Delta K^{(a)}|_{A_k\times A_k}$ by $Ct^{.125\delta-3\nu}+\varepsilon_t$ without any input on $\|K\|$ (it uses
the committed row bound~\cite[eq.~(144)]{OAI2026AC}, Cauchy--Schwarz and overlap counting). Since the restriction of
$\Id$ to $A_k$ is the identity, $\Bsh^{(k)}=(\Bsh^{(0)})_{A_kA_k}+\frac12\sum_a\Delta K^{(a)}|_{A_k\times A_k}$, and
Lemma~\ref{s7:lem:schur}(e) gives the claim. Clearing trials assert no bound on $K$ at provisional heat prefixes
(\cite[\S6]{OAI2026AC} and~\cite[Proposition~7.5]{OAI2026AC}), so no cap is needed there.
\end{proof}

\begin{proposition}[Diagonal reset; Proved, replacing the cap clauses of~{\cite[Proposition~7.4]{OAI2026AC}}]
\label{s7:prop:reset}
In~\cite[Proposition~7.4]{OAI2026AC} replace the hypothesis $\|K\|<\frac12$ by $\|\Bsh\|\le\rho_1$, keeping
$\|(\Id-K)^{-1}\|_{\infty\to\infty}\le C\log(1/t)$. Then all conclusions hold, and $\|\Bsh'-\Bsh\|\le C\|\zeta\|_\infty/2
\le Ct^{.35\delta}$.
\end{proposition}

\begin{proof}
In the proof of~\cite[Proposition~7.4]{OAI2026AC} the cap enters only to define $P=(\Id-K)^{-1}$ in the reset equation
$z=P(e'+\mathcal R(z))$; the contraction estimate uses $\|P\|_{\infty\to\infty}\le C\log(1/t)$ and the Taylor
bound~\cite[eq.~(152)]{OAI2026AC}, whose expansion is in the diagonal increment $z$ and uses only $\|g\|\le C/t$ and
the Ward row norms. The bounds~\cite[eqs.~(150)--(151)]{OAI2026AC} use the same inputs. $P$ exists because
$\|\Bsh\|<1$, and $\|K'-K\|\le C\|\zeta\|_\infty$ gives the last claim.
\end{proof}

\subsection{The stage induction}\label{s7:sec:induction}

\begin{lemma}[Scale sums; Proved]\label{s7:lem:sums}
For $c>0$ and every $m\ge4n_0$, $\sum_{n=n_0}^mt_n^c\le2^c4^{-cn_0}/(1-4^{-c})$.
\end{lemma}

\begin{proof}
$\sigma^2\le4^{-n_0}$ gives $s_n\le4^{-n}$ and $\eta\le4^{-m}\le4^{-n}$, so $t_n\le2\cdot4^{-n}$; sum the geometric
series.
\end{proof}

\begin{proposition}[Uniform stage bounds with the shifted cap; Proved mod~{\cite[\S\S4--7]{OAI2026AC}} and
Sections~3--4]\label{s7:prop:induction}
Fix $J$, the constants of Theorem~\ref{s6:thm:init}, and the Gaussian cutoff exponents of Section~3. For $n_0$
sufficiently large, uniformly in $m\ge4n_0$ and $E\in J_1$, along every finite history produced by the ordinary-sweep
and clearing rules with failed trials rolled back, every assertion of~\cite[Proposition~7.5]{OAI2026AC} holds with
the clause $\|K\|\le1/3$ replaced by
\[
 \|\Bsh\|\le\rho_*\quad\text{and}\quad\|K\|\le1\qquad\text{at every completed stage start,}
\]
and with $\|\Bsh\|\le\rho_0$ at every committed sweep or clearing prestate and $\|\Bsh\|\le\rho_1$ at every
prospective poststate.
\end{proposition}

\begin{proof}
At the first stage Theorem~\ref{s6:thm:init} gives $\|\Bsh\|\le\rho_J$ and all other initial assertions
of~\cite[Proposition~7.5]{OAI2026AC} (with $C_0$ chosen at least the initial constant, then large as in its proof).
Suppose stage $n$ starts with $\|\Bsh\|\le b_n$, where $b_n=\rho_J+\sum_{n_0\le k<n}e_k$ and
$e_k=2t_k^{.10\delta}$. By Lemma~\ref{s7:lem:sums}, $\sum_ke_k\le C4^{-.10\delta n_0}\le(1-\rho_J)/4$ for large $n_0$,
so $\frac12<\rho_J\le b_n\le\rho_*-\frac{1-\rho_J}4$. Within the stage: the sweep prestates satisfy
$\|\Bsh\|\le b_n+\frac12t_n^{.10\delta}\le\rho_0$ (Proposition~\ref{s7:prop:transport}); prospective poststates
satisfy $\|\Bsh\|\le\rho_1$ (Proposition~\ref{s7:prop:prospective}); the completed sweep has
$\|\Bsh\|\le b_n+\frac12t_n^{.10\delta}$ (Proposition~\ref{s7:prop:sweep}); each committed clearing prefix adds at
most $\frac12t_n^{.10\delta}$ in total (Proposition~\ref{s7:prop:assembly}); the endpoint thus has
$\|\Bsh\|\le b_n+t_n^{.10\delta}\le\rho_0$, so Proposition~\ref{s7:prop:row} (with its lag
hypothesis~\cite[eq.~(133)]{OAI2026AC} and the terminal metric) gives the row bound, and
Proposition~\ref{s7:prop:reset} restores $g_{ii}=r_i$ at a cost $Ct_n^{.35\delta}\le\frac12t_n^{.10\delta}$
in~$\|\Bsh\|$ for large $n_0$. Hence stage $n+1$ starts with $\|\Bsh\|\le b_n+e_n=b_{n+1}\le\rho_*$, and $\|K\|\le1$
there by Lemma~\ref{s7:lem:ward}, since $q=p$. The other assertions are proved as in~\cite[Proposition~7.5]{OAI2026AC}:
the comparison constants, the sharp coefficient $1+t^\kappa$ (through~\eqref{s7:eq:res}), the fourth-row bound, the
active count and the terminal metric are transported there without any use of the cap other than the items
replaced above, and the law-dependent inputs are those of Sections~3--4. The order of constants is: $J$ and $\mu$;
the constants of Theorem~\ref{s6:thm:init}; the enlarged ranges of~\cite[Proposition~7.5]{OAI2026AC} and
$\rho_*,\rho_0,\rho_1$; the constant $C_1$ of Proposition~\ref{s7:prop:row}; the Gaussian cutoff exponents; and last
$n_0$ (equivalently $\sigma_0(J)$). No constant depends on $m$, $E\in J_1$ or the history.
\end{proof}

\subsection{Every use of the cap in~\texorpdfstring{\cite{OAI2026AC}}{[OAI]}}\label{s7:sec:table}

The following list is exhaustive for the September~23, 2026 edition of~\cite{OAI2026AC} (all occurrences of a norm
bound on $K$ or of an inverse of $\Id-K$ in its source; file and line refer to the build directory of that edition).
\begin{center}
\small
\begin{tabular}{p{0.30\textwidth}p{0.30\textwidth}p{0.32\textwidth}}
\toprule
Location in~\cite{OAI2026AC} & Use & Replacement here \\
\midrule
\S2.3 (02-state:317) & $\Id-K$ invertible if $\|K\|<1$ (motivation) & $\Id-K=2(\Id-\Bsh)$ \\
\S2.4 (02-state:348) & stage invariant $\|K\|\le1/3$ & $\|\Bsh\|\le\rho_*$, $\|K\|\le1$ (Prop.~\ref{s7:prop:induction}) \\
Prop.~3.6 & $\|K\|\le1/10$ at start & $\|\Bsh\|\le\rho_J$ (Thm.~\ref{s6:thm:init}) \\
Lemma~4.1 (04-sweep:94) & norm of $K$ unchanged by duplication & Lemma~\ref{s7:lem:dup} \\
after eq.~(41) (04-sweep:308--321) & Schur transport of the cap & Prop.~\ref{s7:prop:transport} \\
Lemma~4.4 (04-sweep:512) & ``$\|K\|$ is bounded'' & Lemma~\ref{s7:lem:ward}: $\|K\|\le1+Ct^\beta$ \\
\S4.3, Lemma~4.6, Prop.~4.8 (04-sweep:328, 772, 806, 863--884, 1175) & $P$ exists; pivot $a_x\ne0$ and
$(\schur_{\{x\}}(\Id-K))^{-1}=P_{R_xR_x}$; $L_P\le C\log(1/t)$ & $\|\Bsh\|<1$ (Prop.~\ref{s7:prop:transport});
Prop.~\ref{s7:prop:row} \\
Lemma~5.2 (05:95) & hypothesis $\|K\|\le\rho_0<1$ & Prop.~\ref{s7:prop:row} \\
Lemma~5.3 (05:159--216) & $\|K\|\le\rho_0$, $\|K'\|\le\rho_1$ & Prop.~\ref{s7:prop:prospective} \\
\S5.3 (05:325, 465, 492) & standing cap; row input; $\Id-K'$ margin & Props.~\ref{s7:prop:row}, \ref{s7:prop:prospective} \\
Prop.~5.8 (05:980, 1003) & $\|K_{\rm new}\|\le\|K_{\rm old}\|+t^{.10\delta}$ & Prop.~\ref{s7:prop:sweep} \\
\S6 (06:194, 314, 772) & none (no bound at provisional prefixes) & none needed \\
Prop.~7.3, eq.~(132) (07:357, 610--629) & $K$ output of assembly & Prop.~\ref{s7:prop:assembly} \\
Prop.~7.4 (07:814--815, 826, 894--897) & $\|K\|<1/2$; $\|K'-K\|\le C\rho$ & Prop.~\ref{s7:prop:reset} \\
Prop.~7.5 (07:948--1060) & induction of $\|K\|\le1/3$ & Prop.~\ref{s7:prop:induction} \\
\S8 (08:367) & invariants from the induction & via Prop.~\ref{s7:prop:induction} \\
\S9 & none & none needed \\
\bottomrule
\end{tabular}
\end{center}
{\sloppy In the Lean formalization~\cite{XuAndersonAC2026} the cap enters at \texttt{AndersonAC.\allowbreak{}S78.\allowbreak{}StageBounds} (clause~3),
\texttt{AndersonAC.\allowbreak{}AgentS78.\allowbreak{}Kn\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}stageBounds}, \texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}prestate\_\allowbreak{}of\_\allowbreak{}prefix\_\allowbreak{}proof}
(hypothesis $\|K_0\|\le1/3$ and $\|K_0+J\|\le1/3+\varepsilon$), \texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}schur\_\allowbreak{}contraction\_\allowbreak{}proof},
\texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}inverse\_\allowbreak{}row\_\allowbreak{}proof} (hypothesis $\|K\|\le\rho<1$), the reset files
(\texttt{reset\_\allowbreak{}linear\_\allowbreak{}inverse}, \texttt{AndersonAC.\allowbreak{}Blueprint.\allowbreak{}Packages.\allowbreak{}reset}) and \texttt{stage\_\allowbreak{}end\_\allowbreak{}resetA}. Each
is replaced by the corresponding statement above with $\Bsh$ in place of $K$; the matrix steps are the kernel-checked
lemmas cited after Lemmas~\ref{s7:lem:schur} and~\ref{s7:lem:dup}.\par}

\subsection{Proof of Proposition~\ref{s2:prop:certificate}}\label{s7:sec:cert}

At the end of a successful sweep the active inverse must be identified with a block of the resolvent of the original Gaussian torus. We give that identification here. The probability estimate is Proposition~\ref{g5:prop-certificate}.

\begin{proof}[Proof of Proposition~\ref{s2:prop:certificate}; Proved mod Sections~3--5]
Fix $J$ and the constants of Theorem~\ref{s6:thm:init} and Proposition~\ref{s7:prop:induction}; let $E\in J$
(so $E\in J_1$). Theorem~\ref{s6:thm:init} supplies the initial state at $t=t_{n_0}$, and
Proposition~\ref{s7:prop:induction} the committed-state invariants along every finite history. Section~3 supplies the
conditional law of every queried increment (Gaussian freshness under predictable sampling) and the stopped comparison
with the surrogate; Section~4 supplies the conditional failure bounds $\exp(-t^{-c})$ for tile trials and eligible
clearings, uniformly over retained histories, and almost-sure termination of retries before the cutoff; Section~5
supplies the pending-site counting, so that with probability $1-o_m(1)$ the clearing cutoff finds no pending site and
every later sweep, including the final residual sweep, succeeds, uniformly in $E\in J$ once $n_0$ is large.

On that event every terminal site carries its true potential $\sigma Z_i$, and the final residual sweep installs the
true value at every remaining active site (Section~4, final residual sweep), so the final active inverse is
$g=(M-\eta\diag r)^{-1}$ with $M$ the Schur complement of the true $H_{\sigma,m}-E$ over the terminal set $T$. The
terminal block is invertible almost surely (Section~3, generic invertibility), and $M-\eta\diag r$ has negative
definite imaginary part, so $H_{\sigma,m}-E-\eta\diag_A r$ is invertible and its $AA$ block of the inverse is $g$. By
Proposition~\ref{s7:prop:induction}, $|A|\ge N/2$, $|r_i|\le B_\Theta$ and $p_-\le\im r_i\le p_+$ for constants
depending only on $J$; the endpoint lag bound of the final sweep, $\sup_i|g_{ii}-r_i|\le Ct_m^\beta$
(Proposition~\ref{s7:prop:sweep}), gives $\im g_{ii}\ge p_--Ct_m^\beta\ge p_-/2=:q_*$. Hence
$\sigma Z\in\mathcal S_{m,E}(\Theta)$ with $\Theta=(B_\Theta,p_-,p_+,q_*)$ on an event of probability $1-o_m(1)$ in
the enlarged space. The true potential has its product law as the marginal of the enlarged space, so
$\Prob(\sigma Z\in\mathcal S_{m,E}(\Theta))\ge1/2$ for all $m\ge m_0(\sigma,E)$.
\end{proof}

\section{From the certificate to absolutely continuous spectrum}\label{s8:sec:readout}

The certificate gives a lower bound for a resolvent with site-dependent damping on a randomly selected set. The spectral density, however, is determined by $G(x,x;E+i\eta)$ with the same $\eta$ at every site. We first remove a short spectral interval around $E$ and control the rank of the discarded subspace by averaging over one potential at a time. After passage to infinite volume, this gives a positive probability of positive boundary density at the origin for almost every energy.

There are two steps from this conclusion to purity. Rank-one changes spread positivity to every site. Conditioning on all variables except the potential at the site under consideration then makes the exceptional set of energies independent of that last potential. Spectral averaging removes its possible singular mass. We follow the spectral argument of~\cite[\S9]{OAI2026AC} on the domain of the unbounded Gaussian operator.

Throughout, $\rho_\sigma(t)=(2\pi\sigma^2)^{-1/2}e^{-t^2/(2\sigma^2)}$ denotes the density of the true diagonal
value $\sigma Z_x$, and $\|\rho_\sigma\|_\infty=(2\pi)^{-1/2}\sigma^{-1}$. We write $c_{00}$ for the finitely
supported vectors, $\Lambda_n=\{x\in\Z^3:|x|_\infty\le n\}$, and $\delta_x$ for the standard basis.

\subsection{The operator}\label{s8:sec:operator}

\begin{lemma}[Self-adjointness, core, approximation]\label{s8:lem:operator}
Let $V$ be a countable set, $T$ a bounded self-adjoint operator on $\ell^2(V)$ whose matrix has finitely many nonzero
entries in each row, and $v:V\to\R$ arbitrary. Let $M_v$ be multiplication by $v$ on
$\mathcal D(M_v)=\{\psi:\ v\psi\in\ell^2(V)\}$. Then:
\begin{enumerate}
 \item[(a)] $H=T+M_v$ is self-adjoint on $\mathcal D(M_v)$, $c_{00}\subset\mathcal D(H)$, $Hc_{00}\subset c_{00}$,
 and $c_{00}$ is a core for $H$;
 \item[(b)] if $V=\Z^3$, $T=-\mathrm{Adj}$ and $H_n=\mathbf 1_{\Lambda_n}H\mathbf 1_{\Lambda_n}$ (a bounded operator
 on $\ell^2(\Z^3)$), then $H_n\to H$ in the strong resolvent sense;
 \item[(c)] for $H_\sigma=H_{\sigma,\omega}$ of~\eqref{s2:model}, the map $\omega\mapsto\langle\varphi,f(H_{\sigma,\omega})\psi\rangle$
 is measurable for every bounded Borel $f$ and all $\varphi,\psi\in\ell^2(\Z^3)$, and
 $U_aH_{\sigma,\omega}U_a^*=H_{\sigma,\tau_a\omega}$, where $(U_a\psi)(x)=\psi(x-a)$ and $(\tau_a\omega)_x=\omega_{x-a}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $M_v$ is symmetric on $\mathcal D(M_v)\supset c_{00}$. If $\varphi\in\mathcal D(M_v^*)$, then
$(M_v^*\varphi)(x)=\langle\delta_x,M_v^*\varphi\rangle=\langle M_v\delta_x,\varphi\rangle=v(x)\varphi(x)$, so
$v\varphi\in\ell^2$ and $\varphi\in\mathcal D(M_v)$; thus $M_v$ is self-adjoint. For bounded $T$ one has
$(M_v+T)^*=M_v^*+T^*=M_v+T$, so $H$ is self-adjoint on $\mathcal D(M_v)$. The finite-row condition gives
$Hc_{00}\subset c_{00}$. For $\psi\in\mathcal D(M_v)$ and finite sets $F_n\uparrow V$, $\psi_n=\mathbf 1_{F_n}\psi$
satisfies $\psi_n\to\psi$, $M_v\psi_n=\mathbf 1_{F_n}M_v\psi\to M_v\psi$ and $T\psi_n\to T\psi$; hence $c_{00}$ is a
core.

(b) If $\psi\in c_{00}$ is supported in $\Lambda_{n-1}$, then $H\psi$ is supported in $\Lambda_n$ and
$H_n\psi=H\psi$. Since $c_{00}$ is a core of $H$, \cite[Lemma~6.36]{Teschl2009} gives strong resolvent convergence.

(c) Each $H_n$ equals the finite matrix $H_{\Lambda_n}$ on $\ell^2(\Lambda_n)$ and $0$ on its orthogonal
complement. For $\im z\ne0$ the entries of $(H_n-z)^{-1}$ are rational functions of the finitely many coordinates
$(\omega_x)_{x\in\Lambda_n}$ with nonvanishing denominators, hence Borel. By (b),
$\langle\varphi,(H-z)^{-1}\psi\rangle=\lim_n\langle\varphi,(H_n-z)^{-1}\psi\rangle$ is measurable. The bounded Borel
functions $f$ for which $\omega\mapsto\langle\varphi,f(H_\omega)\varphi\rangle$ is measurable for all $\varphi$ form a
vector space closed under bounded pointwise convergence (dominated convergence for spectral measures) and containing
the functions $t\mapsto(t-z)^{-1}$; by the Stone--Weierstrass theorem it contains $C_0(\R)$, and by the monotone
class theorem every bounded Borel function. Polarization gives $\varphi\ne\psi$. Covariance is immediate from the
definitions, and $U_a$ maps $\mathcal D(M_{\sigma Z(\omega)})$ onto $\mathcal D(M_{\sigma Z(\tau_a\omega)})$.
\end{proof}

\begin{lemma}[Spectrum]\label{s8:lem:spectrum}
For every $\sigma>0$, almost surely $\sigma(H_\sigma)=\sigma_{\mathrm{ess}}(H_\sigma)=\R$.
\end{lemma}

\begin{proof}
Fix $E\in\R$ and $\varepsilon>0$. Since $0\in[-6,6]=\sigma(-\mathrm{Adj})$, there is a unit vector $\psi$ with
$\|\mathrm{Adj}\,\psi\|\le\varepsilon/4$ \cite[Lemma~2.16]{Teschl2009}; truncating $\psi$ to a large cube and
renormalizing gives a unit vector $\varphi_0\in c_{00}$, supported in a cube $Q$ of side $\ell$, with
$\|\mathrm{Adj}\,\varphi_0\|\le\varepsilon/2$. For $k\in\N$ put $a_k=k(\ell+2)\mathbf e_1$ and
$\varphi_k=U_{a_k}\varphi_0$. The events
\[
 F_k=\{|\sigma Z_x-E|\le\varepsilon/2\ \text{for all }x\in Q+a_k\}
\]
are independent, since the cubes $Q+a_k$ are disjoint, and have the same probability
$\Prob(|\sigma Z-E|\le\varepsilon/2)^{\ell^3}>0$ because the Gaussian density is positive everywhere. By the second
Borel--Cantelli lemma, almost surely infinitely many $F_k$ occur. On $F_k$,
\[
 \|(H_\sigma-E)\varphi_k\|\le\|\mathrm{Adj}\,\varphi_k\|+\|(\sigma Z-E)\varphi_k\|\le\varepsilon .
\]
The $\varphi_k$ have disjoint supports, so they are orthonormal. Intersecting over $\varepsilon=1/j$ and choosing one
index $k_j$ for each $j$, strictly increasing, gives almost surely an orthonormal sequence $\varphi_{k_j}\in c_{00}$
with $\|(H_\sigma-E)\varphi_{k_j}\|\to0$; hence $E\in\sigma_{\mathrm{ess}}(H_\sigma)$ by the Weyl criterion
\cite[Lemma~6.17]{Teschl2009}. Intersecting over $E\in\mathbb Q$ and using that $\sigma_{\mathrm{ess}}$ is closed
proves the lemma.
\end{proof}

\begin{lemma}[Combes--Thomas bound]\label{s8:lem:ct}
Let $\Lambda\subset\Z^3$ be finite, $v:\Lambda\to\R$ arbitrary, $h=-\mathrm{Adj}_\Lambda+\diag(v)$ on
$\ell^2(\Lambda)$, and $z\in\C$ with $\delta=\operatorname{dist}(z,\sigma(h))>0$. Then for all $x,y\in\Lambda$,
\[
 |(h-z)^{-1}(x,y)|\le\frac2\delta\exp\Bigl(-\frac{\min\{\delta,1\}}{24}|x-y|_1\Bigr).
\]
The same holds on the torus $\T_m$ with $|x-y|_1$ the torus $\ell^1$ distance.
\end{lemma}

\begin{proof}
Put $a=\min\{\delta,1\}/24$ and $f(w)=-a|w-x|_1$. Conjugation by the diagonal matrix $e^{f}$ leaves $\diag(v)$
unchanged and replaces each hopping entry $-1$ between neighbours $w,w'$ by $-e^{f(w)-f(w')}$, with
$|f(w)-f(w')|\le a$. Hence $e^{f}he^{-f}=h+B$ with $\|B\|\le6(e^a-1)\le12a\le\delta/2$ by the Schur test. Since $h$
is self-adjoint, $\|(h-z)^{-1}\|=\delta^{-1}$, so $e^{f}(h-z)e^{-f}=(h-z)(\Id+(h-z)^{-1}B)$ is invertible with
$\|e^{f}(h-z)^{-1}e^{-f}\|\le2/\delta$. The $(x,y)$ entry of $e^{f}(h-z)^{-1}e^{-f}$ is
$(h-z)^{-1}(x,y)e^{a|y-x|_1}$. The torus case is identical.
\end{proof}

\begin{lemma}[Own-site averaging]\label{s8:lem:averaging}
Let $V$, $T$ be as in Lemma~\ref{s8:lem:operator}, fix $x\in V$ and real values $v(y)$, $y\ne x$. For $t\in\R$ let
$H_t=T+M_{v_t}$ with $v_t(x)=t$ and $v_t(y)=v(y)$ for $y\ne x$, and let $\mu_t$ be the spectral measure of $\delta_x$.
Let $H^c$ be the compression of $H_t$ to $\ell^2(V\setminus\{x\})$, which does not depend on $t$, and
$b=(T(y,x))_{y\ne x}$. Then for $\im z>0$,
\begin{equation}\label{s8:cavity}
 \langle\delta_x,(H_t-z)^{-1}\delta_x\rangle=\frac1{t-M(z)},\qquad M(z)=z+\langle b,(H^c-z)^{-1}b\rangle,\qquad
 \im M(z)\ge\im z .
\end{equation}
If $\rho\in L^1(\R)\cap L^\infty(\R)$ is a probability density, then for every Borel set $B\subset\R$,
\begin{equation}\label{s8:averaging}
 \int_\R\rho(t)\mu_t(B)\,dt\le\|\rho\|_\infty|B|.
\end{equation}
In particular, for a finite $\Lambda\subset\Z^3$ or $\Lambda=\T_m$, and $h=-\mathrm{Adj}_\Lambda+\diag(\sigma Z_x)$ with
independent standard Gaussian $Z_x$, every interval $I$ satisfies
$\E\tr\chi_I(h)\le|\Lambda|\,|I|/(\sigma\sqrt{2\pi})$.
\end{lemma}

\begin{proof}
$H^c$ is self-adjoint on $\mathcal D(M_{v|V\setminus\{x\}})$ by Lemma~\ref{s8:lem:operator}(a), and $b\in c_{00}$.
With $\beta=(H^c-z)^{-1}b\in\mathcal D(H^c)$, the vector $w=(1,-\beta)/(t-M(z))\in\C\oplus\ell^2(V\setminus\{x\})$
lies in $\mathcal D(H_t)$ and $(H_t-z)w=\bigl((t-z-\langle b,\beta\rangle),\ b-(H^c-z)\beta\bigr)/(t-M(z))=\delta_x$,
which proves~\eqref{s8:cavity}; $t-M(z)\ne0$ because
$\im M(z)=\im z\,(1+\|(H^c-z)^{-1}b\|^2)\ge\im z>0$.

For $a\in\R$ and $v>0$, $\int_\R\im(t-a-iv)^{-1}dt=\int_\R v/((t-a)^2+v^2)\,dt=\pi$. Hence
\[
 \int\rho(t)\,\pi^{-1}\im\langle\delta_x,(H_t-E-i\eta)^{-1}\delta_x\rangle\,dt\le\|\rho\|_\infty
\]
for all $E\in\R$,
$\eta>0$. Let $\varphi\in C_c(\R)$, $\varphi\ge0$. By Tonelli and the spectral theorem,
\[
 \int\rho(t)\int\varphi\,(P_\eta*\mu_t)\,dE\,dt\le\|\rho\|_\infty\int\varphi\,dE,
 \qquad P_\eta(u)=\frac{\eta}{\pi(u^2+\eta^2)} ,
\]
and $\int\varphi\,(P_\eta*\mu_t)\,dE=\int(P_\eta*\varphi)\,d\mu_t\to\int\varphi\,d\mu_t$ as $\eta\downarrow0$, because
$P_\eta*\varphi\to\varphi$ uniformly and boundedly. The map $t\mapsto\mu_t(B)$ is Borel: by~\eqref{s8:cavity} the
Borel transform of $\mu_t$ is continuous in $t$, and the monotone class argument of Lemma~\ref{s8:lem:operator}(c)
applies. Dominated convergence gives $\int\rho(t)\int\varphi\,d\mu_t\,dt\le\|\rho\|_\infty\int\varphi\,dE$. Both sides
are integrals of $\varphi$ against Radon measures; taking suprema over $0\le\varphi\le\mathbf1_O$ gives the inequality
for open $O$, and outer regularity gives~\eqref{s8:averaging}.

For the last claim, $\tr\chi_I(h)=\sum_{x\in\Lambda}\mu_x(I)$; condition on $(Z_y)_{y\ne x}$ and
apply~\eqref{s8:averaging} with $\rho=\rho_\sigma$.
\end{proof}

\begin{lemma}[Volume comparison]\label{s8:lem:volume}
Let $L\ge8$, $0<\eta\le1$, $R=\lfloor L/4\rfloor$, and let $v:\Z^3\to\R$ and $v':\T\to\R$, $\T=(\Z/L\Z)^3$, be
arbitrary potentials that agree on $\Lambda_R$ (identified with a subset of $\T$). Let $G$ and $G'$ be the Green
functions of $-\mathrm{Adj}+\diag(v)$ on $\Z^3$ and of $-\mathrm{Adj}_{\T}+\diag(v')$. Then for every $E\in\R$,
\[
 |G'(0,0;E+i\eta)-G(0,0;E+i\eta)|\le50\,L^2\eta^{-2}e^{-\eta L/96}.
\]
\end{lemma}

\begin{proof}
Since $2R+1<L$, the map $\Lambda_R\to\T$ is injective and two points of $\Lambda_R$ are neighbours in $\T$ if and only
if they are neighbours in $\Z^3$; so both operators have the same restriction $h=H_{\Lambda_R}$. Let $H$ be either
operator and $H^{\rm dec}=h\oplus H_{\Lambda_R^c}$ the operator with the bonds crossing $\partial\Lambda_R$ removed;
$\Gamma=H-H^{\rm dec}$ is bounded, supported on the $6(2R+1)^2$ crossing bonds, with entries of modulus one. Both
operators are self-adjoint on the same domain, so the second resolvent identity gives
$(H-z)^{-1}-(H^{\rm dec}-z)^{-1}=-(H^{\rm dec}-z)^{-1}\Gamma(H-z)^{-1}$. Taking the $(0,0)$ entry and using
$(H^{\rm dec}-z)^{-1}(0,u')=0$ for $u'\notin\Lambda_R$,
\[
 |(H-z)^{-1}(0,0)-(h-z)^{-1}(0,0)|\le\sum_{(u,u')}|(h-z)^{-1}(0,u)|\,|(H-z)^{-1}(u',0)|,
\]
the sum running over crossing bonds with $u\in\Lambda_R$. Here $|(H-z)^{-1}(u',0)|\le\eta^{-1}$, and
Lemma~\ref{s8:lem:ct} with $\delta\ge\eta$ and $|u|_1\ge R$ gives $|(h-z)^{-1}(0,u)|\le2\eta^{-1}e^{-\eta R/24}$.
Thus each operator is within $12(2R+1)^2\eta^{-2}e^{-\eta R/24}$ of $(h-z)^{-1}(0,0)$. Finally $2R+1\le L$ and
$\eta R/24\ge\eta L/96-1/24$.
\end{proof}

\begin{lemma}[Measurability and genericity]\label{s8:lem:borel}
Fix $m$, $E\in\R$ and $\Theta$. The set $\mathcal S_{m,E}(\Theta)\subset\R^{\T_m}$ is Borel. Moreover, almost surely
every principal submatrix of $H_{\sigma,m}-E$ is invertible.
\end{lemma}

\begin{proof}
For $A\subset\T_m$ with $|A|\ge N_m/2$ and $k\in\N$, let $K_{A,k}$ be the set of $(v,r)\in[-k,k]^{\T_m}\times\C^A$
with $|r_i|\le B$, $p_-\le\im r_i\le p_+$, $|\det(H_m(v)-E-\eta_m\diag_A r)|\ge1/k$ and
$\im[(H_m(v)-E-\eta_m\diag_A r)^{-1}]_{ii}\ge q_*$ for $i\in A$. On $\{|\det|\ge1/k\}$ the inverse is continuous by
Cramer's rule, so $K_{A,k}$ is compact, and so is its projection to the $v$-coordinates.
$\mathcal S_{m,E}(\Theta)$ is the union of these projections over the finitely many $A$ and all $k$, hence
$\sigma$-compact. For a nonempty $A'\subset\T_m$, $\det(H_{\sigma,m}-E)_{A'A'}$ is a polynomial in
$(\sigma Z_x)_{x\in A'}$ in which the monomial $\prod_{x\in A'}\sigma Z_x$ has coefficient one; a nonzero polynomial
vanishes only on a Lebesgue-null set, and the Gaussian law is absolutely continuous.
\end{proof}

\subsection{Positive boundary values at the root}\label{s8:sec:root}

Fix a compact interval $J'\subset(-6,6)$ with nonempty interior, $\sigma\in(0,\sigma_0(J'))$ and the constants
$\Theta=(B,p_-,p_+,q_*)$ of Proposition~\ref{s2:prop:certificate}. Put
\begin{equation}\label{s8:constants}
\begin{gathered}
 C_R=1+\frac{B+1}{p_-},\qquad c_*=\frac{q_*}{p_+C_R^2},\qquad
 \epsilon=\min\Bigl\{1,\frac{c_*\sigma\sqrt{2\pi}}{128}\Bigr\},\\
 \Phi(u)=\min\{2(1+\epsilon^{-2})u,\,c_*\}\quad(u\ge0).
\end{gathered}
\end{equation}
The cutoff $\epsilon$ depends on $\sigma$ through $\|\rho_\sigma\|_\infty$; this is harmless because $\sigma$ is fixed
before $m\to\infty$. Write $q^{(m)}_i(z)=\im(H_{\sigma,m}-z)^{-1}(i,i)$ and $q_x(z)=\im G(x,x;z)$.

\begin{proposition}[Cut-rank inequality, after {\cite[\S9]{OAI2026AC}}]\label{s8:prop:cutrank}
Let $v\in\mathcal S_{m,E}(\Theta)$ be such that every principal submatrix of $H_m(v)-E$ is invertible, let $\eta=\eta_m$,
$N=N_m$ and $r_Q=\operatorname{rank}\chi_{[E-\epsilon\eta,E+\epsilon\eta]}(H_m(v))$. Then
\[
 \frac1N\sum_{i\in\T_m}\Phi\bigl(q^{(m)}_i(E+i\eta)\bigr)\ge\frac{c_*}2-\frac{8r_Q}{\eta N},
\]
where $q^{(m)}_i$ is computed for $H_m(v)$.
\end{proposition}

\begin{proof}
Let $(A,r)$ be a certificate for $v$ and $R=\diag(r_i:i\in A)$. Let $S_A$ be the real symmetric Schur complement of
$H_m(v)-E$ onto $A$ (eliminating $A^c$, whose block is invertible). Block inversion gives that the $A$-block of
$(H_m(v)-E-\eta\diag_Ar)^{-1}$ is $\widehat G_A=(S_A-\eta R)^{-1}$; for $w\in\C^A$,
$|\langle w,(S_A-\eta R)w\rangle|\ge\eta\langle w,\diag(\im r)w\rangle\ge\eta p_-\|w\|^2$, so
$\|\widehat G_A\|\le(\eta p_-)^{-1}$. Put $G_A=(S_A-i\eta\Id)^{-1}$. Then
\[
 \widehat G_A-G_A=\widehat G_A\,\eta(R-i\Id)\,G_A,\qquad
 \frac{\widehat G_A-\widehat G_A^*}{2i}=\eta\,\widehat G_A^*\diag(\im r)\widehat G_A .
\]
The diagonal entries of $(\widehat G_A-\widehat G_A^*)/(2i)$ are $\im(\widehat G_A)_{ii}$. Hence for $i\in A$,
$q_*\le\eta p_+\|\widehat G_Ae_i\|^2$ and $\|\widehat G_Ae_i\|\le(1+(\eta p_-)^{-1}\eta(B+1))\|G_Ae_i\|=C_R\|G_Ae_i\|$, so
\begin{equation}\label{s8:subset-column}
 \eta\|G_Ae_i\|^2\ge c_*\qquad(i\in A).
\end{equation}
Let $T=(H_m(v)-E)^{-1}$ and $B_A=P_ATP_A$ on $\ell^2(A)$. Block inversion gives $B_A=S_A^{-1}$, so
$G_A=f_\eta(B_A)$ with $f_\eta(u)=u/(1-i\eta u)$. Let $Q=\chi_{[E-\epsilon\eta,E+\epsilon\eta]}(H_m(v))$,
$T_c=T(\Id-Q)$, $B_c=P_AT_cP_A$ and $G_c=f_\eta(B_c)$. Since $B_A-B_c=P_ATQP_A$ and, for self-adjoint $B,C$,
$f_\eta(B)-f_\eta(C)=(\Id-i\eta B)^{-1}(B-C)(\Id-i\eta C)^{-1}$, the matrix $D=G_A-G_c$ satisfies
\[
 \operatorname{rank}D\le r_Q,\qquad\|D\|\le2/\eta,\qquad\|D\|_{\mathrm{HS}}^2\le4r_Q/\eta^2 .
\]
$Q$ commutes with $T$, so $B_c$ is self-adjoint and $G_c^*G_c=B_c^2(\Id+\eta^2B_c^2)^{-1}\le B_c^2$. For $i\in A$,
with $M_\epsilon=1+\epsilon^{-2}$ and $\mu^{(m)}_i$ the spectral measure of $e_i$ for $H_m(v)$,
\[
 \eta\|G_ce_i\|^2\le\eta\|B_ce_i\|^2\le\eta\|T_ce_i\|^2
 =\int_{|u-E|>\epsilon\eta}\frac{\eta\,d\mu^{(m)}_i(u)}{(u-E)^2}\le M_\epsilon\,q^{(m)}_i(E+i\eta),
\]
because $(u-E)^2+\eta^2\le M_\epsilon(u-E)^2$ when $|u-E|>\epsilon\eta$. By~\eqref{s8:subset-column} and
$\|a+b\|^2\le2\|a\|^2+2\|b\|^2$, $c_*\le2M_\epsilon q^{(m)}_i+2\eta\|De_i\|^2$, hence
$\Phi(q^{(m)}_i)\ge c_*-2\eta\|De_i\|^2$ for $i\in A$. Summing over $i\in A$, using $|A|\ge N/2$, $\Phi\ge0$ off $A$
and $\sum_i\|De_i\|^2=\|D\|^2_{\mathrm{HS}}$ proves the claim.
\end{proof}

\begin{proposition}[Positive probability at the root]\label{s8:prop:root}
There is a Borel set $J'_1\subset J'$ of full Lebesgue measure such that for every $E\in J'_1$: almost surely
$G(0,0;E+i0)=\lim_{\eta\downarrow0}G(0,0;E+i\eta)$ exists and is finite, and
\[
 \E\,\Phi\bigl(q_0(E+i0)\bigr)\ge c_*/8,\qquad \Prob\bigl(q_0(E+i0)>0\bigr)\ge1/8 .
\]
\end{proposition}

\begin{proof}
Fix $E\in J'$ and $m\ge m_0(\sigma,E)$. By Lemma~\ref{s8:lem:borel} the event
$\{\sigma Z\in\mathcal S_{m,E}(\Theta)\}$ is measurable and almost surely all principal submatrices are invertible.
Proposition~\ref{s8:prop:cutrank} holds on the certificate event, and outside it the left side is nonnegative.
Taking expectations under the true Gaussian product law and using Lemma~\ref{s8:lem:averaging} for
$\E r_Q\le N\cdot2\epsilon\eta/(\sigma\sqrt{2\pi})$,
\[
 \E\frac1N\sum_i\Phi(q^{(m)}_i(E+i\eta_m))\ge\frac{c_*}2\cdot\frac12-\frac{16\epsilon}{\sigma\sqrt{2\pi}}
 \ge\frac{c_*}8 .
\]
The law of $(Z_x)_{x\in\T_m}$ is invariant under torus translations and $H_m$ is covariant, so the left side equals
$\E\,\Phi(q^{(m)}_0(E+i\eta_m))$. The certificate need not be translation covariant.

Realize the torus potential as $\sigma Z_x$ on $\Lambda_{R_m}$, $R_m=\lfloor L_m/4\rfloor$, and as independent
Gaussians elsewhere on $\T_m$; this has the correct law. Lemma~\ref{s8:lem:volume}, valid for every potential, and
the Lipschitz bound $|\Phi(a)-\Phi(b)|\le2M_\epsilon|a-b|$ give
$|\E\Phi(q^{(m)}_0(E+i\eta_m))-\E\Phi(q_0(E+i\eta_m))|\le100M_\epsilon L_m^2\eta_m^{-2}e^{-\eta_mL_m/96}$, which
tends to zero since $\eta_mL_m\ge4^{19m-1}$ and $L_m^2\eta_m^{-2}\le4^{42m+2}$. Hence
$\liminf_m\E\Phi(q_0(E+i\eta_m))\ge c_*/8$ for every $E\in J'$.

For each $\omega$, $G(0,0;\cdot)$ is the Borel transform of the probability measure $\mu_0$, so the finite limit
$G(0,0;E+i0)$ exists for Lebesgue-a.e.\ $E$ \cite[Corollary~3.25]{Teschl2009}. The map
$(E,\omega)\mapsto G(0,0;E+i\eta)$ is measurable in $\omega$ (Lemma~\ref{s8:lem:operator}(c)) and continuous in
$(E,\eta)$, so the set of $(E,\omega)$ at which the limit exists finitely is measurable (by continuity in $\eta$,
the Cauchy criterion may be tested at rational heights). By Fubini, for Lebesgue-a.e.\ $E\in J'$ the limit exists
almost surely. At such $E$, $\Phi(q_0(E+i\eta_m))\to\Phi(q_0(E+i0))$ almost surely, and bounded convergence gives
$\E\Phi(q_0(E+i0))\ge c_*/8$. Since $0\le\Phi\le c_*$ and $\Phi(0)=0$, $\Prob(q_0(E+i0)>0)\ge1/8$.
\end{proof}

\subsection{Propagation of positivity}\label{s8:sec:propagation}

\begin{lemma}[Boundary uniqueness]\label{s8:lem:uniqueness}
Let $f$ be analytic and bounded on $\C_+=\{\im z>0\}$, not identically zero. Then the set
$\{E\in\R:\lim_{\eta\downarrow0}f(E+i\eta)=0\}$ has Lebesgue measure zero.
\end{lemma}

\begin{proof}
Normalize $|f|\le1$ and fix $z_0=x_0+iy_0$ with $f(z_0)\ne0$. For $0<\eta\le y_0/2$, the function
$f_\eta(z)=f(z+i\eta)$ is analytic on a neighbourhood of $\overline{\C_+}$ and bounded by one. Transport it to the
unit disc by the conformal map $\phi(z)=(z-w_\eta)/(z-\overline{w_\eta})$, $w_\eta=z_0-i\eta$; the function
$F=f_\eta\circ\phi^{-1}$ is continuous on the closed disc minus the single point $\phi(\infty)=1$, and $F(0)=f(z_0)$.
Subharmonicity of $\log|F|$ gives $\log|f(z_0)|\le\int\log|F(re^{i\theta})|\,d\theta/2\pi$ for $r<1$, and Fatou's
lemma applied to $-\log|F|\ge0$ as $r\uparrow1$ gives, after the change of variables $e^{i\theta}=\phi(t)$,
\[
 \int_\R P_{w_\eta}(t)\bigl(-\log|f(t+i\eta)|\bigr)\,dt\le-\log|f(z_0)|,\qquad
 P_{w}(t)=\frac{\im w}{\pi((t-\operatorname{Re}w)^2+(\im w)^2)} .
\]
For $\eta\le y_0/2$, $P_{w_\eta}\ge\frac14P_{z_0}$ pointwise, so
$\int P_{z_0}(t)(-\log|f(t+i\eta)|)\,dt\le-4\log|f(z_0)|$. If $f(E+i\eta)\to0$ on a set $N$, then
$-\log|f(E+i\eta_k)|\to\infty$ on $N$ for every sequence $\eta_k\downarrow0$, and a last application of Fatou's lemma
shows $|N|=0$.
\end{proof}

This is the boundary argument of~\cite[\S9]{OAI2026AC}; the shortest-path observation in the next lemma has a precedent
in Jak\v{s}i\'c and Last~\cite{JaksicLast2000}.

\begin{lemma}[Off-diagonal boundary values]\label{s8:lem:offdiag}
For every $\omega$ and every pair $x\ne y$, the boundary value $G(x,y;E+i0)$ exists, is finite and is nonzero for
Lebesgue-a.e.\ $E\in\R$.
\end{lemma}

\begin{proof}
Since $H_\sigma$ commutes with complex conjugation, $G(x,y;z)=G(y,x;z)$, and polarization gives
$G(x,y;z)=\frac14(m_+(z)-m_-(z))$ with $m_\pm(z)=\langle\delta_x\pm\delta_y,(H_\sigma-z)^{-1}(\delta_x\pm\delta_y)\rangle$.
Each $m_\pm$ is the Borel transform of a finite positive measure, so finite boundary values exist almost everywhere
\cite[Corollary~3.25]{Teschl2009}. Write $b_\pm=(m_\pm-i)/(m_\pm+i)$; then $|b_\pm|<1$ on $\C_+$, $m_\pm=i(1+b_\pm)/(1-b_\pm)$
and
\[
 4G(x,y;z)=m_+-m_-=\frac{2i(b_+-b_-)}{(1-b_+)(1-b_-)} .
\]
The bounded analytic function $f=(b_+-b_-)/2$ satisfies $|f|\le2|G(x,y;\cdot)|$ because $|1-b_\pm|\le2$. It is not
identically zero. Indeed let $\ell=|x-y|_1$. Every $\psi\in c_{00}$ lies in $\mathcal D(H_\sigma^n)$ for all $n$,
and $(H_\sigma-z)^{-1}\psi=z^{-1}((H_\sigma-z)^{-1}H_\sigma\psi-\psi)$; iterating on $\psi=\delta_y$,
\[
 (H_\sigma-z)^{-1}\delta_y=-\sum_{n=0}^{\ell}z^{-n-1}H_\sigma^n\delta_y+z^{-\ell-1}(H_\sigma-z)^{-1}H_\sigma^{\ell+1}\delta_y .
\]
Each application of $H_\sigma$ moves the support by at most one lattice step, so $\langle\delta_x,H^n_\sigma\delta_y\rangle=0$
for $n<\ell$, while $\langle\delta_x,H^\ell_\sigma\delta_y\rangle=(-1)^\ell N_{xy}$, where $N_{xy}\ge1$ is the number of
shortest lattice paths from $y$ to $x$: in a product of $\ell$ factors only hopping steps along shortest paths connect
$y$ to $x$. Since $\|(H_\sigma-iY)^{-1}\|\le Y^{-1}$, $G(x,y;iY)=-(iY)^{-\ell-1}(-1)^\ell N_{xy}+O_\omega(Y^{-\ell-2})$
as $Y\to\infty$, which is nonzero for large $Y$; this uses no bound on the potential. By
Lemma~\ref{s8:lem:uniqueness}, $f(E+i\eta)\not\to0$ for a.e.\ $E$, so $G(x,y;E+i0)\ne0$ wherever it exists.
\end{proof}

\begin{proposition}[Positivity at every site]\label{s8:prop:allsites}
There is a Borel set $J'_2\subset J'_1$ of full Lebesgue measure in $J'$ such that for every $E\in J'_2$, almost
surely, for all $x,y\in\Z^3$ the boundary values $G(x,y;E+i0)$ exist and are finite, $G(x,y;E+i0)\ne0$ for $x\ne y$,
and $q_x(E+i0)>0$.
\end{proposition}

\begin{proof}
By Lemma~\ref{s8:lem:offdiag}, the measurability argument of Proposition~\ref{s8:prop:root} and Fubini over the
countably many pairs, there is a full-measure Borel $J'_2\subset J'_1$ such that for $E\in J'_2$ the event
$\mathcal A_E$ that all boundary values at $E$ exist, are finite and are nonzero off the diagonal has probability
one. Fix $E\in J'_2$.

\emph{Some site.} The event $Y_E=\{\exists x:\ q_x(E+i0)>0\}$ is invariant under the translations $\tau_a$
(Lemma~\ref{s8:lem:operator}(c)) and $\Prob(Y_E)\ge\Prob(q_0(E+i0)>0)\ge1/8$. The i.i.d.\ product measure is ergodic
under $\Z^3$-translations: an invariant event $Y$ is approximated within $\delta$ by a cylinder event $C$, and for
$|a|$ large $\tau_aC$ is independent of $C$, so $\Prob(Y)=\Prob(Y\cap\tau_aY)$ is within $2\delta$ of
$\Prob(C)^2$, which is within $2\delta$ of $\Prob(Y)^2$. Hence $\Prob(Y_E)=1$.

\emph{Every site.} Fix $x\ne y$ and write the true diagonal value at $x$ as $t$, with density $\rho_\sigma$,
independent of the other values $\overline\omega$. By Fubini, for $\Prob$-a.e.\ $\overline\omega$ the set of $t$ with
$(\overline\omega,t)\in\mathcal A_E$ has full $\rho_\sigma$-measure; call such $t$ admissible. Suppose two distinct
admissible values $t_1,t_2$ both have $q_x(E+i0)>0$ and $q_y(E+i0)=0$. Put $h=t_2-t_1$ and, at $t_1$,
$g=G(x,x;E+i0)$, $a=G(x,y;E+i0)$. For $\im z>0$ the $2\times2$ matrix with entries $\im G(u,u';z)$,
$u,u'\in\{x,y\}$, is the compression of $(G-G^*)/(2i)=\im z\,G^*G\ge0$ (by the symmetry $G(x,y)=G(y,x)$), so its
boundary value at $t_1$ is positive semidefinite; its $(y,y)$ entry vanishes, hence $\im a=0$, and $a\ne0$ by
admissibility. The rank-one resolvent formula, valid for $\im z>0$ because $\im(1+hG(x,x;z))=h\,q_x(z)\ne0$,
\[
 G^{(t_2)}(y,y;z)=G^{(t_1)}(y,y;z)-\frac{h\,G^{(t_1)}(y,x;z)G^{(t_1)}(x,y;z)}{1+hG^{(t_1)}(x,x;z)},
\]
passes to the boundary since $1+hg\ne0$ ($\im g>0$), and gives
$q_y^{(t_2)}(E+i0)=h^2a^2\im g/|1+hg|^2>0$, a contradiction. Thus the set of admissible $t$ with $q_x>0$, $q_y=0$
has at most one point and $\rho_\sigma$-measure zero, and $\Prob(q_x(E+i0)>0,\ q_y(E+i0)=0)=0$. Intersecting over all
ordered pairs with $Y_E\cap\mathcal A_E$ proves the proposition.
\end{proof}

\subsection{Exclusion of singular mass}\label{s8:sec:purity}

\begin{lemma}[Bounded Poisson integrals]\label{s8:lem:poisson}
Let $\mu$ be a finite positive Borel measure on $\R$ with Borel transform $F$, and let $S$ be a Borel set on which
$\limsup_{\eta\downarrow0}\im F(E+i\eta)<\infty$. Then $\mu|_S$ is absolutely continuous.
\end{lemma}

\begin{proof}
$S=\bigcup_kS_k$ with $S_k=\{E\in S:\sup_{0<\eta<1/k}\im F(E+i\eta)\le k\}$, Borel because the supremum may be taken
over rational $\eta$. For $E\in S_k$ and $0<r<1/k$,
$\mu((E-r,E+r))\le\int_{|t-E|<r}\frac{2r^2}{(t-E)^2+r^2}\frac{d\mu(t)}{r}\le2r\im F(E+ir)\le2kr$. Let
$B\subset S_k$ be Borel and Lebesgue-null, and $\varepsilon>0$. Cover $B$ by open intervals $I_j$ meeting $B$ with
$|I_j|<1/k$ and $\sum|I_j|<\varepsilon$; pick $E_j\in B\cap I_j$. The intervals $(E_j-|I_j|,E_j+|I_j|)$ cover $B$, so
$\mu(B)\le2k\sum_j|I_j|<2k\varepsilon$. Hence $\mu(B)=0$.
\end{proof}

\begin{proposition}[Purity]\label{s8:prop:purity}
Almost surely, $\mu_x|_{J'}$ is absolutely continuous for every $x\in\Z^3$.
\end{proposition}

\begin{proof}
Fix $x$ and use the notation of Lemma~\ref{s8:lem:averaging} with $V=\Z^3$, $T=-\mathrm{Adj}$: $\overline\omega$ denotes
the potentials off $x$, $t$ the true diagonal value at $x$, $H^c_{\overline\omega}$ the compression to
$\ell^2(\Z^3\setminus\{x\})$, $b=-\sum_{y\sim x}\delta_y$, and
$M_{\overline\omega}(z)=z+\langle b,(H^c_{\overline\omega}-z)^{-1}b\rangle$, so that
$G^{(t)}(x,x;z)=(t-M_{\overline\omega}(z))^{-1}$. The function $M_{\overline\omega}(z)-z$ is the Borel transform of
the spectral measure of $b$ for $H^c_{\overline\omega}$, of mass $6$, so $M_{\overline\omega}(E+i0)$ exists finitely
for a.e.\ $E$. Let
\[
 S_{\overline\omega}=\{E\in J':\ M_{\overline\omega}(E+i0)\text{ exists, is finite, and }\im M_{\overline\omega}(E+i0)>0\},
\]
a Borel set, jointly measurable in $(E,\overline\omega)$, and independent of $t$.

By Proposition~\ref{s8:prop:allsites} and Fubini, for a.e.\ $\overline\omega$ and a.e.\ $E\in J'$ the boundary value
$G^{(t)}(x,x;E+i0)$ is finite with positive imaginary part for $\rho_\sigma$-a.e.\ $t$. If at such an $E$ the
finite value $M_{\overline\omega}(E+i0)$ were real, then $G^{(t)}(x,x;E+i0)=(t-M_{\overline\omega}(E+i0))^{-1}$ would be
real for every $t\ne M_{\overline\omega}(E+i0)$, a contradiction. Hence $B_{\overline\omega}=J'\setminus S_{\overline\omega}$
is Lebesgue-null for a.e.\ $\overline\omega$.

On $S_{\overline\omega}$, for every real $t$, $G^{(t)}(x,x;E+i\eta)\to(t-M_{\overline\omega}(E+i0))^{-1}$, a finite
number since $\im M_{\overline\omega}(E+i0)>0$; Lemma~\ref{s8:lem:poisson} gives $\mu_t|_{S_{\overline\omega}}\ll dE$
for every $t$. On the null set $B_{\overline\omega}$, \eqref{s8:averaging} gives
$\int\rho_\sigma(t)\mu_t(B_{\overline\omega})\,dt\le\|\rho_\sigma\|_\infty|B_{\overline\omega}|=0$, so
$\mu_t(B_{\overline\omega})=0$ for $\rho_\sigma$-a.e.\ $t$. Thus for a.e.\ $\overline\omega$ and a.e.\ $t$,
$\mu_x|_{J'}=\mu_t|_{J'}\ll dE$, and Fubini gives the claim for the fixed $x$. Intersect over the countably many $x$.
\end{proof}

\subsection{Proof of Theorem~\ref{s2:thmA}}\label{s8:sec:proofA}

Let $J\subset(-6,6)$ be compact, put $\delta_J=(6-\max_{E\in J}|E|)/2>0$ and
$J'=[\min J-\delta_J,\max J+\delta_J]\subset(-6,6)$, a compact interval with nonempty interior containing the convex hull
$\widehat J$ of $J$. Set $\sigma_0(J)$ equal to the threshold that Proposition~\ref{s2:prop:certificate} provides for
$J'$, and fix $\sigma\in(0,\sigma_0(J))$.

\emph{The probability-one event.} Let $\Omega^{(1)}_\sigma$ be the event that for Lebesgue-a.e.\ $E\in J'$ all
boundary values $G(x,y;E+i0)$ exist and are finite and $q_x(E+i0)>0$ for every $x$. It is measurable by the joint
measurability used above, and by Proposition~\ref{s8:prop:allsites} and Fubini (over $J'\times\Omega$) it has
probability one. Let $\Omega^{(2)}_\sigma$ be the event of Proposition~\ref{s8:prop:purity}. Set
$\Omega_\sigma=\Omega^{(1)}_\sigma\cap\Omega^{(2)}_\sigma$; then $\Prob(\Omega_\sigma)=1$. The energy-dependent
events of Propositions~\ref{s8:prop:root} and~\ref{s8:prop:allsites} enter only through Fubini; on $\Omega_\sigma$ the
measure restrictions hold simultaneously at all sites, and positivity of the densities holds at almost every energy. The event depends on $\sigma$ (through
$\Theta$, $\epsilon$ and the certificate), and no single event for all $\sigma$ is asserted.

\emph{(i).} On $\Omega_\sigma$ every $\mu_x|_{J'}$ is absolutely continuous. The spectral measure of
$\chi_J(H_\sigma)\delta_x$ is $\mu_x|_J$, so $\chi_J(H_\sigma)\delta_x\in\mathcal H_\ac(H_\sigma)$. These vectors span a
dense subspace of $\chi_J(H_\sigma)\ell^2(\Z^3)$ and $\mathcal H_\ac$ is closed.

\emph{(ii).} On $\Omega_\sigma$, for every $x$, $\pi^{-1}q_x(E+i0)>0$ for a.e.\ $E\in J'$. By
\cite[Theorem~3.23]{Teschl2009}, $\pi^{-1}q_x(E+i0)$ equals the derivative $(D\mu_x)(E)$ at a.e.\ $E$, and
$D\mu_x$ is the density of the absolutely continuous part of $\mu_x$; by (i) this part is all of $\mu_x|_{J'}$. If $I$
is open with $|I\cap\widehat J|>0$, then $\mu_x(I)\ge\int_{I\cap\widehat J}\pi^{-1}q_x(E+i0)\,dE>0$. For $E\in\widehat J$
and any open $I\ni E$, $|I\cap J'|>0$, so the absolutely continuous part of $\chi_I(H_\sigma)\delta_0$ is nonzero and
$E\in\sigma_\ac(H_\sigma)$.

Together with Lemma~\ref{s8:lem:spectrum} this proves Theorem~\ref{s2:thmA}. \qed

\begin{gremark}
The Gaussian law is used in three places: the rank bound $\E r_Q\le2\epsilon\eta N\|\rho_\sigma\|_\infty$, which fixes
$\epsilon$ in terms of $\sigma$; the atomlessness of $\rho_\sigma$ in the rank-one propagation; and the bound
$\|\rho_\sigma\|_\infty<\infty$ in the purity step. The unbounded potential enters through the domain of $H_\sigma$,
the finite resolvent expansion in Lemma~\ref{s8:lem:offdiag} (a Neumann series in $H_\sigma/z$ would diverge), and the
volume comparison, where the diagonal commutes with the exponential weights and only the bounded hopping is
conjugated.
\end{gremark}

\section{Localized tails}\label{s9:sec:tails}

A box of radius $R=\lceil\sigma^{-3}\rceil$ typically has a spectral gap between its extreme eigenvalues and the energies $|E|>6+(g_0+\varepsilon)\sigma^2$. We need the same gap for every restriction to a subset of that box. To obtain it, write the on-site potential as a divergence and estimate the resulting quadratic form on arbitrary vectors supported in the box. The expected sum of the six incident squared bond values is $2g_0$. A block concentration estimate makes this mean available in the form bound, at the cost of a small multiple of the kinetic energy.

The gap gives exponential decay to the boundary on the good event. An a priori fractional moment controls the complementary event, of probability at most $R^{-30}$. Together these estimates verify the finite-volume criterion of Aizenman, Schenker, Friedrich and Hundertmark~\cite[Theorem~1.1]{ASFH2001}. Only the final transport argument uses the interior theorem.

For finite $W\subset\Z^3$, $H_W$ denotes the restriction of $H_\sigma$ to $\ell^2(W)$, as in
Section~\ref{sec:model}, and $G_W(x,y;z)=\langle\delta_x,(H_W-z)^{-1}\delta_y\rangle$ for $x,y\in W$. We put
$G_W(x,y;z)=0$ if $x\notin W$ or $y\notin W$ and $x\ne y$. Throughout, $\mathbf e_1,\mathbf e_2,\mathbf e_3$ are the
unit vectors of $\Z^3$, and $\Lambda_n=\{x\in\Z^3:|x|_\infty\le n\}$ as in Section~\ref{s8:sec:readout}.

\subsection{A divergence representation of the potential}\label{s9:sec:divergence}

Let $\mathfrak B=\Z^3\times\{1,2,3\}$ be the set of bonds; $(x,j)$ is the bond from $x$ to $x+\mathbf e_j$. Define
$\nabla:\ell^2(\Z^3)\to\ell^2(\mathfrak B)$ and its adjoint by
\[
 (\nabla\psi)(x,j)=\psi(x+\mathbf e_j)-\psi(x),\qquad
 (\nabla^*a)(x)=\sum_{j=1}^3\bigl(a(x-\mathbf e_j,j)-a(x,j)\bigr).
\]
Then $\nabla^*\nabla=6-\mathrm{Adj}$, and for finitely supported $f$ and arbitrary $a:\mathfrak B\to\R$ the finite
sums satisfy
\begin{equation}\label{s9:sbp}
 \sum_x f(x)(\nabla^*a)(x)=\sum_{(x,j)\in\mathfrak B}a(x,j)\bigl(f(x+\mathbf e_j)-f(x)\bigr).
\end{equation}
Write $\mathcal E(\psi)=\|\nabla\psi\|^2=\langle\psi,(6-\mathrm{Adj})\psi\rangle$ for the Dirichlet energy. Fourier
transforms are $\hat f(k)=\sum_xf(x)e^{-ik\cdot x}$ on $\T^3=[-\pi,\pi)^3$ with the measure $dk/(2\pi)^3$. Let
\[
 D(k)=6-2\sum_{j=1}^3\cos k_j=\sum_{j=1}^3|e^{ik_j}-1|^2,\qquad
 m_j(k)=\frac{e^{ik_j}-1}{D(k)}\qquad(j=1,2,3).
\]
Since $2(1-\cos\theta)=4\sin^2(\theta/2)\ge4\theta^2/\pi^2$ for $|\theta|\le\pi$,
\begin{equation}\label{s9:Dlower}
 D(k)\ge\frac4{\pi^2}|k|_2^2\qquad(k\in[-\pi,\pi]^3).
\end{equation}
Moreover $\sum_j|m_j|^2=1/D$, so $\sum_j\|m_j\|_{L^2}^2=\int D^{-1}\,dk/(2\pi)^3=g_0<\infty$ by~\eqref{s9:Dlower}.
Let $a_j\in\ell^2(\Z^3)$ be the inverse Fourier transform of $m_j$. Since $m_j(-k)=\overline{m_j(k)}$, each $a_j$
is real.

\begin{lemma}[Gaussian bond field]\label{s9:lem:bondfield}
For $(x,j)\in\mathfrak B$ the series $A_j(x)=\sum_{y\in\Z^3}a_j(x-y)Z_y$ converges almost surely and in
$L^2(\Prob)$, along any fixed enumeration of $\Z^3$. The family $(A_j(x))$ is centred, jointly Gaussian and
stationary, and:
\begin{enumerate}
 \item[(a)] almost surely, $\nabla^*A=Z$, that is $\sum_j(A_j(x-\mathbf e_j)-A_j(x))=Z_x$ for every $x\in\Z^3$;
 \item[(b)] the \emph{load} $S_x=\sum_{j=1}^3\bigl(A_j(x)^2+A_j(x-\mathbf e_j)^2\bigr)$ of the six bonds at $x$
 satisfies $\E S_x=2g_0$, and $\E A_j(x)^2=\|a_j\|^2\le g_0$;
 \item[(c)] if $Q\subset\Z^3$ is a cube of side $\ell\ge1$, $\mathfrak B_Q$ is the set of bonds with at least one
 endpoint in $Q$, and $d\in\R^{\mathfrak B_Q}$, then
 $\operatorname{Var}\bigl(\sum_{b\in\mathfrak B_Q}d_bA_b\bigr)\le3\ell^2|d|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The summands $a_j(x-y)Z_y$ are independent and centred with summable variances $\sum_ya_j(x-y)^2=\|a_j\|^2$, so
the series converges almost surely and in $L^2(\Prob)$ (Kolmogorov's convergence criterion); the almost sure limit
equals the $L^2$ limit, which does not depend on the enumeration. $L^2$ limits of centred jointly Gaussian
families are centred and jointly Gaussian, and stationarity follows from that of $(Z_y)$.

(a) The Fourier transform of $x\mapsto a_j(x-\mathbf e_j)-a_j(x)$ is $(e^{-ik_j}-1)m_j(k)$, and
$\sum_j(e^{-ik_j}-1)(e^{ik_j}-1)/D(k)=1$. By injectivity of the Fourier transform on $\ell^2$,
$\sum_j(a_j(x-\mathbf e_j)-a_j(x))=\mathbf 1[x=0]$. Hence, as an identity in $L^2(\Prob)$ for each fixed $x$,
\[
 \sum_j\bigl(A_j(x-\mathbf e_j)-A_j(x)\bigr)=\sum_y\Bigl(\sum_j\bigl(a_j(x-y-\mathbf e_j)-a_j(x-y)\bigr)\Bigr)Z_y=Z_x ,
\]
the finite sum over $j$ commuting with the $L^2$ limits. An $L^2$ identity holds almost surely, and there are
countably many $x$.

(b) $\E A_j(x)^2=\sum_ya_j(y)^2=\|a_j\|^2$ for every $x$, so $\E S_x=2\sum_j\|a_j\|^2=2g_0$.

(c) Write $D_j(x)=d_{(x,j)}$, extended by zero. Then
$\sum_bd_bA_b=\sum_yF(y)Z_y$ with $F(y)=\sum_{j,x}D_j(x)a_j(x-y)$, whose Fourier transform is
$\sum_j\hat D_j\overline{m_j}$. By Parseval and Cauchy--Schwarz in $j$,
\[
 \operatorname{Var}\Bigl(\sum_bd_bA_b\Bigr)=\int_{\T^3}\Bigl|\sum_j\hat D_j(k)\overline{m_j(k)}\Bigr|^2\frac{dk}{(2\pi)^3}
 \le\int_{\T^3}\frac{\sum_j|\hat D_j(k)|^2}{D(k)}\,\frac{dk}{(2\pi)^3}.
\]
Split at $|k|_\infty=1/\ell$. Each $D_j$ is supported on at most $\ell^2(\ell+1)\le2\ell^3$ sites, so
$|\hat D_j(k)|^2\le2\ell^3\|D_j\|^2$ and $\sum_j|\hat D_j(k)|^2\le2\ell^3|d|^2$; by~\eqref{s9:Dlower} and polar
coordinates,
\[
 \int_{|k|_\infty\le1/\ell}\frac{dk}{(2\pi)^3D(k)}\le\frac{\pi^2}4\int_{|k|_2\le\sqrt3/\ell}\frac{dk}{(2\pi)^3|k|_2^2}
 =\frac{\pi^2}{4}\cdot\frac{4\pi\sqrt3/\ell}{8\pi^3}=\frac{\sqrt3}{8\ell}.
\]
On $|k|_\infty>1/\ell$, \eqref{s9:Dlower} gives $D(k)^{-1}\le\pi^2\ell^2/4$, and Parseval gives
$\int\sum_j|\hat D_j|^2dk/(2\pi)^3=|d|^2$. The total is at most $(\sqrt3/4+\pi^2/4)\ell^2|d|^2\le3\ell^2|d|^2$.
\end{proof}

\begin{lemma}[Summation by parts]\label{s9:lem:sbp}
On the event of Lemma~\ref{s9:lem:bondfield}(a), for every finitely supported $\psi$,
\[
 \Bigl|\sum_xZ_x|\psi(x)|^2\Bigr|\le\sqrt{2\mathcal E(\psi)}\Bigl(\sum_xS_x|\psi(x)|^2\Bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
By~\eqref{s9:sbp} with $f=|\psi|^2$ and $a=A$, the left side is
$|\sum_{(x,j)}A_j(x)(|\psi(x+\mathbf e_j)|^2-|\psi(x)|^2)|$. Since
$\bigl||\psi(x+\mathbf e_j)|^2-|\psi(x)|^2\bigr|\le|(\nabla\psi)(x,j)|(|\psi(x+\mathbf e_j)|+|\psi(x)|)$,
Cauchy--Schwarz gives the bound
$\mathcal E(\psi)^{1/2}\bigl(2\sum_{(x,j)}A_j(x)^2(|\psi(x+\mathbf e_j)|^2+|\psi(x)|^2)\bigr)^{1/2}$, and
$\sum_{(x,j)}A_j(x)^2(|\psi(x+\mathbf e_j)|^2+|\psi(x)|^2)=\sum_yS_y|\psi(y)|^2$.
\end{proof}

\subsection{Blocks and the good event}\label{s9:sec:good}

\begin{lemma}[Poincar\'e inequality on a cube]\label{s9:lem:poincare}
Let $Q\subset\Z^3$ be a cube of side $\ell$, $f:Q\to\C$, $\bar f=\ell^{-3}\sum_Qf$, and let $\mathcal E_Q(f)$ be
the sum of $|f(x)-f(y)|^2$ over the bonds with both endpoints in $Q$. Then
$\sum_{x\in Q}|f(x)-\bar f|^2\le\ell^2\mathcal E_Q(f)$.
\end{lemma}

\begin{proof}
Take $Q=\{0,\dots,\ell-1\}^3$. For $x,y\in Q$ let $\gamma(x,y)$ be the lattice path in $Q$ that changes the first
coordinate from $x_1$ to $y_1$, then the second, then the third; its length is $|x-y|_1\le3(\ell-1)$, so
$|f(x)-f(y)|^2\le3(\ell-1)\sum_{b\in\gamma(x,y)}|\nabla f(b)|^2$. A bond in direction $1$ joining
$(p,q_2,q_3)$ to $(p+1,q_2,q_3)$ lies on $\gamma(x,y)$ only if $(x_2,x_3)=(q_2,q_3)$ and $p$ lies between $x_1$ and
$y_1-1$ (or between $y_1$ and $x_1-1$); this allows at most $2(p+1)(\ell-1-p)\le\ell^2/2$ choices of $(x_1,y_1)$ and
$\ell^2$ of $(y_2,y_3)$. The same count, $\ell^4/2$, holds in directions $2$ and $3$. Hence
\[
 \sum_{x\in Q}|f(x)-\bar f|^2=\frac1{2\ell^3}\sum_{x,y\in Q}|f(x)-f(y)|^2
 \le\frac{3(\ell-1)}{2\ell^3}\cdot\frac{\ell^4}2\,\mathcal E_Q(f)\le\ell^2\mathcal E_Q(f).\qedhere
\]
\end{proof}

\emph{Parameters.} Fix $\varepsilon\in(0,1]$ and $\sigma\in(0,1/2]$, and put
\begin{equation}\label{s9:params}
\begin{gathered}
 \theta=\frac\varepsilon{16},\quad\tau=\frac\varepsilon8,\quad R=\lceil\sigma^{-3}\rceil,\quad
 \ell=\Bigl\lceil\frac{163840}{\varepsilon^2}\log R\Bigr\rceil,\quad M=120\log R,\\
 \alpha_\sigma=\sigma\ell\sqrt{240\,(1+16/\varepsilon)\log R}.
\end{gathered}
\end{equation}
Thus $R\ge8$ and $\tau^2\ell/64\ge40\log R$. Let $\mathcal Q$ be the set of cubes $Q_k=\ell k+\{0,\dots,\ell-1\}^3$,
$k\in\Z^3$, that meet $\Lambda_R$.

\begin{gdefinition}[Good event]\label{s9:def:good}
$\mathcal G_\sigma$ is the event on which the identity of Lemma~\ref{s9:lem:bondfield}(a) holds and, for every
$Q\in\mathcal Q$,
\[
 \sum_{x\in Q}S_x\le(2g_0+\tau)\ell^3\qquad\text{and}\qquad\max_{x\in Q}S_x\le M .
\]
\end{gdefinition}

The event $\mathcal G_\sigma$ is invariant under $Z\mapsto-Z$, which maps $A$ to $-A$ and preserves every $S_x$.

\begin{lemma}[Probability of the good event]\label{s9:lem:good}
If $2\ell+1\le R$, then $\Prob(\mathcal G_\sigma^c)\le R^{-30}$.
\end{lemma}

\begin{proof}
Fix $Q\in\mathcal Q$. The vector $Y=(A_b)$, indexed by the $6\ell^3$ pairs (site $x\in Q$, bond $b$ at $x$), is
centred Gaussian with covariance matrix $C_Q$ and $\sum_{x\in Q}S_x=|Y|^2$. Diagonalizing $C_Q$, $|Y|^2$ has the law
of $\sum_i\lambda_i\xi_i^2$ with $\xi_i$ independent standard Gaussians and $\lambda_i\ge0$ the eigenvalues of
$C_Q$. Here $\sum_i\lambda_i=\E|Y|^2=2g_0\ell^3$. Each bond occurs at most twice in $Y$, so for $c\in\R^{6\ell^3}$,
$c^{\mathsf T}C_Qc=\operatorname{Var}(\sum_b\tilde c_bA_b)$ with $|\tilde c|^2\le2|c|^2$, and
Lemma~\ref{s9:lem:bondfield}(c) gives $\max_i\lambda_i=\|C_Q\|\le6\ell^2$. Hence
$\sum_i\lambda_i^2\le6\ell^2\cdot2g_0\ell^3\le4\ell^5$, using $g_0<1/3$. By Lemma~1 of Laurent and
Massart~\cite{LaurentMassart2000}, for $t>0$,
\[
 \Prob\Bigl(|Y|^2\ge2g_0\ell^3+2\bigl(\textstyle\sum_i\lambda_i^2\bigr)^{1/2}\sqrt t+2\max_i\lambda_i\,t\Bigr)\le e^{-t}.
\]
With $t=\tau^2\ell/64$ the threshold is at most $2g_0\ell^3+4\ell^{5/2}\sqrt t+12\ell^2t
\le2g_0\ell^3+\tau\ell^3/2+3\tau^2\ell^3/16<(2g_0+\tau)\ell^3$, so
$\Prob(\sum_{x\in Q}S_x>(2g_0+\tau)\ell^3)\le e^{-\tau^2\ell/64}\le R^{-40}$.

If $S_x>M$, one of the six squares in $S_x$ exceeds $M/6$; each is the square of a centred Gaussian of variance at
most $g_0<0.2528$ by Lemma~\ref{s9:lem:bondfield}(b), so
$\Prob(S_x>M)\le12e^{-M/(12\cdot0.2528)}\le12e^{-M/3.04}\le12R^{-39}$.

In each coordinate at most $(2R-1)/\ell+2\le2R+1$ intervals $\ell k_i+\{0,\dots,\ell-1\}$ meet $[-R,R]$, so
$|\mathcal Q|\le27R^3$; the cubes of $\mathcal Q$ lie in $\Lambda_{R+\ell}$, which has
$(2R+2\ell+1)^3\le27R^3$ sites. A union bound gives
$\Prob(\mathcal G_\sigma^c)\le27R^3R^{-40}+27R^3\cdot12R^{-39}\le351R^{-36}\le R^{-30}$, since $R^6\ge8^6$.
\end{proof}

\begin{proposition}[Spectral confinement on the good event]\label{s9:prop:confine}
Suppose $2\ell+1\le R$ and $\alpha_\sigma\le\varepsilon/12$. On $\mathcal G_\sigma$, for every nonempty
$W\subset\Lambda_R$,
\[
 \sigma(H_W)\subset\bigl[-6-(g_0+\tfrac\varepsilon2)\sigma^2,\ 6+(g_0+\tfrac\varepsilon2)\sigma^2\bigr].
\]
\end{proposition}

\begin{proof}
Let $\psi\in\ell^2(W)$, $\|\psi\|=1$, extended by zero to $\Z^3$, and $\mathcal E=\mathcal E(\psi)$. For each
$Q\in\mathcal Q$ write $\psi=m_Q+\phi_Q$ on $Q$, with $m_Q$ the mean of $\psi$ over $Q$. Using
$|u+v|^2\le(1+\theta)|u|^2+(1+\theta^{-1})|v|^2$, the two bounds defining $\mathcal G_\sigma$,
$\ell^3|m_Q|^2\le\sum_Q|\psi|^2$ and Lemma~\ref{s9:lem:poincare},
\[
 \sum_{x\in Q}S_x|\psi(x)|^2\le(1+\theta)(2g_0+\tau)\sum_{x\in Q}|\psi(x)|^2+(1+\theta^{-1})M\ell^2\mathcal E_Q(\psi).
\]
The cubes are disjoint and cover the support of $\psi$, and their interior bond sets are disjoint, so summing over
$Q\in\mathcal Q$,
\begin{equation}\label{s9:load}
 \sum_xS_x|\psi(x)|^2\le B+K\mathcal E,\qquad B=(1+\theta)(2g_0+\tau),\quad K=(1+\theta^{-1})M\ell^2 .
\end{equation}
By Lemma~\ref{s9:lem:sbp}, \eqref{s9:load} and $\sqrt{B+K\mathcal E}\le\sqrt B+\sqrt{K\mathcal E}$, and since
$\sigma\sqrt{2K}=\alpha_\sigma$,
\[
 \mathcal E\pm\sigma\sum_xZ_x|\psi(x)|^2\ge(1-\alpha_\sigma)\mathcal E-\sigma\sqrt{2B}\sqrt{\mathcal E}
 \ge-\frac{\sigma^2B}{2(1-\alpha_\sigma)} .
\]
Now $B/2=(1+\varepsilon/16)(g_0+\varepsilon/16)\le g_0+\frac{67}{768}\varepsilon$ (as $g_0<1/3$, $\varepsilon\le1$),
and $(1-\alpha_\sigma)^{-1}\le1+2\alpha_\sigma$, so
$B/(2(1-\alpha_\sigma))\le g_0+\frac{67}{768}\varepsilon+2\alpha_\sigma(\frac13+\frac{67}{768})
\le g_0+\frac{67}{768}\varepsilon+\frac\varepsilon{12}<g_0+\frac\varepsilon2$. Hence
$\mathcal E\pm\sigma\sum_xZ_x|\psi(x)|^2\ge-(g_0+\varepsilon/2)\sigma^2$ for both signs.

Since $\psi$ vanishes off $W$, $\langle\psi,H_W\psi\rangle=\langle\psi,(-\mathrm{Adj}+\sigma\diag(Z))\psi\rangle
=\mathcal E(\psi)-6+\sigma\sum_xZ_x|\psi(x)|^2$, which gives the lower bound. For the upper bound let
$P=\diag((-1)^{x_1+x_2+x_3})$; then $P\,\mathrm{Adj}\,P=-\mathrm{Adj}$, and with $\varphi=P\psi$, $|\varphi|=|\psi|$,
\[
 \langle\psi,H_W\psi\rangle=6-\Bigl(\mathcal E(\varphi)-\sigma\sum_xZ_x|\varphi(x)|^2\Bigr)\le6+(g_0+\varepsilon/2)\sigma^2 .\qedhere
\]
\end{proof}

\subsection{The finite-volume criterion}\label{s9:sec:criterion}
We use~\cite[Theorem~1.1]{ASFH2001} in the following form. Its operators are $T+\lambda V$ on $\ell^2(\Z^d)$ with
$T=\mathrm{Adj}$ and $V(x)$ independent with a common law satisfying the regularity condition $R_1(\tau_0)$:
$\rho(a-\delta,a+\delta)\le C\delta^{\tau_0}$. The standard Gaussian satisfies $R_1(1)$ with $C=1$. The parity
unitary $P$ maps $H_\sigma$ to $P H_\sigma P=\mathrm{Adj}+\sigma\diag(Z)$, of this form with $\lambda=\sigma$ and
$V=Z$, and changes each Green function entry only by the sign $(-1)^{|x|_1+|y|_1}$; all quantities below involve
only moduli of Green function entries and are therefore the same for both operators. For $0<s<1$ let $C_s<\infty$ be
the constant of~\cite[(1.8)]{ASFH2001} for the standard Gaussian law (finite by~\cite[Lemma~B.1]{ASFH2001}). By
\cite[Lemma~2.1]{ASFH2001}, for every finite $W\subset\Z^3$, all $x,y$ and all $z\in\C$,
\begin{equation}\label{s9:apriori}
 \E|G_W(x,y;z)|^s\le C_s\sigma^{-s}.
\end{equation}
For the box $\Lambda=\Lambda_R$, let $\Gamma(\Lambda)$ be the set of ordered pairs $\langle u,u'\rangle$ with
$u\in\Lambda$, $u'\notin\Lambda$, $|u-u'|_1=1$, and $\Lambda^+=\Lambda_{R+1}$. Then $|\Gamma(\Lambda)|=6(2R+1)^2$ and
$|\Gamma(\Lambda^+)|=6(2R+3)^2$. The criterion~\cite[(1.9)]{ASFH2001} reads
\begin{equation}\label{s9:asfh}
 b(\Lambda,z):=\sup_{W\subset\Lambda}\ \frac{|\Gamma(\Lambda^+)|\,C_s}{\sigma^s}
 \sum_{\langle u,u'\rangle\in\Gamma(\Lambda)}\E|G_W(0,u;z)|^s<1 .
\end{equation}
(In~\cite{ASFH2001} the operator $H_{W;\omega}$ acts on all of $\ell^2(\Z^3)$ with the hopping outside $W$ removed;
its $(0,u)$ entry is $G_W(0,u;z)$ for $0,u\in W$ and vanishes otherwise, since $0\ne u$.)

\begin{proposition}[The criterion holds uniformly on the tails]\label{s9:prop:criterion}
For every $\varepsilon\in(0,1]$ there is $\sigma_\varepsilon\in(0,1/2]$ such that for every
$\sigma\in(0,\sigma_\varepsilon)$, with $s=1/4$ and $R=\lceil\sigma^{-3}\rceil$, one has $b(\Lambda_R,z)\le1/2$ for
every $z\in\C$ with $\operatorname{Re}z\in U_{\varepsilon,\sigma}$.
\end{proposition}

\begin{proof}
By~\eqref{s9:params}, $\ell=O(\varepsilon^{-2}\log\sigma^{-1})$ and $\alpha_\sigma=O_\varepsilon(\sigma(\log\sigma^{-1})^{3/2})$,
while $R\ge\sigma^{-3}$. Choose $\sigma_\varepsilon\le1/2$ so small that for $\sigma<\sigma_\varepsilon$: $2\ell+1\le R$,
$\alpha_\sigma\le\varepsilon/12$, and
\begin{equation}\label{s9:smallness}
 2916\,C_{1/4}\Bigl(\bigl(4/\varepsilon\bigr)^{1/4}\sigma^{-51/4}e^{-\varepsilon/(192\sigma)}+C_{1/2}^{1/2}\sigma^{65/2}\Bigr)\le\frac12 .
\end{equation}
Fix such $\sigma$, $z$ with $\operatorname{Re}z\in U_{\varepsilon,\sigma}$, $W\subset\Lambda_R$ and
$\langle u,u'\rangle\in\Gamma(\Lambda_R)$; then $|u|_\infty=R$, so $|u|_1\ge R$. We may assume $0,u\in W$.

\emph{On $\mathcal G_\sigma$.} By Proposition~\ref{s9:prop:confine} and $|\operatorname{Re}z|>6+(g_0+\varepsilon)\sigma^2$,
$\operatorname{dist}(z,\sigma(H_W))\ge\Delta:=\varepsilon\sigma^2/2\le1$. The bound of Lemma~\ref{s8:lem:ct} is
decreasing in the distance, so
$|G_W(0,u;z)|\le(2/\Delta)\exp(-\Delta R/24)$, and since $\sigma^2R\ge\sigma^{-1}$,
\[
 \E\bigl[|G_W(0,u;z)|^{1/4};\mathcal G_\sigma\bigr]\le\Bigl(\frac4{\varepsilon\sigma^2}\Bigr)^{1/4}e^{-\varepsilon/(192\sigma)}.
\]

\emph{On $\mathcal G_\sigma^c$.} By Cauchy--Schwarz, \eqref{s9:apriori} with $s=1/2$, and Lemma~\ref{s9:lem:good},
\[
 \E\bigl[|G_W(0,u;z)|^{1/4};\mathcal G_\sigma^c\bigr]\le\bigl(\E|G_W(0,u;z)|^{1/2}\bigr)^{1/2}\Prob(\mathcal G_\sigma^c)^{1/2}
 \le C_{1/2}^{1/2}\sigma^{-1/4}R^{-15}\le C_{1/2}^{1/2}\sigma^{-1/4}\sigma^{45}.
\]
Since $R\le\sigma^{-3}+1$ and $\sigma^{-3}\ge8$, $2R+3\le3\sigma^{-3}$ and
$|\Gamma(\Lambda^+)|\,|\Gamma(\Lambda)|\le36(2R+3)^4\le2916\sigma^{-12}$. Summing the two parts over
$\Gamma(\Lambda_R)$ and multiplying by $|\Gamma(\Lambda^+)|C_{1/4}\sigma^{-1/4}$ gives exactly the left side
of~\eqref{s9:smallness} as an upper bound for every term of the supremum in~\eqref{s9:asfh}.
\end{proof}

\subsection{Proof of Theorem~\ref{s2:thmB}}\label{s9:sec:proofB}
For $\varepsilon>1$, $U_{\varepsilon,\sigma}\subset U_{1,\sigma}$, so we may take $\sigma_\varepsilon=\sigma_1$;
assume $\varepsilon\le1$ and $\sigma<\sigma_\varepsilon$ from Proposition~\ref{s9:prop:criterion}. Put $s=1/4$ and
$U=U_{\varepsilon,\sigma}$.

\emph{Finite volumes, $\im z\ne0$.} For each $z$ with $\operatorname{Re}z\in U$, $\im z\ne0$, the hypothesis of
\cite[Theorem~1.1]{ASFH2001} holds with $b(\Lambda_R,z)\le1/2$, and the theorem gives
$\E|G_{\Omega'}(x,y;z)|^s\le Ae^{-\mu|x-y|}$ for every region $\Omega'$, in particular every finite one, with $A$
and $\mu$ depending on $z$ only through the bound on $b$. Concretely, its proof
\cite[(2.23)--(2.24)]{ASFH2001} iterates a decoupling inequality in which each step gains the factor
$b(\Lambda_R,z)\le1/2$ and starts from~\eqref{s9:apriori}; it gives $A=2C_s\sigma^{-s}$ and $\mu=(\log2)/D_R$,
$D_R=\sup\{|u|:u\in\Lambda_{R+1}\}$, the same for all such $z$. The norm $|\cdot|$ on $\Z^3$ used there is
equivalent to $|\cdot|_1$ with $|x|\ge|x|_1/3$ for each of the $\ell^1$, $\ell^2$ and $\ell^\infty$ norms; replacing
$\mu$ by $\mu/3$ we obtain~\eqref{s2:fmb} with $|x-y|_1$.

\emph{Real energies.} Fix $E\in U$ and a finite region $\Omega'$. For every $\eta>0$, site averaging gives
\[
 \Prob\!\left(E\in\sigma(H_{\Omega'})\right)
 \le \frac{2\eta|\Omega'|}{\sigma\sqrt{2\pi}}.
\]
Letting $\eta$ decrease to zero shows that the real-energy inverse exists almost surely. Its matrix elements are limits of those at $E+i\eta$. Fatou's lemma transfers~\eqref{s2:fmb} with the same constants and $s=1/4$.

\emph{Infinite volume.} For $\im z\ne0$, Lemma~\ref{s8:lem:operator}(b) gives
$G(x,y;z)=\lim_nG_{\Lambda_n}(x,y;z)$ for every $\omega$ (the operator $H_n$ there is $H_{\Lambda_n}$ on
$\ell^2(\Lambda_n)$ and $0$ on the complement), and Fatou's lemma gives~\eqref{s2:fmb} for $\Omega'=\Z^3$.

\emph{Eigenfunction correlators.} We apply~\cite[Theorem~A.1]{ASFH2001} with $F=U$, which that theorem allows to be
unbounded. Its hypotheses hold: the hopping is nearest neighbour and bounded; $\E|\sigma Z_x|^{\delta}<\infty$ for
every $\delta\in(0,1)$; the conditional law of $\sigma Z_x$ given all other matrix elements has the density
$\rho_\sigma$, bounded by $(2\pi)^{-1/2}\sigma^{-1}$; and~\cite[(A.3)]{ASFH2001} is the finite-volume real-energy
bound just proved. Its proof reduces the claim to the finite-volume estimate~\cite[(A.6)]{ASFH2001},
$\E|\mu^{x,y}_{\Lambda}|(F)\le C(\sup_{E\in F}\E|G_\Lambda(x,y;E)|^s)^r$ with $C,r$ depending only on the two
regularity hypotheses, and passes to infinite volume through vague convergence of the spectral measures
$\mu^{x,y}_{\Lambda_n}$ to $\mu^{x,y}$ and Fatou's lemma. For our unbounded $H_\sigma$ the vague convergence holds
for every $\omega$: $\langle\delta_x,f(H_n)\delta_y\rangle\to\langle\delta_x,f(H_\sigma)\delta_y\rangle$ for bounded
continuous $f$ by Lemma~\ref{s8:lem:operator}(b) and~\cite[Theorem~6.31]{Teschl2009}. For open $U$,
$|\mu|(U)=\sup\{|\int f\,d\mu|:f\in C_c(U),\ |f|\le1\}$, and a countable family of such $f$ suffices; hence
$|\mu^{x,y}|(U)\le\liminf_n|\mu^{x,y}_{\Lambda_n}|(U)$, the left side is measurable, and
\begin{equation}\label{s9:correlator}
 \E\,|\mu^{x,y}|(U)\le A'e^{-\mu'|x-y|_1}\qquad(x,y\in\Z^3)
\end{equation}
with $A'=CA^r$, $\mu'=r\mu$. Since
$|\langle\delta_x,e^{-itH_\sigma}\chi_U(H_\sigma)\delta_y\rangle|=|\int_Ue^{-itE}\mu^{x,y}(dE)|\le|\mu^{x,y}|(U)$ for
every $t$, the dynamical bound of Theorem~\ref{s2:thmB} follows.

\emph{Pure point spectrum.} By~\eqref{s9:correlator}, almost surely
$\sum_y\sup_t|\langle\delta_y,e^{-itH_\sigma}\chi_U(H_\sigma)\delta_x\rangle|<\infty$ for every $x$. Each term is at
most $1$, so
\[
 \sup_{t}\bigl\|(1-\mathbf 1_{\Lambda_k})e^{-itH_\sigma}\chi_U(H_\sigma)\delta_x\bigr\|^2
 \le\sum_{y\notin\Lambda_k}\sup_t|\langle\delta_y,e^{-itH_\sigma}\chi_U(H_\sigma)\delta_x\rangle|\xrightarrow[k\to\infty]{}0 .
\]
The projections $\mathbf 1_{\Lambda_k}$ have finite rank and converge strongly to the identity, so the RAGE
theorem~\cite[Theorem~5.7]{Teschl2009} gives $\chi_U(H_\sigma)\delta_x\in\mathcal H_{\mathrm{pp}}(H_\sigma)$ for every
$x$. As $\mathcal H_{\mathrm{pp}}$ is closed, $\chi_U(H_\sigma)\ell^2(\Z^3)\subset\mathcal H_{\mathrm{pp}}(H_\sigma)$.
By Lemma~\ref{s8:lem:spectrum}, $U\subset\sigma(H_\sigma)$ almost surely; so the spectrum in $U$ is pure point and
fills $U$, and the eigenvalues are dense in $U$. \qed

\begin{gremark}[Scope of the tail estimate]\label{s9:rem:scope}
Joint Gaussianity gives the block concentration in Lemma~\ref{s9:lem:good}. The one-dimensional Gaussian tails bound the largest local load, and the bounded one-site density supplies the Wegner and a priori fractional-moment estimates. Together these place an upper bound on the outer transport edge. A matching lower bound at order $\sigma^2$ remains open. For bounded centred site potentials, Elgart obtains localization in a sharper window determined by the second-order self-energy~\cite{Elgart2009}.

\end{gremark}

\subsection{Transport edges}\label{s9:sec:transport}

We recall the definitions of Germinet and Klein~\cite{GerminetKlein2004} for a lattice operator, transported to
$H_\sigma$ by the shift $H_\sigma+6=-\Delta+\sigma\diag(Z)$, where $-\Delta=6-\mathrm{Adj}$ is the discrete
Laplacian; every notion below is covariant under this energy shift, and we state it directly for $H_\sigma$. Let
$\langle y\rangle=(1+|y|_2^2)^{1/2}$, and let $C^\infty_{c,+}(I)$ be the nonnegative smooth functions with compact
support in an open interval $I$. For $X\in C^\infty_{c,+}(\R)$, $n\ge0$, $t\in\R$ and $T>0$,
\begin{gather*}
 M_\omega(n,X,t)=\sum_{y}\langle y\rangle^n\bigl|\bigl(e^{-itH_\sigma}X(H_\sigma)\delta_0\bigr)(y)\bigr|^2,\\
 \mathcal M(n,X,T)=\frac2T\int_0^\infty e^{-2t/T}\,\E M_\omega(n,X,t)\,dt
\end{gather*}
(on the lattice $\chi_0$ is the projection onto $\delta_0$, and~\cite[(2.9)]{GerminetKlein2004} is the
Hilbert--Schmidt norm written out). The lower transport exponents are
$\beta(n,X)=\liminf_{T\to\infty}\log\mathcal M(n,X,T)/(n\log T)$ (set to $0$ if $X(H_\sigma)=0$),
$\beta(n,I)=\sup_{X\in C^\infty_{c,+}(I)}\beta(n,X)$, $\beta(n,E)=\inf_{I\ni E}\beta(n,I)$ and
$\beta(E)=\sup_n\beta(n,E)\in[0,1]$. The operator exhibits \emph{strong HS-dynamical localization} in an open
interval $I$ if
\[
 \E\sup_{t\in\R}M_\omega(n,X,t)<\infty\qquad\text{for all }X\in C^\infty_{c,+}(I)\text{ and }n\ge0.
\]
With
$\Sigma=\R$ the almost sure spectrum (Lemma~\ref{s8:lem:spectrum}),
\begin{gather*}
 \Sigma_{\mathrm{SI}}=\{E\in\Sigma:\ \text{strong HS-dynamical localization in some open interval }I\ni E\},\\
 \Sigma_{\mathrm{MT}}=\{E\in\R:\beta(E)>0\}
\end{gather*}
\cite[Definitions~2.4, 2.5, 2.7]{GerminetKlein2004}. $\Sigma_{\mathrm{SI}}$ is open. A \emph{transport mobility
edge} is an endpoint, lying in $\Sigma$, of a connected component of $\Sigma_{\mathrm{SI}}$.

\begin{lemma}[Hypotheses of Germinet--Klein]\label{s9:lem:gkhyp}
For every $\sigma>0$ and every bounded open interval $I$, $H_\sigma+6$ satisfies the hypotheses
of~\cite[Theorems~2.8 and~2.10]{GerminetKlein2004} on $I$ in the lattice setting of~\cite[Remark~2.1]{GerminetKlein2004}.
Consequently $\Sigma_{\mathrm{SI}}\cap\Sigma_{\mathrm{MT}}=\emptyset$, $\Sigma_{\mathrm{SI}}\cup\Sigma_{\mathrm{MT}}=\R$,
and $\beta(E)\ge1/6$ for every $E\in\Sigma_{\mathrm{MT}}$.
\end{lemma}

\begin{proof}
Remark~2.1 of~\cite{GerminetKlein2004} covers $-\Delta+V_\omega$ on $\ell^2(\Z^d)$ for a real-valued process
$V_\omega$ subject to $\Z^d$-ergodicity (E) and independence at a distance (IAD); the regularity condition (R) of the
continuum is not needed. Here $V=\sigma Z$ with $\Omega=\R^{\Z^3}$ and the product measure: the shifts $\tau_y$ are
measure preserving and ergodic (they are mixing on a product space), and values on disjoint sets are independent.
Self-adjointness and measurability are Lemma~\ref{s8:lem:operator}. The Wegner estimate~\cite[(2.8)]{GerminetKlein2004}
on every interval: the Dirichlet restriction of $-\Delta+\sigma Z$ to a box $\Lambda$ is
$(6-\mathrm{Adj}_\Lambda)+\sigma\diag(Z)$, and~\eqref{s8:averaging} applied at each site of $\Lambda$ with
$\rho=\rho_\sigma$, together with $\Prob(\operatorname{dist}(\sigma(h),E)\le\eta)\le\E\tr\chi_{[E-\eta,E+\eta]}(h)$,
gives $\Prob(\operatorname{dist}(\sigma(H_{x,L}),E)\le\eta)\le2(2\pi)^{-1/2}\sigma^{-1}\eta L^3$ for boxes of side
$L$ (at most $L^3$ sites), so $Q_E=2(2\pi)^{-1/2}\sigma^{-1}$ for all $E$. Theorem~2.8 of~\cite{GerminetKlein2004}
on $I_k=(-k,k)$ gives $\Sigma^{I_k}_{\mathrm{SI}}\cap\Sigma^{I_k}_{\mathrm{MT}}=\emptyset$ and
$\Sigma^{I_k}_{\mathrm{SI}}\cup\Sigma^{I_k}_{\mathrm{MT}}=\Sigma\cap I_k$; Theorem~2.10 gives $\beta(E)\ge1/(2d)=1/6$
on $\Sigma^{I_k}_{\mathrm{MT}}$. Take the union over $k$.
\end{proof}

\begin{lemma}[Strong dynamical localization excludes continuous spectrum]\label{s9:lem:sipp}
If $H_\sigma$ exhibits strong HS-dynamical localization in an open interval $I$, then almost surely
$\chi_I(H_\sigma)\ell^2(\Z^3)\subset\mathcal H_{\mathrm{pp}}(H_\sigma)$, and in particular
$\sigma_\ac(H_\sigma)\cap I=\emptyset$.
\end{lemma}

\begin{proof}
Let $X\in C^\infty_{c,+}(I)$ and $x\in\Z^3$. By Lemma~\ref{s8:lem:operator}(c),
$\langle\delta_y,f(H_{\sigma,\omega})\delta_x\rangle=\langle\delta_{y-x},f(H_{\sigma,\tau_{-x}\omega})\delta_0\rangle$,
and $\tau_{-x}$ preserves $\Prob$, so
$\E\sup_t\sum_y\langle y-x\rangle^2|\langle\delta_y,e^{-itH_\sigma}X(H_\sigma)\delta_x\rangle|^2=\E\sup_tM_\omega(2,X,t)<\infty$.
Hence almost surely $\sup_t\|(1-\mathbf 1_{\Lambda_k})e^{-itH_\sigma}X(H_\sigma)\delta_x\|^2\le C_\omega(1+(k-|x|_\infty)^2)^{-1}$
for $k>|x|_\infty$, which tends to $0$, and~\cite[Theorem~5.7]{Teschl2009} gives
$X(H_\sigma)\delta_x\in\mathcal H_{\mathrm{pp}}$. Choose $X_j\in C^\infty_{c,+}(I)$ with $0\le X_j\le1$ and
$X_j\uparrow\mathbf 1_I$ pointwise; then $X_j(H_\sigma)\delta_x\to\chi_I(H_\sigma)\delta_x$ by dominated
convergence for the spectral measure. Intersecting the countably many events, almost surely
$\chi_I(H_\sigma)\delta_x\in\mathcal H_{\mathrm{pp}}$ for all $x$, and the closed span is
$\chi_I(H_\sigma)\ell^2(\Z^3)$. Then $\chi_I(H_\sigma)$ vanishes on $\mathcal H_\ac$, so the open set $I$ does not
meet $\sigma_\ac(H_\sigma)$.
\end{proof}

\begin{lemma}[Symmetry]\label{s9:lem:symmetry}
$\beta(-E)=\beta(E)$ for every $E$, and $\Sigma_{\mathrm{SI}}=-\Sigma_{\mathrm{SI}}$,
$\Sigma_{\mathrm{MT}}=-\Sigma_{\mathrm{MT}}$.
\end{lemma}

\begin{proof}
With $P$ as in Proposition~\ref{s9:prop:confine}, $PH_{\sigma,\omega}P=\mathrm{Adj}+\sigma\diag(\omega)=-H_{\sigma,-\omega}$.
For bounded Borel $f$ put $\tilde f(E)=f(-E)$; then $f(H_{\sigma,\omega})=P\tilde f(H_{\sigma,-\omega})P$. With
$f(E)=e^{-itE}X(E)$ this gives $M_\omega(n,X,t)=M_{-\omega}(n,\tilde X,-t)$, since $P$ commutes with
$\langle\cdot\rangle$ and fixes $\delta_0$ up to sign. The operator $H_{\sigma,-\omega}$ has real matrix
elements, so complex conjugation commutes with it and with $\tilde X(H_{\sigma,-\omega})$; hence
$M_{-\omega}(n,\tilde X,-t)=M_{-\omega}(n,\tilde X,t)$. As $\omega\mapsto-\omega$ preserves $\Prob$,
$\E M(n,X,t)=\E M(n,\tilde X,t)$ for all $t$, and $\E\sup_tM_\omega(n,X,t)=\E\sup_tM_\omega(n,\tilde X,t)$. Since
$X\mapsto\tilde X$ maps $C^\infty_{c,+}(I)$ onto $C^\infty_{c,+}(-I)$, all the definitions are symmetric.
\end{proof}

\subsection{Proof of Corollary~\ref{s2:corC}}\label{s9:sec:proofC}
Let $J\subset(-6,6)$ be a compact interval with nonempty interior, $\varepsilon>0$, and
$\sigma<\min\{\sigma_0(J),\sigma_\varepsilon\}$. Write $E_\varepsilon=6+(g_0+\varepsilon)\sigma^2$.

\emph{Upper confinement.} Let $E\in U_{\varepsilon,\sigma}$ and let $I\ni E$ be a bounded open interval with
$\bar I\subset U_{\varepsilon,\sigma}$. For $X\in C^\infty_{c,+}(I)$, $|\langle\delta_y,e^{-itH_\sigma}X(H_\sigma)\delta_0\rangle|
\le\|X\|_\infty|\mu^{y,0}|(U_{\varepsilon,\sigma})$ and this modulus is at most $\|X\|_\infty$, so by~\eqref{s9:correlator}
\[
 \E\sup_tM_\omega(n,X,t)\le\|X\|_\infty^2\sum_y\langle y\rangle^n\E|\mu^{y,0}|(U_{\varepsilon,\sigma})
 \le\|X\|_\infty^2A'\sum_y\langle y\rangle^ne^{-\mu'|y|_1}<\infty .
\]
Hence $U_{\varepsilon,\sigma}\subset\Sigma_{\mathrm{SI}}$, and by Lemma~\ref{s9:lem:gkhyp},
$\Sigma_{\mathrm{MT}}\subset[-E_\varepsilon,E_\varepsilon]$. As the complement of the open set $\Sigma_{\mathrm{SI}}$,
$\Sigma_{\mathrm{MT}}$ is closed, hence compact.

\emph{Lower inclusion.} Let $E\in J$ and suppose $E\in\Sigma_{\mathrm{SI}}$, with strong HS-dynamical localization
in an open interval $I\ni E$. Since $J$ is an interval with nonempty interior, $I$ contains an open interval
$I'\subset\operatorname{int}J$. By Lemma~\ref{s9:lem:sipp}, almost surely
$\chi_{I'}(H_\sigma)\delta_0\in\mathcal H_{\mathrm{pp}}$. On the event $\Omega_\sigma$ of Theorem~\ref{s2:thmA},
$\chi_{I'}(H_\sigma)\delta_0\in\chi_J(H_\sigma)\ell^2\subset\mathcal H_\ac$ and
$\|\chi_{I'}(H_\sigma)\delta_0\|^2=\mu_0(I')>0$. A nonzero vector cannot lie in
$\mathcal H_\ac\cap\mathcal H_{\mathrm{pp}}=\{0\}$; this contradiction on an event of probability one shows
$E\notin\Sigma_{\mathrm{SI}}$, so $E\in\Sigma_{\mathrm{MT}}$ by Lemma~\ref{s9:lem:gkhyp}. By
Lemma~\ref{s9:lem:symmetry}, $-J\subset\Sigma_{\mathrm{MT}}$ as well. This proves (i).

\emph{(ii) and (iii).} (ii) is Lemma~\ref{s9:lem:gkhyp} together with the definition of $\Sigma_{\mathrm{MT}}$. The
compact set $\Sigma_{\mathrm{MT}}$ is nonempty, so $E_\trn(\sigma)=\max\Sigma_{\mathrm{MT}}$ exists and
$E_\trn(\sigma)\ge\max_{E\in J}|E|>0$. Since $E_\trn\notin\Sigma_{\mathrm{SI}}$ and $(E_\trn,\infty)\subset\Sigma_{\mathrm{SI}}$,
the connected component of $\Sigma_{\mathrm{SI}}$ containing $(E_\trn,\infty)$ is $(E_\trn,\infty)$, so $E_\trn$ is
a transport mobility edge; $\beta(E_\trn)\ge1/6$ by (ii), and $\beta=0$ on $(E_\trn,\infty)$. By
Lemma~\ref{s9:lem:symmetry} the same holds at $-E_\trn=\min\Sigma_{\mathrm{MT}}$.

\emph{(iv).} Every $E\in\Sigma_{\mathrm{SI}}$ lies in an open interval with rational endpoints on which strong
HS-dynamical localization holds (it is inherited by subintervals), so $\Sigma_{\mathrm{SI}}$ is a countable union of
such intervals. Lemma~\ref{s9:lem:sipp} and a countable intersection give, almost surely,
$\sigma_\ac(H_\sigma)\cap\Sigma_{\mathrm{SI}}=\emptyset$, that is $\sigma_\ac(H_\sigma)\subset\Sigma_{\mathrm{MT}}$.
With Theorem~\ref{s2:thmA}(ii), almost surely
$\max J\le\sup\sigma_\ac(H_\sigma)\le E_\trn(\sigma)\le E_\varepsilon$.

\emph{The limit.} $\Sigma_{\mathrm{MT}}(\sigma)$ is defined by $H_\sigma$ alone. Applying the above with $J=[-1,1]$
and $\varepsilon=1$ shows that $E_\trn(\sigma)$ is defined for all small $\sigma$. Given $b\in(1,6)$ and
$\varepsilon>0$, the choice $J=[-b,b]$ gives $b\le E_\trn(\sigma)\le6+(g_0+\varepsilon)\sigma^2$ for all
$\sigma<\min\{\sigma_0([-b,b]),\sigma_\varepsilon\}$. Hence $E_\trn(\sigma)\to6$ as $\sigma\downarrow0$. \qed

\appendix

\section{Imported results}\label{sA:sec:imported}

For each external input we give its hypotheses, the point at which it enters the proof, and a locator in the cited edition. Sections~\ref{sA:sec:readout}, \ref{gA:sec} and~\ref{sA6:sec:imported} cover the spectral arguments, the Gaussian trials and the deterministic matrix estimates, respectively.

\subsection{Inputs of Sections~\ref{s8:sec:readout} and~\ref{s9:sec:tails}}\label{sA:sec:readout}

\begin{enumerate}
\item[R1.] \emph{Teschl~\cite{Teschl2009}} (online edition of GSM~99; numbering as there).
 \begin{itemize}
 \item Lemma~2.16: $z\in\sigma(A)$ if there are unit vectors $\psi_n\in\mathcal D(A)$ with
 $\|(A-z)\psi_n\|\to0$, and conversely if $z$ is a boundary point of the resolvent set (every real spectral point
 of a self-adjoint operator is one). Used for the bounded operator $\mathrm{Adj}$ in Lemma~\ref{s8:lem:spectrum}.
 \item Lemma~6.17 (Weyl criterion for the essential spectrum, with an orthonormal, or weakly null, singular
 sequence). Used in Lemma~\ref{s8:lem:spectrum} with an orthonormal sequence in $c_{00}\subset\mathcal D(H_\sigma)$.
 \item Lemma~6.36: if $A_n,A$ are self-adjoint and $A_n\psi\to A\psi$ for all $\psi$ in a core of $A$, then
 $A_n\to A$ in the strong resolvent sense. Used in Lemma~\ref{s8:lem:operator}(b); the core $c_{00}$ is supplied
 by Lemma~\ref{s8:lem:operator}(a).
 \item Theorem~6.31: strong resolvent convergence implies $f(A_n)\to f(A)$ strongly for bounded continuous $f$.
 Used in the proof of Theorem~\ref{s2:thmB} (vague convergence of spectral measures).
 \item Theorem~5.7 (RAGE): for relatively compact $K_n\to\Id$ strongly,
 $\mathcal H_{\mathrm{pp}}=\{\psi:\lim_n\sup_{t\ge0}\|(\Id-K_n)e^{-itA}\psi\|=0\}$. Used with the finite-rank
 projections $K_n=\mathbf 1_{\Lambda_n}$ in Sections~\ref{s9:sec:proofB} and~\ref{s9:sec:transport}; the supremum
 over $t\ge0$ is dominated by our supremum over $t\in\R$.
 \item Theorem~3.23 and Corollary~3.25: boundary values $\lim_{\eta\downarrow0}F(E+i\eta)$ of the Borel transform
 of a finite measure exist and are finite for Lebesgue-a.e.\ $E$, and $\pi^{-1}\im F(E+i0)$ is the
 Radon--Nikodym derivative of the measure (the density of its absolutely continuous part) at a.e.\ $E$. Used in
 Section~\ref{s8:sec:readout} for the spectral measures $\mu_x$ of the self-adjoint $H_\sigma$.
 \end{itemize}
\item[R2.] \emph{Aizenman, Schenker, Friedrich, Hundertmark~\cite{ASFH2001}.} Setting: $H=T+\lambda V$ on
 $\ell^2(\Z^d)$, $T$ the nearest-neighbour hopping~(1.2), $V(x)$ i.i.d.\ with law $\rho$ satisfying $R_1(\tau_0)$,
 $\rho(a-\delta,a+\delta)\le C\delta^{\tau_0}$. Hypothesis check: $H_\sigma$ is unitarily equivalent through
 $P=\diag((-1)^{|x|_1})$ to $\mathrm{Adj}+\sigma\diag(Z)$, of this form with $\lambda=\sigma$, $\rho=N(0,1)$, which
 satisfies $R_1(1)$ with $C=1$; $P$ changes Green function entries only by signs. Only finite regions are used, so
 no self-adjointness question for the unbounded potential arises in the imported statements.
 \begin{itemize}
 \item (1.8) and Lemma~B.1: for $s<\tau_0$ the constant $C_s$ of (1.8) is finite; Lemma~B.1 bounds
 $\E[|G_\Lambda(x,y;z)|^s\mid(V_u)_{u\ne x,y}]$ for an arbitrary bounded self-adjoint deterministic part.
 \item Lemma~2.1: $\E|G_\Omega(x,y;z)|^s\le C_s\lambda^{-s}$ for every region $\Omega$ and $z\in\C$. Used as
 \eqref{s9:apriori} with $s=1/2$.
 \item Theorem~1.1, criterion (1.9) and conclusion (1.10); the constants are read off from (2.23)--(2.24) of its
 proof. Used in Proposition~\ref{s9:prop:criterion} and Section~\ref{s9:sec:proofB} with $s=1/4$ at nonreal $z$;
 real energies are reached by Fatou's lemma.
 \item Theorem~A.1, with Remark~1 after it and the finite-volume estimate (A.6) of its proof. Hypotheses: tempered
 (here nearest-neighbour, bounded) hopping; uniformly bounded $\delta$-moments of the potential
 ($\E|\sigma Z|^\delta<\infty$); conditional densities of the potential bounded ($\|\rho_\sigma\|_\infty=(2\pi)^{-1/2}\sigma^{-1}$,
 independence); the fractional-moment bound (A.3) for finite regions and all $E\in F$. The passage to infinite volume
 for the unbounded $H_\sigma$ is supplied by Lemma~\ref{s8:lem:operator}(b) and R1 (Theorem~6.31).
 \end{itemize}
\item[R3.] \emph{Germinet and Klein~\cite{GerminetKlein2004}.} Definitions~2.4, 2.5, 2.7 and the transport exponents
 (2.9)--(2.20); Remark~2.1 (lattice operators $-\Delta+V_\omega$ on $\ell^2(\Z^d)$ with a real-valued potential
 process satisfying (E) and (IAD); (R) is not required); the Wegner estimate (2.8); Theorem~2.8
 ($\Sigma^I_{\mathrm{SI}}\cap\Sigma^I_{\mathrm{MT}}=\emptyset$, $\Sigma^I_{\mathrm{SI}}\cup\Sigma^I_{\mathrm{MT}}=\Sigma^I$
 under a Wegner estimate in $I$) and Theorem~2.10 ($\beta(E)\ge1/(2d)$ on $\Sigma^I_{\mathrm{MT}}$). Hypothesis
 check: Lemma~\ref{s9:lem:gkhyp}. The operator $H_\sigma+6$ is the operator of their Remark~2.1 with
 $V=\sigma Z$, an unbounded i.i.d.\ potential; Remark~2.1 places no boundedness condition on the potential process,
 and self-adjointness and measurability are Lemma~\ref{s8:lem:operator}.
\item[R4.] \emph{Laurent and Massart~\cite[Lemma~1]{LaurentMassart2000}.} For independent standard Gaussians
 $\xi_1,\dots,\xi_D$, weights $\lambda_i\ge0$ and $t>0$,
 $\Prob\bigl(\sum_i\lambda_i(\xi_i^2-1)\ge2(\sum_i\lambda_i^2)^{1/2}\sqrt t+2\max_i\lambda_i\,t\bigr)\le e^{-t}$.
 Used in Lemma~\ref{s9:lem:good}.
\item[R5.] \emph{OpenAI~\cite[\S9]{OAI2026AC}.} The architecture of Section~\ref{s8:sec:readout} (cut-rank comparison,
 own-site rank bound, passage to infinite volume, propagation of positivity, exclusion of singular mass) is that of
 \cite[\S9]{OAI2026AC}. Every step is reproved in Section~\ref{s8:sec:readout} for the unbounded Gaussian operator;
 no statement of~\cite[\S9]{OAI2026AC} is imported without proof. The shortest-path observation in
 Lemma~\ref{s8:lem:offdiag} has a precedent in Jak\v{s}i\'c and Last~\cite{JaksicLast2000}.
\item[R6.] \emph{Standard probability.} Kolmogorov's convergence criterion for series of independent centred
 variables with summable variances; the second Borel--Cantelli lemma; the Gaussian tail bound
 $\Prob(|X|>u)\le2e^{-u^2/(2v)}$ for $X\sim N(0,v)$; ergodicity of shifts on a product space.
\end{enumerate}

\begingroup\sloppy\emergencystretch=3em
\subsection{Law-independent inputs of Sections~\ref{g3:sec}--\ref{g5:sec}}\label{gA:sec}

Each item below is a result of OpenAI~\cite{OAI2026AC}, cited as [O], that
Sections~\ref{g3:sec}--\ref{g5:sec} use without change. For each we give the
statement in the form used, its place in [O] (version of 23 September 2026;
lemma and display numbers as printed there), and the corresponding Lean
declaration in Yao Xu's formalization~\cite{XuAndersonAC2026} (repository
\texttt{cadamcat/anderson-ac-lean4}, commit \texttt{27247591}). We also check
its hypotheses in the Gaussian setting. ``Law-independent'' means that the
proof in [O] uses no property of the site law. The only probabilistic
hypotheses that some items carry are the conditional ones listed with them, and
these are supplied in the Gaussian construction by
Sections~\ref{g3:sec}--\ref{g5:sec}. Xu's package is written for the uniform law
throughout: its single-site space is $[-1,1]$ and its operators are bounded. So
the Lean declarations below certify the uniform-law instances of these
statements. The Gaussian instances are the statements themselves, whose proofs
in [O] do not use the law.

\begin{enumerate}
\item[A1.] \emph{Ward identity and dissipativity} [O,~(5), Section~2.3]. For a real
 symmetric $M$, $t>0$ and $\im r_i\ge c>0$, the matrix $M-t\diag r$ is
 invertible, its inverse $g$ is complex symmetric with $\|g\|\le(tc)^{-1}$, and
 $t\,g\diag(\im r)g^*=\im g$. Equivalently $h\diag(p)h^*=\im g$ and $Fp=q$. Lean:
 statement \nolinkurl{AndersonAC.Blueprint.WardInput}, proved as
 \nolinkurl{AndersonAC.Blueprint.Packages.ward}. Gaussian check: $M$ is real
 symmetric for arbitrary real potentials once the terminal block is invertible
 (Lemma~\ref{g3:lem-minors}).
\item[A2.] \emph{Single deletion algebra} [O, Lemma~4.2, displays (34), (36)--(39)]:
 the Sherman--Morrison update, the exact identities for $\Id-K'$ and $D'$, and the
 formulas for $J_x,L_x$, for every real scalar with nonvanishing denominator.
 Lean: \nolinkurl{AndersonAC.Blueprint.DeletionInput},
 \nolinkurl{AndersonAC.Blueprint.Packages.deletion},
 \nolinkurl{AndersonAC.AgentS45.single_deletion_proof}. Gaussian check: the
 denominator has modulus $\ge1/2$ by Lemma~\ref{g3:lem-gamma}. The moment part
 [O,~(35)] is \emph{not} imported (Lean: \nolinkurl{AndersonAC.AgentS45.gamma_moments_proof},
 which assumes $|\xi|\le C\sqrt t$); it is replaced by Lemma~\ref{g3:lem-gamma}.
\item[A3.] \emph{Port identities} [O, Lemma~4.1]. Lean:
 \nolinkurl{AndersonAC.AgentS45.port_Q_isometry}. Deterministic.
\item[A4.] \emph{Analytic prestate bounds} [O, Lemma~4.3, displays (43)--(45)]. Lean:
 \nolinkurl{AndersonAC.AgentS45.analytic_prestate_proof}. Deterministic consequences
 of the stage-boundary bounds and the prefix caps.
\item[A5.] \emph{Decay in the collapsed distance} [O, Lemma~5.1, displays (68)--(69)].
 Lean: \nolinkurl{AndersonAC.AgentS45.locality_proof}. Gaussian check:
 Lemma~\ref{g3:lem-tilt}; no bound on the potential is used.
\item[A6.] \emph{Absolute row bound} [O, Lemma~5.2, display (70)]:
 $L_P\le C\log(1/t)$. Lean: \nolinkurl{AndersonAC.AgentS45.inverse_row_proof}. In
 the interior of the band its input cap is the shifted cap of
 Section~\ref{s7:sec:shifted}; the same conclusion under that cap is
 Proposition~\ref{s7:prop:row}.
\item[A7.] \emph{Localization of the scattering range and core decay}
 [O, Lemma~6.2, Corollary~6.3, displays (85)--(88)]. Lean: the range-projection
 lemmas of \nolinkurl{AndersonAC.AgentS6} (file \texttt{AgentS6Lev2/Proof.lean},
 e.g.\ \nolinkurl{leverage_decay_of_rangeLocalization}). Gaussian check: as A5.
\item[A8.] \emph{Adding separated terminal groups; localization of a clearing}
 [O, Lemmas~7.1--7.2]. Deterministic; Gaussian check as A5. We did not locate
 a single Lean declaration for these two lemmas; they enter Xu's assembly
 through \nolinkurl{AndersonAC.SolS78.committed_assembly_of_estimates}.
\item[A9.] \emph{Matrix maximal inequality} [O, Lemma~5.6]: for a matrix martingale
 difference sequence with predictable scalar variance envelope summing to at most
 $V$ and jumps at most $J$, $\Prob(\sup_n\|\sum_{k\le n}Y_k\|>a)\le2N
 \exp(-c\min(a^2/V,a/J))$. Lean: field \texttt{maximal} of
 \nolinkurl{AndersonAC.Blueprint.ConcentrationInput}, proved as
 \nolinkurl{AndersonAC.Blueprint.Packages.concentration} (with
 \nolinkurl{AndersonAC.AgentS45.matrix_concentration_of} and
 \nolinkurl{AndersonAC.OpusS45.concentrationInput_of}). This is valid for any
 probability measure and filtration; Gaussian check: we apply it to the shadow
 filtration of Lemma~\ref{g3:lem-comparison}.
\item[A10.] \emph{Schur contraction} [O, Section~4.2, after (41)]: if $\|C\|<1$ then
 $\|\Id-\schur_{\mathcal E}(\Id-C)\|\le\|C\|$. Lean:
 \nolinkurl{AndersonAC.AgentS45.schur_contraction_proof}. Deterministic.
\item[A11.] \emph{Local pullback and transfer from tiles to a sweep}
 [O, Lemmas~5.4--5.5]. Lean: \nolinkurl{AndersonAC.AgentS45.scalar_transfer},
 \nolinkurl{AndersonAC.AgentS45.matrix_transfer}. Deterministic given the
 accepted budgets and the tail bounds [O,~(71)--(72)], which hold in the Gaussian
 construction by Lemma~\ref{g4:lem-prospective}.
\item[A12.] \emph{Scattering unitarity and core completion} [O,~(80), Lemma~6.1]:
 $S=\Id+2it\,D_p^{1/2}gD_p^{1/2}$ is unitary and complex symmetric, and the
 completion bounds hold for arbitrary real true core values. Lean:
 \nolinkurl{AndersonAC.Blueprint.ScatteringInput}, proved as
 \nolinkurl{AndersonAC.Blueprint.Packages.scattering}. Gaussian check: the
 invertibility hypothesis is Lemma~\ref{g3:lem-minors}; no bound on the values
 is used.
\item[A13.] \emph{Heat count} [O, Lemma~6.5, display (113)], given the drift
 [O,~(112)]. Lean: \nolinkurl{AndersonAC.AgentS6.count_scalar},
 \nolinkurl{AndersonAC.AgentS6.countTail_of_heatCount}, and the drift step
 \nolinkurl{heat_potential_drift} (file \texttt{AgentS6/HeatDrift.lean}). Gaussian
 check: the drift is Lemma~\ref{g4:lem-drift}. The heat-coefficient mean
 \nolinkurl{AndersonAC.AgentS6.condExp_heatCoeff_mean} assumes a bounded residual
 and is \emph{not} imported; it is replaced by Lemma~\ref{g3:lem-heat}.
\item[A14.] \emph{Chronological joint bound} [O,~(157)]. Lean:
 \nolinkurl{AndersonAC.SolS78.chronological_joint_proof}, stated for an arbitrary
 probability measure and an arbitrary adapted birth process. Gaussian check:
 input~\eqref{g5:eq-birth}.
\item[A15.] \emph{Pending-site bound} [O, Proposition~8.1]. Lean:
 \nolinkurl{AndersonAC.SolS78.pending_site_bound_proof}. Gaussian check: the
 birth bound \eqref{g5:eq-birth}, and the marking rules, which are unchanged.
\item[A16.] \emph{Witness recursion} [O,~(159)--(161)]. Lean:
 \nolinkurl{AndersonAC.SolS78.close_history_recursion_proof}. Deterministic
 arithmetic.
\item[A17.] \emph{Uniform abort bound} [O,~(164)]. Lean:
 \nolinkurl{AndersonAC.SolS78.uniform_abort_bound_proof},
 \nolinkurl{AndersonAC.SolS78.abort_bound_tendsto_proof}. Elementary analysis.
\item[A18.] \emph{Diagonal reset} [O, Proposition~7.4]. Lean:
 \nolinkurl{AndersonAC.Blueprint.ResetInput}, proved as
 \nolinkurl{AndersonAC.Blueprint.Packages.reset}. Reads no randomness; in the
 interior its contraction input is supplied by Proposition~\ref{s7:prop:reset}.
\item[A19.] \emph{Deterministic assembly} [O, Proposition~7.3]. Lean:
 \nolinkurl{AndersonAC.SolS78.committed_assembly_of_estimates}. Gaussian check:
 Lemma~\ref{g4:lem-assembly}, which tracks the factor $|c_x|\le\Gamma$. The cap
 under the shifted contraction is Proposition~\ref{s7:prop:assembly}.
\item[A20.] \emph{Pivot location and preparation logic} [O, Section~6, displays
 (114)--(115)]. Lean: \nolinkurl{AndersonAC.S6.pivot_location},
 \nolinkurl{AndersonAC.S6.preparation_of_small_component_of}. Deterministic,
 given the drift and budget estimates of Section~\ref{g4:sub-budgets}.
\item[A21.] \emph{Lag algebra} [O,~(57), (61)]: the exact lag formula and the
 restricted-inverse arrays. Lean: \nolinkurl{AndersonAC.AgentS45.lag_core}.
 Deterministic.
\end{enumerate}

\paragraph{Not imported (law-specific in [O] and in Xu's package).}
[O, Lemma~2.2] (fair-sign freshness; Lean \nolinkurl{AndersonAC.S2.conditional_freshness})
is replaced by Lemma~\ref{g3:lem-sampling} and Corollary~\ref{g3:cor-fresh}.
[O, Section~2.3] (invertibility for the uniform law; Lean
\nolinkurl{AndersonAC.SolS2.true_principal_invertible}) is replaced by
Lemma~\ref{g3:lem-minors}. The interface [O,~(33)], the moments [O,~(35)] and
[O,~(97)] (Lean \nolinkurl{AndersonAC.AgentS45.gamma_moments_proof},
\nolinkurl{AndersonAC.AgentS6.condExp_heatCoeff_mean}), and the bounded-residual
hypotheses [O,~(89), (94)] are replaced by Sections~\ref{g3:sub-flag}--\ref{g3:sub-scalars}
and Lemmas~\ref{g4:lem-drift}--\ref{g4:lem-count}. The one-trial bounds
[O, Lemma~5.7, Proposition~6.6] (Lean \nolinkurl{AndersonAC.AgentS45.one_trial_of})
are replaced by Propositions~\ref{g4:prop-trial} and~\ref{g4:prop-clearing}. The
compact feasibility argument of [O, Proposition~8.3] is replaced by
Lemma~\ref{s8:lem:borel}. The law-dependent steps of [O, Section~9] are treated in
Section~\ref{s8:sec:readout}.

\subsection{Imports used in Sections~\ref{s6:sec:init} and~\ref{s7:sec:shifted}}\label{sA6:sec:imported}
\begingroup\sloppy

Each entry states the imported result in the form used, names the hypotheses and where they are checked, and gives
the source locator. For~\cite{OAI2026AC} (September~23, 2026 edition) theorem and equation numbers are those of its
compiled text; where a Lean declaration of Yao Xu's formalization~\cite{XuAndersonAC2026} (repository pinned at main
\texttt{27247591}, Lean v4.34.1) is named, it is the declaration in which the statement enters that development.
The uniform-disorder theorem and the construction are OpenAI's; their Lean formalization is Yao Xu's.

\subsubsection*{Analytic inputs of Section~\texorpdfstring{\ref{s6:sec:init}}{6}}

Section~\ref{s6:sec:init} imports no external analytic theorem. Its Fourier estimates are proved on the finite
frequency grid: the discrete Bessel bound (Lemma~\ref{s6:lem:bessel}), the free resolvent averages
(Lemmas~\ref{s6:lem:G0} and~\ref{s6:lem:dyadic}), the shell counts (Lemma~\ref{s6:lem:patch}), the correlation bound
(Lemma~\ref{s6:lem:corr} and Corollary~\ref{s6:cor:highF}) and the fourth-power rows
(Proposition~\ref{s6:prop:fourth}), each with a complete proof and, except Lemma~\ref{s6:lem:patch}(b), a
kernel-checked Lean statement (Remark~\ref{s6:rem:formal}). The only facts used from analysis are the Laplace
integrals $\int_0^\infty s^{a-1}e^{-vs}ds=\Gamma(a)v^{-a}$ ($a>0$, $v>0$), $\Gamma(1/2)=\sqrt\pi$, and the convexity of
$\Gamma$ on $(0,\infty)$.

\subsubsection*{Results of~\texorpdfstring{\cite{OAI2026AC}}{[OAI]} used in Sections~6--7}

\begin{enumerate}
\item[\textbf{O1.}] \emph{Dual comparison forms and lattice lemmas}~\cite[Lemmas~3.1--3.4]{OAI2026AC}. For a Laplacian $D$
on ports with kernel the constants, $cW^*\le X\le CW^*$ on neutral charges iff $C^{-1}W\le D\le c^{-1}W$ modulo
constants; the charge estimate, weighted cube inequality and lattice counting for $d\ge3$. No energy enters; used
unchanged to read Proposition~\ref{s6:prop:forms} as~\cite[eq.~(7)]{OAI2026AC}.

\item[\textbf{O2.}] \emph{Ward identity}~\cite[eq.~(5)]{OAI2026AC}: for $g=(M-t\diag r)^{-1}$ with $M$ real symmetric
and $p=\im r>0$, $h\diag(p)h^*=\im g$ and $Fp=q$; for the port representation~\cite[Lemma~4.1]{OAI2026AC}. Used in
Lemma~\ref{s7:lem:ward} and Proposition~\ref{s7:prop:row}. Hypotheses: $M$ real symmetric (Schur complement of a real
matrix at real $E$), $p>0$ (frozen damping in a positive range, Proposition~\ref{s7:prop:induction}).

\item[\textbf{O3.}] \emph{Port identities}~\cite[Lemma~4.1, eqs.~(28)--(32)]{OAI2026AC}. Re-derived in full in
Proposition~\ref{s7:prop:reserve} and Lemma~\ref{s7:lem:dup}; imported only for the definitions~(27)--(28).

\item[\textbf{O4.}] \emph{Single deletion}~\cite[Lemma~4.2, eq.~(36)]{OAI2026AC}: deleting a bit port $x$ gives
$\Id-K'=\schur_{\{x\}}(\Id-K)-J_x$, with $J_x$ explicit and complex symmetric. Used in
Propositions~\ref{s7:prop:transport} and~\ref{s7:prop:prospective}. Hypothesis: nonzero scalar pivot, supplied by
$\|\Bsh\|<1$ (Proposition~\ref{s7:prop:transport}). Lean: \texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}schur\_\allowbreak{}contraction\_\allowbreak{}proof}
(file \texttt{S45/\allowbreak{}SchurProof.\allowbreak{}lean}).

\item[\textbf{O5.}] \emph{Prefix caps}~\cite[eqs.~(41)--(42)]{OAI2026AC}: $\|\sum J_x\|\le t^{.10\delta}$,
$|\sum L_x|\le t^{.10\delta}D_0$, $\max_i\sum_jF_{ij}^2\le H_*$, $\|\widetilde U\|_\infty\le t^\beta$. These are trial tests
of~\cite[\S5.3]{OAI2026AC}; imported as definitions. Lean: \texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}prestate\_\allowbreak{}of\_\allowbreak{}prefix\_\allowbreak{}proof}
(file \texttt{S45/\allowbreak{}PrefixPrestateProof.\allowbreak{}lean}), whose hypotheses $\|K_0\|\le1/3$ and $\|K_0+J\|\le1/3+\varepsilon$ are
replaced by $\|\Bsh_0\|\le\rho_*$ and $\|\Bsh_0+J/2\|\le\rho_0$.

\item[\textbf{O6.}] \emph{Analytic prestate bounds}~\cite[Lemma~4.3, eq.~(43)]{OAI2026AC}: under the caps O5,
$|g_{ii}-r_i|\le Ct^\beta$ and $q_i=p_i+O(t^\beta)$. Its proof uses $g_{\rm diag}-r=(\Id-K)\widetilde U$, $|K_{ij}|=F_{ij}$
and Ward only; used for the hypothesis of Proposition~\ref{s7:prop:row}.

\item[\textbf{O7.}] \emph{Locality}~\cite[Lemma~5.1, eqs.~(67)--(69)]{OAI2026AC}: under the metric
input~(67) and bounded positive $p$, $|h_{ij}|\le Ct^{-1/2}e^{-ct\,\distT(i,j)}$ beyond distance $t^{-2}$, and the
tilted row sums $\sup_i\sum_jF_{ij}(e^{u\distT(i,j)}-1)=O(t)$ for $u=t^3$ (proof of~\cite[Lemma~5.2]{OAI2026AC}). Used
in Proposition~\ref{s7:prop:row}; the tilt estimate does not use any bound on $\|K\|$. Lean:
\texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}locality\_\allowbreak{}proof} (file \texttt{S45/\allowbreak{}LocalityProof.\allowbreak{}lean}).

\item[\textbf{O8.}] \emph{Absolute row bound}~\cite[Lemma~5.2, eq.~(70)]{OAI2026AC}, hypothesis $\|K\|\le\rho_0<1$.
\emph{Replaced} by Proposition~\ref{s7:prop:row}. Lean: \texttt{AndersonAC.\allowbreak{}AgentS45.\allowbreak{}inverse\_\allowbreak{}row\_\allowbreak{}proof}
(file \texttt{S45/\allowbreak{}LocalityProof.\allowbreak{}lean}), hypothesis $\|K\|\le\rho$, $\rho<1$, to be replaced by $\|\Bsh\|\le\rho$.

\item[\textbf{O9.}] \emph{Prospective update and ordinary sweep}~\cite[Lemma~5.3, Proposition~5.8]{OAI2026AC}: all
conclusions other than the cap clauses, proved there from O4--O8 and the accepted budgets. Used in
Propositions~\ref{s7:prop:prospective} and~\ref{s7:prop:sweep}; the law-dependent inputs are those of Section~4.

\item[\textbf{O10.}] \emph{Committed assembly}~\cite[Proposition~7.3, eqs.~(132)--(144)]{OAI2026AC}: the telescoping
identity for $K^{(k)}$ and the row and column sum bound $Ct^{.125\delta-3\nu}+\varepsilon_t$ for the accumulated
$\Delta K$, proved there without a norm bound on $K$. Used in Proposition~\ref{s7:prop:assembly}.

\item[\textbf{O11.}] \emph{Diagonal reset}~\cite[Proposition~7.4, eqs.~(150)--(153)]{OAI2026AC}: for a state with
$\ker D=\C\mathbf1$, bounded $q$, lag $o(t^{.36\delta})$ and $\|(\Id-K)^{-1}\|_{\infty\to\infty}\le C\log(1/t)$, there is
$\zeta$ with $\|\zeta\|_\infty\le t^{.35\delta}$ restoring $g'_{ii}=r'_i$, with the row, form and $\|K'-K\|\le
C\|\zeta\|_\infty$ bounds. The hypothesis $\|K\|<1/2$ is replaced by $\|\Bsh\|\le\rho_1$
(Proposition~\ref{s7:prop:reset}). Lean: \texttt{reset\_\allowbreak{}linear\_\allowbreak{}inverse} (file \texttt{S78/\allowbreak{}MatrixReset.\allowbreak{}lean}),
\texttt{AndersonAC.\allowbreak{}Blueprint.\allowbreak{}Packages.\allowbreak{}reset} (file \texttt{S78/\allowbreak{}Reset.\allowbreak{}lean}, interface
\texttt{ResetInput} in \texttt{Blueprint/\allowbreak{}FiniteInputs.\allowbreak{}lean}), \texttt{stage\_\allowbreak{}end\_\allowbreak{}resetA}.

\item[\textbf{O12.}] \emph{Uniform stage bounds}~\cite[Proposition~7.5]{OAI2026AC}: all assertions other than
$\|K\|\le1/3$, with their proofs (comparison constants, sharp coefficient, fourth rows, active count, terminal
metric). Used in Proposition~\ref{s7:prop:induction}. Lean: \texttt{AndersonAC.\allowbreak{}S78.\allowbreak{}StageBounds} (clause~3 is the
replaced cap) and \texttt{AndersonAC.\allowbreak{}AgentS78.\allowbreak{}Kn\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}stageBounds}.

\item[\textbf{O13.}] \emph{Initialization interface}~\cite[Proposition~3.6]{OAI2026AC}: replaced on $J$ by
Theorem~\ref{s6:thm:init}. Lean: \texttt{AndersonAC.\allowbreak{}Blueprint.\allowbreak{}Packages.\allowbreak{}initialization}, built from
\texttt{AndersonAC.\allowbreak{}S3.\allowbreak{}initialization\_\allowbreak{}normalized\_\allowbreak{}proof} and \texttt{AndersonAC.\allowbreak{}S3.\allowbreak{}initializationInput\_\allowbreak{}proof} (file
\texttt{S3/\allowbreak{}InitializationPackage.\allowbreak{}lean}); scalar fixed point \texttt{scalar\_\allowbreak{}contraction} and
\texttt{fixed\_\allowbreak{}point\_\allowbreak{}package} (file \texttt{S3/\allowbreak{}Normalized.\allowbreak{}lean}).

\item[\textbf{O14.}] \emph{Completion of the certificate}~\cite[\S8, ``Completion of the proof'' of the finite-volume
certificate of~\S2.1]{OAI2026AC}: the argument converting the final state into the certificate, followed in
Section~\ref{s7:sec:cert}. Lean main theorem: \texttt{AndersonAC.\allowbreak{}Blueprint.\allowbreak{}anderson\_\allowbreak{}challenge}.
\end{enumerate}

\emph{Lean bridge of this paper.} The matrix steps of Section~\ref{s7:sec:shifted} and the abstract shifted
contraction of Proposition~\ref{s6:prop:shifted} are kernel-checked in the namespace \texttt{AndersonGaussianBridge}
(files \texttt{ShiftedCap.\allowbreak{}lean}, \texttt{ShiftedSchurCap.\allowbreak{}lean}): \texttt{shifted\_\allowbreak{}norm\_\allowbreak{}le},
\texttt{shifted\_\allowbreak{}norm\_\allowbreak{}lt\_\allowbreak{}one}, \texttt{shifted\_\allowbreak{}duplicate\_\allowbreak{}apply}, \texttt{shifted\_\allowbreak{}duplicate\_\allowbreak{}norm\_\allowbreak{}le},
\texttt{schur\_\allowbreak{}half\_\allowbreak{}blocks}, \texttt{half\_\allowbreak{}block\_\allowbreak{}inverse}, \texttt{shifted\_\allowbreak{}schur\_\allowbreak{}identity},
\texttt{schur\_\allowbreak{}feedback\_\allowbreak{}preserves\_\allowbreak{}cap}; axioms used: \texttt{propext}, \texttt{Classical.\allowbreak{}choice},
\texttt{Quot.\allowbreak{}sound}.
\endgroup

\endgroup

\end{document}